\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,enumitem}
\usepackage{xcolor,indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\newcommand{\MergedLabel}[1]{\OriginalLabel{\PartKey:#1}}
\NewDocumentCommand{\MergedRef}{s m}{%
  \IfBooleanTF{#1}{\OriginalRef*{\PartKey:#2}}{\OriginalRef{\PartKey:#2}}}
\NewDocumentCommand{\MergedCite}{o m}{%
  \let\PrefixedKeys\@empty
  \@for\SourceKey:=#2\do{%
    \ifx\PrefixedKeys\@empty
      \edef\PrefixedKeys{\PartKey:\SourceKey}%
    \else
      \edef\PrefixedKeys{\PrefixedKeys,\PartKey:\SourceKey}%
    \fi}%
  \IfNoValueTF{#1}
    {\edef\CiteCall{\noexpand\OriginalCite{\PrefixedKeys}}}
    {\edef\CiteCall{\noexpand\OriginalCite[\unexpanded{#1}]{\PrefixedKeys}}}%
  \CiteCall}
\NewDocumentCommand{\MergedBibitem}{o m}{%
  \IfNoValueTF{#1}
    {\OriginalBibitem{\PartKey:#2}}
    {\OriginalBibitem[#1]{\PartKey:#2}}}
\newcommand{\LocalContents}[1]{%
  \def\PartKey{#1}%
  \setcounter{section}{0}%
  \setcounter{subsection}{0}%
  \setcounter{equation}{0}%
  \setcounter{theorem}{0}%
  \setcounter{table}{0}%
  \setcounter{figure}{0}%
  \section*{Contents}%
  \@starttoc{#1}%
  \let\OriginalAddContentsLine\addcontentsline
  \let\OriginalBibliography\thebibliography
  \let\OriginalLabel\label
  \let\OriginalRef\ref
  \let\OriginalCite\cite
  \let\OriginalBibitem\bibitem
  \let\label\MergedLabel
  \let\ltx@label\MergedLabel
  \let\ref\MergedRef
  \let\cite\MergedCite
  \let\bibitem\MergedBibitem
  \renewcommand{\addcontentsline}[3]{%
    \def\RequestedFile{##1}\def\MainTocFile{toc}%
    \ifx\RequestedFile\MainTocFile
      \OriginalAddContentsLine{#1}{##2}{##3}%
    \else
      \OriginalAddContentsLine{##1}{##2}{##3}%
    \fi}%
  \renewcommand{\thebibliography}[1]{%
    \OriginalBibliography{##1}%
    \addcontentsline{toc}{section}{\refname}}}
\makeatother

\DeclareMathOperator{\repdim}{repdim}
\DeclareMathOperator{\gldim}{gldim}
\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\ann}{ann}
\DeclareMathOperator{\im}{im}

\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\soc}{soc}
\newcommand{\D}{\mathrm{D}}
\DeclareMathOperator{\nrepdim}{n.rep.dim}
\newcommand{\id}{\mathrm{id}}
\newcommand{\PP}{\mathcal P}
\newcommand{\LL}{\mathcal L}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\uu}{\mathbf u}
\newcommand{\vv}{\mathbf v}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\title{Counterexamples to eight questions on representation and global dimensions}
\author{Qiyue Tang}
\date{December 4, 2026}
\hypersetup{pdftitle={Counterexamples to eight questions on representation and global dimensions},pdfauthor={Qiyue Tang}}

\begin{document}
\maketitle
\begin{abstract}
We give counterexamples to Auslander's representation dimension bound
by global dimension plus two (1971) and Xi's bound of three for
algebras with a representation-finite quotient by a square-zero ideal (2002).
We give negative answers to five questions in the 2008 Bielefeld list
on quotient monotonicity for commutative Artin algebras, invariance under
nonsemisimple quotients by socles of indecomposable projective-injective
summands, the bound of three for finite-dimensional monomial algebras,
invariance for finite-dimensional Koszul dual Artin algebras, and the
bound for triangular extensions.
We disprove the global dimension bound of Happel and Zacharia (2012) by
showing that the ratio of global dimension to vector-space dimension is
unbounded for finite-dimensional algebras of finite global dimension with
loopless Gabriel quivers.
\end{abstract}

\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\tableofcontents

\clearpage
\part{Auslander's bound on representation dimension (1971)}
\begingroup
\LocalContents{rdone}
\setlist{itemsep=3pt,topsep=5pt}
% BEGIN ORIGINAL BODY RD1_counterexample
\section{Introduction}

Auslander introduced representation dimension in 1971 to study finite
representation type through endomorphism algebras \cite{Auslander}.
For a finite-dimensional algebra $C$ over a field $k$, write
$D=\Hom_k(-,k)$, and let $\add N$ denote the direct summands of finite direct
sums of a module $N$. A finite-dimensional left $C$-module $N$ is a
generator-cogenerator if $C\oplus DC\in\add N$. Representation dimension is
given by
\begin{equation}\label{eq:repdim}
 \repdim C=
 \inf_{C\oplus DC\in\add N}\gldim\End_C(N)^{\op}.
\end{equation}
For a nonsemisimple algebra, Auslander's criterion identifies representation
dimension two with finite representation type. He also proved that hereditary
algebras have representation dimension at most three; see
\cite[\S2]{Xi} for these results and the endomorphism-ring formulation
\eqref{eq:repdim}.

Auslander asked whether
\begin{equation}\label{eq:auslander}
 \repdim C\leq\gldim C+2
\end{equation}
for Artin algebras. Ringel's problem collection \cite{RingelProblems}
records this question and attributes it to page~148 of Auslander's Queen
Mary notes \cite{Auslander}. Ringel uses normalized representation
dimension, which is $\repdim C-2$ for a nonsemisimple algebra; the question
therefore has precisely the form \eqref{eq:auslander}. Xi proved
\eqref{eq:auslander} when the category $\operatorname{Fac}(DC)$ of modules
generated by $DC$ has finitely many indecomposables up to isomorphism and
$\Hom_C(X,V)=0$ for every $X\in\operatorname{Fac}(DC)$ and every
indecomposable $V$ outside that category \cite[Theorem~5.1]{Xi}.
Iyama proved that every module over an Artin algebra can be
enlarged to one whose endomorphism ring is quasi-hereditary; in particular,
representation dimension is finite \cite{Iyama}. Rouquier computed the
representation dimension of the exterior algebra on an $n$-dimensional
vector space as $n+1$ for $n\geq1$ \cite[Theorem~4.1]{Rouquier}.
Oppermann developed lower bounds from parameter families whose higher
extension classes remain nonzero on a dense set of parameter values
\cite{Oppermann}. This method makes the quantifier over all
generator-cogenerators accessible through specialization of a single family.

Endomorphism algebras of radical quotients supply algebras of finite global
dimension. If $B$ has radical $J$ and Loewy length $L$, the algebra
$\End_B(\bigoplus_{i=1}^L B/J^i)$ is its Auslander--Dlab--Ringel algebra.
The global dimension is at most $L$; Conde
\cite[Theorem~3.8 and Example~3.9]{Conde} records this bound and attributes
it to Auslander's work of 1974 \cite{Auslander1974}.
Dlab and Ringel established
quasi-heredity in 1989 \cite{DlabRingel}.
Lin and Xi extended the construction to semilocal modules
\cite{LinXi}; Tsukamoto later refined its structural and global-dimension
bounds \cite{Tsukamoto}.
We give an elementary proof for the local algebras used below.

Fix an algebraically closed field $k$ of characteristic two. For an integer
$L\geq2$, put $q=2L-3$ and define
\begin{align}
 \Sigma&=k[x_0,\ldots,x_q]/(x_0^2,\ldots,x_q^2),\label{eq:sigma}\\
 B=B_L&=k1\oplus\bigoplus_{a=1}^{L-1}t^a\Sigma
       \subseteq\Sigma[t]/(t^L),\label{eq:base}\\
 J&=\bigoplus_{a=1}^{L-1}t^a\Sigma,\qquad
 M_i=B/J^i\ (1\leq i\leq L),\qquad
 M=\bigoplus_{i=1}^L M_i,\label{eq:quotients}\\
 \Gamma_L&=\End_B(M)^{\op}.\label{eq:gamma}
\end{align}
The variable $t$ is central. The algebra $B_L$, its parameter family,
and the bar witness used below occur in the study of idempotent corners
in \cite[\S\S2--4]{Tang}.
Here we use the family to bound the representation dimension of $\Gamma_L$.

\begin{theorem}\label{thm:main}
For every integer $L\geq2$, the algebra \eqref{eq:gamma} satisfies
\begin{equation}\label{eq:mainbounds}
 \gldim\Gamma_L\leq L,
 \qquad \repdim\Gamma_L\geq2L-1.
\end{equation}
Its dimension is
\begin{equation}\label{eq:maindimension}
 \dim_k\Gamma_L=
 \frac{L(L+1)}2+2^{2L-2}\frac{L(L^2-1)}3.
\end{equation}
\end{theorem}

Taking $L=4$ gives
\[
 \dim_k\Gamma_4=1290,
 \qquad \repdim\Gamma_4\geq7>6\geq\gldim\Gamma_4+2.
\]
Thus \eqref{eq:auslander} fails for finite-dimensional algebras over
$\overline{\mathbf F}_2$. Moreover, \eqref{eq:mainbounds} gives
$\repdim\Gamma_L-\gldim\Gamma_L\geq L-1$, so an additive constant cannot
replace the number two in \eqref{eq:auslander} uniformly.

The lower bound uses a product of $q$ coordinate extensions of
$\Hom_B(B\oplus DB,X)$ for an explicit parameter family $X$.
We show that this product is retained after applying $\Hom_B(M,-)$.
The images of $B$ and $DB$ are respectively projective and injective over
$\Gamma_L$, so they belong to the additive closure of every
$\Gamma_L$-generator-cogenerator. A localization argument and an injective
copresentation then give the bound $q+2$ in \eqref{eq:mainbounds}.
The product is computed in the full ordinary bar complex in Section~\ref{sec:bar}.

Throughout the proof, modules are left modules and finite-dimensional over
$k$, except for families over explicitly specified coefficient rings.
Composition is written $gf=g\circ f$.
For a commutative $k$-algebra $R$, write $C_R=C\otimes_kR$ and
$V_R=V\otimes_kR$ when extending a fixed algebra or module.
The functor $\Hom_C(N,-)$ takes values in left
$\End_C(N)^{\op}$-modules by precomposition.

\section{The finite algebra and its global dimension}\label{sec:upper}

\subsection{Radical quotients and their maps}

The ideal $J$ in \eqref{eq:quotients} is nilpotent and $B/J=k$,
so $J=\rad B$. Adding $t$-degrees gives
\begin{equation}\label{eq:radpowers}
 J^i=\bigoplus_{a=i}^{L-1}t^a\Sigma\qquad(1\leq i\leq L).
\end{equation}
For the reverse inclusion in \eqref{eq:radpowers}, write
$t^a p$ with $a\geq i$ as a product of $i-1$ copies of $t$ and
$t^{a-i+1}p$. In particular, every layer $J^{i-1}/J^i$ is nonzero
for $1\leq i\leq L$, and the Loewy length of $B$ is $L$.

Write $x_T=\prod_{r\in T}x_r$ for
$T\subseteq\{0,\ldots,q\}$, with $x_\varnothing=1$.
These monomials form a basis of $\Sigma$.
A map $M_i\to M_j$ is determined by the image of $1$, which must
belong to $\ann_{M_j}(J^i)$. If $i\geq j$, this annihilator is all
of $M_j$. If $i<j$, multiplication by $t^i$ shows that precisely
the layers of degrees $j-i,\ldots,j-1$ can occur. Every element
in those layers is killed by all of $J^i$. Thus a basis of
$\Hom_B(M_i,M_j)$ consists of the maps with the following images of $1$:
\begin{equation}\label{eq:hombasis}
 \begin{cases}
 1,\quad t^a x_T\quad(1\leq a\leq j-1),&i\geq j,\\
 t^a x_T\quad(j-i\leq a\leq j-1),&i<j.
 \end{cases}
\end{equation}
In both lines $T$ ranges over all subsets of $\{0,\ldots,q\}$.

This also specifies the multiplication in $E=\End_B(M)$ explicitly.
If $f:M_i\to M_j$ and $g:M_j\to M_r$ send $1$ to $p$ and $s$,
then $gf$ sends $1$ to $ps$ in $M_r$.
The value is independent of the representative of $p$, since $J^j s=0$.
Products of monomials have the sum of the $t$-degrees and the union of the
$x$-supports; they vanish if the supports intersect or the total degree is
at least $r$. Products of noncomposable matrix blocks are zero.
The unit is the sum of the identity maps of the $M_i$.
Reversing this multiplication gives $\Gamma_L$.

\subsection{The projective modules}

Let $e_i\in E$ be the projection onto $M_i$ followed by its inclusion in $M$.
The modules $M_i$ are pairwise nonisomorphic indecomposables:
$\End_B(M_i)=B/J^i$ is local, and their dimensions are strictly increasing.
Consequently the $e_i$ are primitive orthogonal idempotents with sum one.

We record the radical of $E$ directly from \eqref{eq:hombasis}.
Let $K$ consist of every off-diagonal Hom block and the radical of each
diagonal block $B/J^i$. Taking diagonal constant coefficients defines
an algebra homomorphism $E\to k^L$ with kernel $K$.
Indeed, a degree-zero off-diagonal map $M_i\to M_j$ requires $i>j$;
a path of such maps cannot return to its starting index.
Hence off-diagonal products contribute no constant to a diagonal block.
In a product of $L$ radical basis maps, either the product is zero or
at least one map has positive $t$-degree. Otherwise the quotient index
would strictly decrease $L$ times among $L$ possible values.
A product of $L^2$ such maps therefore has $t$-degree at least $L$ and
vanishes. It follows that
\begin{equation}\label{eq:radE}
 K^{L^2}=0,\qquad E/K=k^L,\qquad K=\rad E.
\end{equation}

Set
\[
 P_i=Ee_i=\Hom_B(M_i,M),\qquad S_i=P_i/(\rad E)P_i.
\]
The $S_i$ are all the simple left $E$-modules, and
$\dim_k e_jS_i=\delta_{ij}$.
For a finite $E$-module $V$, let $[V:S_j]$ be the multiplicity of $S_j$
in a composition series. Exactness of $e_j(-)$ gives
\begin{equation}\label{eq:multiplicities}
 [V:S_j]=\dim_k e_jV.
\end{equation}

For $i\geq2$, precomposition with the quotient
$\pi_i:M_i\twoheadrightarrow M_{i-1}$ is an $E$-linear injection
$P_{i-1}\hookrightarrow P_i$. Put $P_0=0$ and
$\Delta_i=P_i/P_{i-1}$. Thus
\begin{equation}\label{eq:standardpresentation}
 0\longrightarrow P_{i-1}\longrightarrow P_i\longrightarrow\Delta_i
 \longrightarrow0,
 \qquad \pd_E\Delta_i\leq1,
\end{equation}
and $\Delta_1=P_1$ is projective.
For $j<i$, every map $M_i\to M_j$ factors through $\pi_i$, so
$e_j\Delta_i=0$.
For $j=i\geq2$, the image of $e_iP_{i-1}$ in $e_iP_i=B/J^i$ is
\[
 \ann_{B/J^i}(J^{i-1})=J/J^i.
\]
The inclusion from right to left follows from $J^{i-1}J\subseteq J^i$.
An element outside $J/J^i$ is a unit and cannot annihilate the nonzero
ideal $J^{i-1}/J^i$, which gives the other inclusion.
Therefore $e_i\Delta_i=k$; this is also true for $i=1$.
By \eqref{eq:radE}, the image of $P_{i-1}$ lies in $\rad P_i$:
its diagonal component is radical and all its other components are
off-diagonal. Hence $\Delta_i$ has simple top $S_i$.
Equation~\eqref{eq:multiplicities} now implies that all composition
factors of $\rad\Delta_i$ are $S_j$ with $j>i$.

\begin{proposition}\label{prop:upper}
The algebra $\Gamma_L$ has global dimension at most $L$.
\end{proposition}
\begin{proof}
For $i=L$, the preceding support calculation gives $\Delta_L=S_L$,
so $\pd_E S_L\leq1$.
Suppose $2\leq i<L$ and $\pd_E S_j\leq L-j+1$ for $j>i$.
Induction along a composition series gives
$\pd_E\rad\Delta_i\leq L-i$.
Using \eqref{eq:standardpresentation} and
$0\to\rad\Delta_i\to\Delta_i\to S_i\to0$, we obtain
\[
 \pd_E S_i\leq
 \max\{\pd_E\Delta_i,\,\pd_E\rad\Delta_i+1\}
 \leq L-i+1.
\]
For $i=1$, the middle term $\Delta_1=P_1$ is projective and its
radical has composition factors of projective dimension at most $L-1$.
Thus $\pd_E S_1\leq L$ as well.

These inequalities bound the projective dimensions of all $E$-modules
by $L$. Indeed, every module has a finite radical filtration by
\eqref{eq:radE}; its factors are direct sums of the $S_i$.
Direct sums of their projective resolutions remain projective resolutions,
and the extension inequality for projective dimension applies along the
filtration. For finite-dimensional right $E$-modules $V,W$, duality gives
\[
 \Ext_{E^{\op}}^n(V,W)\cong\Ext_E^n(DW,DV).
\]
Choose a projective resolution of a finite-dimensional right module $V$
with every term finite-dimensional, and let $Z$ be its kernel at degree $L-1$.
Dimension shifting and the displayed duality give
\[
 \Ext_{E^{\op}}^1(Z,W)
 \cong\Ext_{E^{\op}}^{L+1}(V,W)=0
\]
for every finite-dimensional right module $W$.
Take a surjection from a finite projective module onto $Z$.
Its kernel is finite-dimensional, so the vanishing just proved makes
this short exact sequence split. Thus $Z$ is projective and
$\pd_{E^{\op}}V\leq L$.
In particular the right simple modules have this bound, and the same
radical-filtration argument gives $\gldim E^{\op}\leq L$.
\end{proof}

\section{Parameter extensions and representation dimension}\label{sec:transfer}

We first establish the lower-bound argument for a general finite-dimensional
algebra $C$ over an infinite field $k$.
Let $R$ be a localization of $k[\lambda_1,\ldots,\lambda_q]$ at a
nonzero polynomial, where $q\geq1$. A family is a left $C_R$-module
$X_R$ which is finite free over $R$.
For a point $\alpha\in k^q$ where the denominator is nonzero, let
$X_\alpha$ be its fiber.
For $1\leq i\leq q$, the substitution
\[
 \lambda_j\longmapsto\alpha_j+\delta_{ij}\epsilon
 \quad\text{in }k[\epsilon]/(\epsilon^2)
\]
defines an $R$-algebra structure on $k[\epsilon]/(\epsilon^2)$.
Put $X_{\alpha,i}=X_R\otimes_R k[\epsilon]/(\epsilon^2)$.
There is a short exact sequence
\begin{equation}\label{eq:jet}
 0\longrightarrow X_\alpha\longrightarrow X_{\alpha,i}
 \longrightarrow X_\alpha\longrightarrow0.
\end{equation}
Its first map identifies $X_\alpha$ with the multiples of $\epsilon$;
the last map is reduction modulo $\epsilon$.
We call its class the $i$th coordinate extension of the family.

\begin{lemma}\label{lem:generic}
For every finite $C$-module $N$, there is a nonzero $f\in R$ such that
$\Hom_{C_{R_f}}(N_{R_f},X_{R_f})$ is finite free over $R_f$ and
its formation commutes with every coefficient base change from $R_f$.
\end{lemma}
\begin{proof}
Choose a finite presentation $C^a\to C^b\to N\to0$.
After extension of scalars, applying $\Hom(-,X_R)$ identifies
$\Hom_{C_R}(N_R,X_R)$ with the kernel of a matrix
$T:X_R^b\to X_R^a$ between finite free $R$-modules.
Let $r$ be its rank over the fraction field of the domain $R$.
If $r=0$, the matrix is zero, so we take $f=1$.
Otherwise choose a nonzero $r$ by $r$ minor $f$, and move its block
to the upper left. Over $R_f$, write
\[
 T=\begin{pmatrix}A&B'\\ C'&D'\end{pmatrix}.
\]
Invertible block row and column operations transform it into
\[
 \begin{pmatrix}I_r&0\\0&D'-C'A^{-1}B'\end{pmatrix}.
\]
The lower-right block is zero over the fraction field by the definition
of $r$, and hence is zero over $R_f$.
The kernel and cokernel of this matrix are free, and the kernel
commutes with tensoring by every $R_f$-module.
Tensoring the chosen presentation of $N$ by any coefficient algebra
remains a presentation, so the resulting kernel is exactly the
corresponding Hom space. This proves the asserted base change.
\end{proof}

The next lemma is the localized, infinite-field form of the
parameter-extension criterion in \cite[Lemma~3]{Tang}.

\begin{lemma}\label{lem:lower}
Let $G\in\add(C\oplus DC)$ and let $X_R$ be a family as above.
Put $\Delta=\End_C(G)^{\op}$.
Suppose
\[
 H_R=\Hom_{C_R}(G_R,X_R)
\]
is finite free over $R$, commutes with every coefficient base change,
and the ordered product of its $q$ coordinate extensions is nonzero in
$\Ext_\Delta^q(H_\alpha,H_\alpha)$ at every point of a nonempty Zariski
open subset of the parameter space. Then $\repdim C\geq q+2$.
\end{lemma}
\begin{proof}
Fix any generator-cogenerator $N$ of $C$.
Because $G\in\add N$, replacing $N$ by $N\oplus G$ leaves
$\add N$ unchanged. The corresponding endomorphism algebras are
Morita equivalent: their categories of projective modules identify with
the same additive category $\add N$ via Hom. Their global dimensions
are therefore equal. We may consequently take $G$ to be a summand of $N$.
Put
\[
 \Lambda=\End_C(N)^{\op}.
\]
If $e$ is the summand idempotent, then $e\Lambda e=\Delta$.
The functor $V\mapsto eV$ is exact and identifies
$e\Hom_C(N,X)$ with $\Hom_C(G,X)$.

Apply Lemma~\ref{lem:generic} to this $N$.
The resulting principal open intersects the given nonvanishing open.
Since $k$ is infinite, a nonzero polynomial in finitely many variables
has a point where it is nonzero; applying this to a product of the
relevant polynomials gives a point $\alpha$ in that intersection.
Every inverted polynomial is a unit in each coordinate dual-number
algebra based at $\alpha$.
Thus the localized Hom module and its coordinate extensions
are identified by base change with the actual Hom spaces of those
fibers and extensions.
Exact restriction by $e$ takes their ordered Yoneda product to the
assumed nonzero product for $G$. Exact functors preserve splicing and
equivalence of extensions, so the original product is nonzero. With
$Y=\Hom_C(N,X_\alpha)$ this gives
\begin{equation}\label{eq:selfext}
 \Ext_\Lambda^q(Y,Y)\ne0.
\end{equation}

Choose an injective copresentation
$0\to X_\alpha\to I^0\to I^1$.
For example, embed $X_\alpha$ into an injective module and then embed
its cokernel into another injective module.
Both $I^j$ lie in $\add N$.
Left exactness of Hom, followed by the definition of the cokernel $Q$,
gives
\[
 0\longrightarrow Y\longrightarrow P^0\longrightarrow P^1
 \longrightarrow Q\longrightarrow0,
 \qquad P^j=\Hom_C(N,I^j),
\]
where both $P^j$ are projective left $\Lambda$-modules.
For $K=\im(P^0\to P^1)$, the two short exact sequences are
\[
 0\to Y\to P^0\to K\to0,
 \qquad 0\to K\to P^1\to Q\to0.
\]
Their long exact Ext sequences give, since $q\geq1$,
\[
 \Ext_\Lambda^q(Y,Y)
 \cong\Ext_\Lambda^{q+1}(K,Y)
 \cong\Ext_\Lambda^{q+2}(Q,Y).
\]
Hence $\gldim\Lambda\geq q+2$.
This argument applies to each $N$, with its own localization and
point $\alpha$. Taking the infimum in \eqref{eq:repdim} proves the lemma.
\end{proof}

\begin{proposition}\label{prop:transfer}
Let $B$ be a finite-dimensional algebra over an infinite field, and let
$M$ contain $B$ as a direct summand. Put
$\Gamma=\End_B(M)^{\op}$.
Suppose a family $X_R$ has
\[
 H_R=\Hom_{B_R}((B\oplus DB)_R,X_R)
\]
finite free over $R$ and compatible with every coefficient base change.
If its ordered product of $q\geq1$ coordinate extensions is nonzero
in $\Ext_{\End_B(B\oplus DB)^{\op}}^q(H_\alpha,H_\alpha)$
on a nonempty Zariski open subset of the parameter space,
then $\repdim\Gamma\geq q+2$.
\end{proposition}
\begin{proof}
Write $E=\End_B(M)$ and $F=\Hom_B(M,-)$.
We first prove full faithfulness of $F$.
Let $\iota:B\to M$ and $\pi:M\to B$ be the summand inclusion and
projection, and put $e=\iota\pi$.
A right $E$-linear map $\eta:F(X)\to F(Y)$ restricts at $e$ to a
$B$-linear map $f:X\to Y$, using
$F(X)e=\Hom_B(B,X)=X$ and $eEe=B^{\op}$.
For $m\in M$, let $j_m:B\to M$ send $1$ to $m$.
For $u:M\to X$, right $E$-linearity applied to $j_m\pi$ gives
\[
 \eta(u)(m)=f(u(m)).
\]
Therefore $\eta=F(f)$, and $f$ is unique.
The same argument holds after extension to any commutative coefficient ring.

The module $F(B)$ is a summand of $F(M)=E$, hence is projective as
a right $E$-module, or equivalently as a left $\Gamma$-module.
There is also a natural right $E$-module isomorphism
\begin{equation}\label{eq:dualhom}
 F(DB)=\Hom_B(M,DB)\cong D\Hom_B(B,M).
\end{equation}
Explicitly, a map $h:M\to DB$ corresponds to the functional
$m\mapsto h(m)(1)$; the inverse sends a functional $\ell$ to
$m\mapsto(b\mapsto\ell(bm))$.
The left $E$-module $\Hom_B(B,M)=Ee$ is projective, so its dual
in \eqref{eq:dualhom} is injective as a right $E$-module.
Consequently
\[
 G_\Gamma=F(B\oplus DB)\in\add(\Gamma\oplus D\Gamma).
\]

By Lemma~\ref{lem:generic}, after localization the family
$Y_R=\Hom_{B_R}(M_R,X_R)$ is free and compatible with every
coefficient base change.
Full faithfulness, including its version over the coefficient ring,
gives natural isomorphisms
\begin{align*}
 \End_\Gamma(G_\Gamma)^{\op}
     &\cong\End_B(B\oplus DB)^{\op},\\
 \Hom_{\Gamma_R}((G_\Gamma)_R,Y_R)&\cong H_R.
\end{align*}
The endomorphism action and all the coordinate extension sequences
are identified by these maps.
The given nonzero product is therefore the coordinate product for
this Hom family on the intersection of the two opens.
Lemma~\ref{lem:lower}, with $C=\Gamma$ and $G=G_\Gamma$, now applies.
\end{proof}

\section{The complete Hom family}\label{sec:family}

Return to the algebras \eqref{eq:sigma}--\eqref{eq:gamma}, over
the fixed algebraically closed field of characteristic two.
Put
\[
 S=k[x_1,\ldots,x_q]/(x_1^2,\ldots,x_q^2),\qquad
 R=k[\lambda_1,\ldots,\lambda_q],\qquad V_R=S\otimes_kR.
\]
Define an algebra map $\sigma_\lambda:\Sigma\to S\otimes_kR$ by
\begin{equation}\label{eq:sigmaaction}
 \sigma_\lambda(x_i)=x_i\quad(1\leq i\leq q),\qquad
 \sigma_\lambda(x_0)=\sum_{i=1}^q\lambda_i x_i.
\end{equation}
The last expression squares to zero because $\operatorname{char}k=2$,
so all defining relations of $\Sigma$ hold.
Let
$X_R=\bigoplus_{a=0}^{L-1}V_R$.
On a vector in layer $a$, the element $t^b p\in B$ acts by
$\sigma_\lambda(p)$ into layer $a+b$ if $a+b<L$, and by zero otherwise.
Multiplying shifts and coefficients verifies the multiplication of $B$;
the identity acts as the identity. Thus $X_R$ is a $B_R$-module free over $R$.

\subsection{The dual of the regular module}

Let $I=DB$ and let $\tau:\Sigma\to k$ take the coefficient of
$x_0\cdots x_q$.
The pairing $(p,s)\mapsto\tau(ps)$ is nondegenerate, since every
squarefree monomial pairs with its complementary monomial.
Write $v\in I$ for the functional dual to $1\in B$.
For $0\leq j\leq L-2$ and $s\in\Sigma$, let $g_j(s)$ be the
functional supported on $t^{L-1-j}\Sigma$ and defined by
\[
 g_j(s)(t^{L-1-j}p)=\tau(ps).
\]
This gives the full vector-space decomposition
$I=kv\oplus\bigoplus_{j=0}^{L-2}g_j(\Sigma)$.
The left action is $(b h)(c)=h(cb)$, and direct evaluation gives
\begin{equation}\label{eq:dualaction}
 (t^a p)g_j(s)=
 \begin{cases}
 g_{j+a}(ps),&j+a\leq L-2,\\
 \tau(ps)v,&j+a=L-1,\\
 0,&j+a\geq L.
 \end{cases}
 \qquad (t^a p)v=0\quad(a\geq1).
\end{equation}

\begin{lemma}\label{lem:fullhom}
There is a natural isomorphism
\begin{equation}\label{eq:fullhom}
 \Hom_{B_R}(I_R,X_R)
 \cong V_R^{\oplus(L-2)}\oplus\mathcal T_R,
 \qquad \mathcal T_R=\Hom_R(\Sigma_R,V_R).
\end{equation}
It commutes with every coefficient base change. The tuple
$(m_1,\ldots,m_{L-2},f)$ corresponds to the map with
\begin{equation}\label{eq:homformula}
 v\longmapsto0,\qquad
 g_0(s)\longmapsto
 (0,\sigma_\lambda(s)m_1,\ldots,
       \sigma_\lambda(s)m_{L-2},f(s)),
\end{equation}
and $g_j(s)=t^j g_0(s)$ determines its other values.
\end{lemma}
\begin{proof}
The following argument is valid after replacing $R$ by any commutative
$R$-algebra $R'$.
Let $h:I_{R'}\to X_{R'}$ be a $B_{R'}$-map.
Since $tv=0$, its value on $v$ lies in the last layer, say with
coordinate $z$.
The relation $t^{L-1}g_0(s)=\tau(s)v$ shows that the first coordinate
of $h(g_0(s))$ is $\tau(s)z$.
In particular it is zero for $s=1$, since $\tau(1)=0$.
Now
\[
 (t^{L-1}x_0\cdots x_q)g_0(1)=v.
\]
Applying $h$ shows $z=0$, because the shift by $L-1$ uses only the
first coordinate of $h(g_0(1))$.
Thus the first coordinate of every $h(g_0(s))$ vanishes.

For $p,s\in\Sigma$, the equality
$(tp)g_0(s)=t g_0(ps)$ implies, for each of the middle coordinates
$h_a$ with $1\leq a\leq L-2$,
$h_a(ps)=\sigma_\lambda(p)h_a(s)$.
Taking $s=1$ gives $h_a(s)=\sigma_\lambda(s)m_a$.
The last coordinate is an arbitrary $R'$-linear map $\Sigma_{R'}\to V_{R'}$.
Conversely, substituting \eqref{eq:homformula} into
\eqref{eq:dualaction} verifies all actions of $t^a p$:
the middle coordinates satisfy the displayed coefficient identity,
the last coordinate is killed by positive shifts, and the value on $v$
is zero. This proves the formula over $R'$.
Both $\Sigma_R$ and $V_R$ have fixed finite free bases, so
$\mathcal T_R\otimes_RR'=\Hom_{R'}(\Sigma_{R'},V_{R'})$.
The isomorphisms are therefore compatible with every base change.
\end{proof}

Set
\[
 G=B\oplus I,\qquad \Delta=\End_B(G)^{\op},\qquad
 H_R=\Hom_{B_R}(G_R,X_R).
\]
Using \eqref{eq:fullhom}, write its coordinate decomposition as
\begin{equation}\label{eq:coordinates}
 H_R=\left(\bigoplus_{a=0}^{L-1}\mathsf U_a\right)
 \oplus\left(\bigoplus_{j=1}^{L-2}\mathsf V_j\right)
 \oplus\mathcal T_R,
 \qquad \mathsf U_a=V_R,\quad \mathsf V_j=V_R.
\end{equation}
The $\mathsf U$ coordinates come from $\Hom_B(B,X_R)$ and the
$\mathsf V$ coordinates from the middle entries of \eqref{eq:homformula}.
We use the same labels for these coordinate spaces after specialization.

\subsection{Four elements of the endomorphism algebra}

For $p\in\Sigma$, define $B$-maps
\begin{align}
 c_p:I\longrightarrow B,&\qquad c_p(v)=0,\quad
 c_p(g_j(s))=t^{j+1}sp,\label{eq:cmap}\\
 d_p:B\longrightarrow I,&\qquad d_p(1)=g_0(p).\label{eq:dmap}
\end{align}
For $c_p$, multiplication by $t^a r$ in
\eqref{eq:dualaction} gives $t^{j+a+1}rsp$ on both sides when
$j+a\leq L-2$. If $j+a=L-1$, both sides are zero, using
$c_p(v)=0$ and $t^L=0$; the higher cases are zero as well.
Thus $c_p$ is $B$-linear. The map $d_p$ is the unique $B$-map
with the stated image of the generator $1$.
Extend these to off-diagonal endomorphisms of $G$ and put
$a_p=c_p^{\op}$ and $b_p=d_p^{\op}$ in $\Delta$.

Let $\rho_\lambda$ be the representation of $\Delta$ on the complete
family \eqref{eq:coordinates}. Precomposition gives
\begin{align}
 \rho_\lambda(a_p):\mathsf U_a&\longrightarrow\mathsf V_{a+1},
       &&z\longmapsto\sigma_\lambda(p)z
       &&(0\leq a\leq L-3),\label{eq:aaction}\\
 \rho_\lambda(a_p):\mathsf U_{L-2}&\longrightarrow\mathcal T_R,
       &&z\longmapsto[s\longmapsto\sigma_\lambda(sp)z],\nonumber\\
 \rho_\lambda(b_p):\mathsf V_j&\longrightarrow\mathsf U_j,
       &&z\longmapsto\sigma_\lambda(p)z
       &&(1\leq j\leq L-2),\label{eq:baction}\\
 \rho_\lambda(b_p):\mathcal T_R&\longrightarrow\mathsf U_{L-1},
       &&f\longmapsto f(p).\nonumber
\end{align}
All other components are zero.
These formulas follow by evaluating the composite maps on $1$ and
$g_0(s)$ in \eqref{eq:homformula}.

Fix $\alpha\in k^q$ and write
\begin{equation}\label{eq:w}
 w=x_0+\sum_{i=1}^q\alpha_i x_i.
\end{equation}
Then $w^2=0$ in $\Sigma$ and $\sigma_\alpha(w)=0$.
For all $p,r\in\Sigma$, actual compositions give
$c_p d_r$ equal to multiplication by $tpr$ on $B$ and
$d_r c_p$ equal to multiplication by $tpr$ on $I$.
For the latter assertion, its value on $g_j(s)$ is obtained from
$(t^{j+1}sp)g_0(r)$ in \eqref{eq:dualaction}; its value on $v$ is zero.
Thus the following identities hold in the algebra $\Delta$:
\begin{equation}\label{eq:relations}
 a_1b_w=a_wb_1,\qquad b_1a_w=b_wa_1,
 \qquad a_wb_w=b_wa_w=0.
\end{equation}

\subsection{Vectors, functionals, and derivatives}

Let $z$ be the vector $1\in S$ in $\mathsf U_0$, with zero in
the other coordinates, and put $z'=\rho_\alpha(a_1)z$.
Let $\theta:S\to k$ take the coefficient of $x_1\cdots x_q$.
Define $\phi:H_\alpha\to k$ by applying $\theta$ in
$\mathsf U_{L-1}$ and by zero on the other coordinates, and put
$\psi=\phi\rho_\alpha(b_w)$.
Thus $\psi$ is $f\mapsto\theta(f(w))$ on $\mathcal T_\alpha$
and vanishes on the other coordinates.
Equations~\eqref{eq:aaction}--\eqref{eq:baction} give
\begin{equation}\label{eq:endpoints}
 \rho_\alpha(a_w)z=0,\qquad
 \rho_\alpha(b_w)z'=0,\qquad
 \psi\rho_\alpha(a_1)=\psi\rho_\alpha(a_w)=0.
\end{equation}
For example, evaluating $s\mapsto\sigma_\alpha(s)u$ at $w$
gives zero. Also $b_wa_1=b_1a_w$ proves the second identity
from the first. The action of $a_w$ is zero on the whole fiber,
since each component contains $\sigma_\alpha(w)$.

In the fixed free basis of $H_R$, set
\[
 D_i(c)=
 \left.\frac{\partial\rho_\lambda(c)}{\partial\lambda_i}
 \right|_{\lambda=\alpha}\quad(c\in\Delta).
\]
The element $w$ in \eqref{eq:w}, and hence $a_w$ and $b_w$, is
held fixed during differentiation.
On the whole fiber,
\begin{equation}\label{eq:derivativeends}
 \phi D_i(b_w)=0,\qquad \psi D_i(a_w)=0.
\end{equation}
The evaluation map $f\mapsto f(w)$ in \eqref{eq:baction} is
independent of $\lambda$, which proves the first equality.
For the second, the only component detected by $\psi$ differentiates
$s\mapsto\sigma_\lambda(sw)u$ and then evaluates at $s=w$;
this is zero because $w^2=0$.
The middle components of both $D_i(a_w)$ and $D_i(b_w)$ are
multiplication by $x_i$, by \eqref{eq:sigmaaction}.
Finally, for $u\in\mathsf U_{L-2}=S$,
\begin{equation}\label{eq:finalderivative}
 \psi D_i(a_1)u=\theta(x_i u),
\end{equation}
since evaluating the derivative of
$s\mapsto\sigma_\lambda(s)u$ at $w$ differentiates
$\sigma_\lambda(w)u$.

\section{A nonzero ordinary Yoneda product}\label{sec:bar}

\subsection{The bar complex and coordinate extensions}

For $H=H_\alpha$, the ordinary bar resolution has terms
\[
 P_n=\Delta\otimes_k\Delta^{\otimes n}\otimes_k H
 \quad(n\geq0),
\]
with augmentation $c\otimes u\mapsto\rho_\alpha(c)u$.
Its differential multiplies each adjacent pair of algebra factors
and has the final face given by the action on $H$.
All signs are plus in characteristic two.
It is a free left $\Delta$-resolution: on its underlying augmented
$k$-complex, insertion of $1$ as the first factor is a contracting
homotopy, since adjacent terms cancel in $ds+sd$ and the remaining
term is the identity.
Applying $\Hom_\Delta(-,H)$ gives
\begin{equation}\label{eq:barcochains}
 C^n=\Hom_k(\Delta^{\otimes n},\End_k H).
\end{equation}
For $h\in C^{n-1}$, the differential is
\begin{align}
 (dh)(c_1,\ldots,c_n)
 ={}&\rho_\alpha(c_1)h(c_2,\ldots,c_n)\nonumber\\
 &+\sum_{i=1}^{n-1}
 h(c_1,\ldots,c_ic_{i+1},\ldots,c_n)\label{eq:bardifferential}\\
 &+h(c_1,\ldots,c_{n-1})\rho_\alpha(c_n).\nonumber
\end{align}
Differentiating the representation identity gives
\[
 D_i(cd)=\rho_\alpha(c)D_i(d)+D_i(c)\rho_\alpha(d).
\]
Thus $D_i$ is a bar one-cocycle. It represents the $i$th coordinate
extension: in the basis given by its submodule and quotient, the
action on \eqref{eq:jet} for $H_R$ is
\begin{equation}\label{eq:jetmatrix}
 c\longmapsto
 \begin{pmatrix}\rho_\alpha(c)&D_i(c)\\0&\rho_\alpha(c)\end{pmatrix}.
\end{equation}

We spell out the product convention.
For the coordinate extension with action \eqref{eq:jetmatrix}, lift a cocycle
$f\in\Hom_\Delta(P_n,H)$ as follows. On each free bar generator
$1\otimes c_1\otimes\cdots\otimes c_n\otimes u$, lift its value
into the second coordinate of the middle module, and extend
$\Delta$-linearly to $P_n$. In the differential of this lift,
evaluated on the free generators, the second coordinate is $df=0$.
The first coordinate is
\[
 (c_1,\ldots,c_{n+1})\longmapsto
 D_i(c_1)f(c_2,\ldots,c_{n+1}),
\]
because only the first face uses the upper-right block in
\eqref{eq:jetmatrix}.
This connecting class is the Yoneda product with the extension on
the left. Repeating this calculation shows that the ordered product
of the $q$ coordinate extensions is represented by
\begin{equation}\label{eq:cup}
 \Phi(c_1,\ldots,c_q)=D_q(c_1)D_{q-1}(c_2)\cdots D_1(c_q).
\end{equation}

\subsection{A functional on all cochains}

For $1\leq j\leq q$, define a word $W_j=(c_1,\ldots,c_q)$ as follows.
At an odd position the letter has type $a$ and at an even position
it has type $b$. The letter in position $j$ has coefficient $1$,
so it is $a_1$ or $b_1$; every other letter has coefficient $w$,
so it is $a_w$ or $b_w$.
Since $q=2L-3$ is odd, each such word starts and ends with type $a$.
Let $W_*$ be the alternating word of length $q$ given by
\[
 W_*=(b_w,a_w,b_w,\ldots,a_w,b_w).
\]
For any $f\in C^q$, put
\begin{equation}\label{eq:detector}
 Z(f)=\sum_{j=1}^q\psi f(W_j)z+\phi f(W_*)z'.
\end{equation}

\begin{lemma}\label{lem:boundary}
For every $h\in C^{q-1}$, one has $Z(dh)=0$.
\end{lemma}
\begin{proof}
We check every face in \eqref{eq:bardifferential}.
The left face of each $W_j$ vanishes by
$\psi\rho_\alpha(a_1)=\psi\rho_\alpha(a_w)=0$.
The right faces vanish by $\rho_\alpha(a_w)z=0$, except for
the right face of $W_q$, which ends in $a_1$.

An internal face not adjacent to the unique letter with coefficient
$1$ contains $a_wb_w$ or $b_wa_w$, and is zero by
\eqref{eq:relations}.
For an adjacent pair of positions $i,i+1$, the remaining face in
$W_i$ equals the remaining face in $W_{i+1}$: their products are
$a_1b_w=a_wb_1$ if $i$ is odd, and
$b_1a_w=b_wa_1$ if $i$ is even.
All the other arguments of $h$, as well as the vectors and
functionals, coincide. The two terms cancel in characteristic two.

The sole surviving face from these words is the right face of $W_q$,
namely
\[
 \psi h(a_w,b_w,\ldots,b_w)z'.
\]
The left face of $W_*$ is the same expression, since
$\phi\rho_\alpha(b_w)=\psi$, and cancels it.
All internal faces of $W_*$ vanish by \eqref{eq:relations}, and
its right face vanishes by $\rho_\alpha(b_w)z'=0$.
For $q=1$, there are no internal faces; the two surviving terms
are both $\psi h z'$ and cancel in the same way.
\end{proof}

\begin{lemma}\label{lem:pairing}
For the cocycle \eqref{eq:cup}, one has $Z(\Phi)=1$.
\end{lemma}
\begin{proof}
The first word is
$W_1=(a_1,b_w,a_w,\ldots,b_w,a_w)$.
Applying the factors of \eqref{eq:cup} from right to left, the first
$q-1=2L-4$ derivatives send $1\in\mathsf U_0$ successively through
\[
 \mathsf U_0,\ \mathsf V_1,\ \mathsf U_1,\ \mathsf V_2,
 \ \ldots,\ \mathsf V_{L-2},\ \mathsf U_{L-2}.
\]
At the $i$th step the vector is multiplied by $x_i$, by
\eqref{eq:aaction}--\eqref{eq:baction} and
$\partial\sigma_\lambda(w)/\partial\lambda_i=x_i$.
Thus it reaches $\mathsf U_{L-2}$ as $x_1\cdots x_{q-1}$.
Equation~\eqref{eq:finalderivative} gives
\[
 \psi\Phi(W_1)z=\theta(x_1\cdots x_q)=1.
\]
For $L=2$, the indicated sequence has no derivative steps before
the last factor, and the same equation follows directly from
\eqref{eq:finalderivative} with $q=1$.
Every $W_j$ with $j>1$ starts with $a_w$, so its contribution is
zero by $\psi D_q(a_w)=0$.
The contribution of $W_*$ is zero by $\phi D_q(b_w)=0$.
Their sum in \eqref{eq:detector} is therefore one.
\end{proof}

The two lemmas prove
\begin{equation}\label{eq:nonzero}
 [\Phi]\ne0\quad\text{in}\quad
 \Ext_\Delta^q(H_\alpha,H_\alpha)
 \qquad\text{for every }\alpha\in k^q.
\end{equation}
Indeed, every coboundary pairs to zero and $\Phi$ pairs to one.
The cochain formula \eqref{eq:cup} identifies this class with the
ordered product required in Proposition~\ref{prop:transfer}.

\section{The representation-dimension bound and the example}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The free family $X_R$ in Section~\ref{sec:family} has a complete
Hom family $H_R$ which is free and compatible with every coefficient
base change by Lemma~\ref{lem:fullhom}.
Equation~\eqref{eq:nonzero} gives its nonzero product of
$q=2L-3$ coordinate extensions at every point.
Since $M_L=B$ is a direct summand of $M$, Proposition~\ref{prop:transfer}
implies
\[
 \repdim\Gamma_L\geq q+2=2L-1.
\]
Proposition~\ref{prop:upper} gives $\gldim\Gamma_L\leq L$.

For the dimension calculation, \eqref{eq:hombasis} gives
\begin{equation}\label{eq:homdim}
 \dim_k\Hom_B(M_i,M_j)=
 \begin{cases}
 1+(j-1)2^{2L-2},&i\geq j,\\
 i2^{2L-2},&i<j.
 \end{cases}
\end{equation}
Summing by target $j$ yields
\begin{align*}
 \dim_k\Gamma_L
 &=\sum_{j=1}^L\left((L-j+1)(1+(j-1)2^{2L-2})
                +2^{2L-2}\frac{j(j-1)}2\right)\\
 &=\frac{L(L+1)}2+2^{2L-2}\frac{L(L^2-1)}3,
\end{align*}
using $\sum_{j=1}^L j=L(L+1)/2$ and
$\sum_{j=1}^L j^2=L(L+1)(2L+1)/6$.
This proves \eqref{eq:maindimension}.
\end{proof}

For the concrete module $M$, the transferred family also has an explicit
free description:
\begin{equation}\label{eq:transferredfamily}
 \Hom_{B_R}((M_i)_R,X_R)=\ann_{X_R}(J^i)
       =\text{the last $i$ layers of }X_R.
\end{equation}
For $i<L$, multiplication by $t^i$ forces the earlier layers to
vanish, and every element of $J^i$ kills the last $i$ layers.
For $i=L$, both sides are all of $X_R$ because $J^L=0$.
Thus $\Hom_{B_R}(M_R,X_R)$ is free of rank
$2^qL(L+1)/2$ over $R$ on the whole parameter space.

For $L=4$, the construction is
\[
 \Sigma=k[x_0,\ldots,x_5]/(x_0^2,\ldots,x_5^2),\qquad
 B=k1\oplus t\Sigma\oplus t^2\Sigma\oplus t^3\Sigma,
 \qquad t^4=0,
\]
\[
 \Gamma_4=\End_B(B/J\oplus B/J^2\oplus B/J^3\oplus B)^{\op}.
\]
Here $\dim_k B=193$ and $\dim_k M=388$.
The matrix of Hom dimensions, with source indices in the rows and
target indices in the columns, is
\[
 \begin{pmatrix}
 1&64&64&64\\
 1&65&128&128\\
 1&65&129&192\\
 1&65&129&193
 \end{pmatrix}.
\]
Its entries sum to $1290$.
Equations~\eqref{eq:mainbounds} give the strict inequality
\[
 \repdim\Gamma_4\geq7>6\geq\gldim\Gamma_4+2.
\]

\begin{corollary}
For every real constant $c$, there is a finite-dimensional algebra $A$
over $\overline{\mathbf F}_2$ with finite global dimension such that
$\repdim A>\gldim A+c$.
\end{corollary}
\begin{proof}
Choose an integer $L\geq2$ with $L-1>c$ and take $A=\Gamma_L$.
Theorem~\ref{thm:main} gives
$\repdim\Gamma_L-\gldim\Gamma_L\geq L-1>c$.
\end{proof}

% END ORIGINAL BODY RD1_counterexample
\clearpage
\endgroup

\clearpage
\part{Quotients of commutative Artin algebras (2008)}
\begingroup
\LocalContents{rdtwo}
% BEGIN ORIGINAL BODY RD2_counterexample
\section{Introduction}

Auslander introduced representation dimension in 1971 to measure the departure of an Artin algebra from finite representation type \cite{Aus71}.
Let \(k\) be a field and write \(\D=\Hom_k(-,k)\) for vector-space duality.
For a finite-dimensional \(k\)-algebra \(C\), give \(\D C\) the left action
\((cf)(d)=f(dc)\) for \(c,d\in C\) and \(f\in\D C\).
If \(M\) is a finite-dimensional left \(C\)-module, then \(\add M\) denotes the modules isomorphic to direct summands of finite direct sums of \(M\).
The module \(M\) is a generator-cogenerator when \(C\oplus\D C\in\add M\).
The representation dimension is
\[
 \repdim C=\inf\{\,\gldim\End_C(M):C\oplus\D C\in\add M\,\}.
\]
Auslander's characterization says that \(C\) has finite representation type if and only if \(\repdim C\leq2\).
Iyama proved that representation dimension is finite for every Artin algebra \cite{Iya03}.

Rouquier proved \(\repdim\bigwedge(k^n)=n+1\) for \(n\geq1\), establishing arbitrarily large values \cite{Rou06}.
His proof relates representation dimension to the dimension of a triangulated category.
Oppermann developed a method using parameter families of modules: a lattice detecting nonzero extensions in degree \(d\) on a Zariski-dense set of parameters gives a representation-dimension bound of \(d+2\) \cite{Opp09}.

Ringel's 2008 survey records that representation dimension can increase under a quotient in the noncommutative case, citing Auslander's original notes \cite{Rin08s}.
The corresponding problem for commutative Artin algebras is stated separately in Ringel's problem list, dated 2 February 2008 \cite{Rin08p}:
\[
 \text{if \(C\) is commutative and \(\mathfrak a\) is an ideal, is }
 \repdim(C/\mathfrak a)\leq\repdim C?
\]
The list uses a normalization obtained by subtracting two for nonsemisimple algebras; this does not change the displayed comparison for the algebras considered here.
We give a negative answer.

\begin{theorem}\label{thm:main}
Let \(k\) be any field of characteristic two.
There is a commutative local symmetric \(k\)-algebra \(A\) with
\(\dim_k A=34\) and \(\dim_k\soc A=1\) such that, for \(B=A/\soc A\),
\[
 \dim_k B=33,\qquad
 \repdim A\leq4<5\leq\repdim B.
\]
\end{theorem}

The algebra \(A\) is given by the multiplication table in Section~\ref{sec:algebra}.
In particular, the theorem applies over \(\mathbb F_2\).
It therefore disproves the quotient inequality for commutative Artin algebras.

Auslander's bound states that the representation dimension of a nonsemisimple self-injective algebra is at most its Loewy length; see \cite[Lemma~2.3(2)]{Xi00}.
Erdmann, Holm, Iyama and Schr\"oer showed that, for a basic algebra \(C\) and an indecomposable projective-injective summand \(P\) of \(C\), a bound of three for \(C/\soc P\) gives the same upper bound for \(C\) \cite[Proposition~1.2]{EHIS04}.
For an indecomposable algebra \(C\) and an indecomposable projective-injective left ideal \(P\), Xi subsequently proved
\[
 \repdim C\leq\repdim(C/\soc P)
\]
when the right-hand side is at least two \cite[Proposition~5.1(2)]{Xi06}.
Theorem~\ref{thm:main} gives a strict instance of this inequality with \(P=A\).

In commutative algebra, quotients of Artinian Gorenstein local rings by their one-dimensional socles were studied by Teter \cite{Tet74}.
Huneke and Vraciu gave further criteria for such covers \cite{HV06}, and Elias and Silva Takatuji treated equicharacteristic Teter covers over fields of arbitrary characteristic \cite{EST17}.
Our algebra \(A\) is an explicit symmetric cover of this kind.
Its representation dimension is bounded above using the generator-cogenerator
\[
 A\oplus\rad A\oplus(\rad A)^2\oplus(\rad A)^3.
\]
We prove the required global-dimension bound directly.

The quotient \(B\) is the \(33\)-dimensional commutative algebra in the author's earlier work on representation dimension of idempotent corners \cite{Tang26}.
The parameter family and extension calculation used for its lower bound originate there.
Here we construct the commutative socle cover and give the full comparison with its quotient.
Sections~\ref{sec:family} and~\ref{sec:bar} compute the complete Hom spaces of the family and a nonzero ordinary threefold Yoneda product.
Section~\ref{sec:lower} transfers that product to every generator-cogenerator and performs two dimension shifts.

Unless a coefficient ring is specified, algebras and modules are finite dimensional over the indicated field, and modules are left modules.
For a commutative \(k\)-algebra \(T\) and a \(k\)-algebra or module \(V\), write \(V_T=T\otimes_kV\).
For a field \(K\), write \(\D_K=\Hom_K(-,K)\).
We write \(\rad C\) for the Jacobson radical, \(\rad V=(\rad C)V\) for the radical of a \(C\)-module, and \(\soc V=\{v\in V:(\rad C)v=0\}\) for its socle.
The ideal \(\ann_CV\) consists of the elements of \(C\) that annihilate \(V\).
The symbols \(\pd_CV\) and \(\gldim C\) denote projective dimension and global dimension.
The category of finite-dimensional left \(C\)-modules is denoted by \(C\text{-}\mathrm{mod}\).
We use opposite endomorphism algebras so that \(\Hom_C(M,-)\) has its left action by precomposition.

For a finite-dimensional algebra \(C\), global dimension is determined by the projective dimensions of its simple modules.
To see this, take a composition series \(0=C_0\subset C_1\subset\cdots\subset C_s=C\) of the left regular module.
The radical annihilates each simple quotient, so
\((\rad C)C_i\subseteq C_{i-1}\) and \((\rad C)^s=0\).
Every left \(C\)-module \(V\), including an infinite-dimensional one, therefore has a finite filtration by the submodules \((\rad C)^iV\).
Each layer is a module over the semisimple algebra \(C/\rad C\), hence a direct sum of simple modules.
A common bound on their projective dimensions bounds every layer, by taking direct sums of projective resolutions, and then bounds \(V\), by the long exact Ext sequences of the filtration.

Finite-dimensional Ext groups detect this bound.
Indeed, if a finite-dimensional module has projective dimension greater than \(d\), its nonprojective \(d\)-th syzygy admits a finite free epimorphism onto it that does not split.
The finite-dimensional kernel of that epimorphism yields a nonzero first extension of the syzygy, and dimension shifting yields a nonzero extension in degree \(d+1\) of the original module.
Vector-space duality identifies
\(\Ext^n_C(U,V)\) with \(\Ext^n_{C^\op}(\D V,\D U)\) for finite-dimensional \(U,V\).
Thus the usual left and right global dimensions agree, and we may compute representation dimension with \(\End_C(M)^\op\).

\section{The algebra and its upper bound}\label{sec:algebra}

Put
\[
 \Sigma=k[x_0,x_1,x_2,x_3]/(x_0^2,x_1^2,x_2^2,x_3^2),
 \qquad z=x_0x_1x_2x_3.
\]
Let \(\tau:\Sigma\to k\) take the coefficient of \(z\).
The squarefree monomials \(x_U=\prod_{i\in U}x_i\), for \(U\subseteq\{0,1,2,3\}\), form a basis.
For two such subsets,
\[
 \tau(x_Ux_V)=
 \begin{cases}
 1,&V=\{0,1,2,3\}\setminus U,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Thus \((s,u)\mapsto\tau(su)\) is a nondegenerate symmetric pairing, and
\(\tau(1)=0\), \(\tau(z)=1\).

Define
\begin{equation}\label{eq:Aspace}
 A=k1\oplus t\Sigma\oplus t^2\Sigma\oplus k\omega.
\end{equation}
Here \(t\Sigma\) and \(t^2\Sigma\) denote labelled vector-space copies of \(\Sigma\).
Take \(1\) as the identity, let \(\omega\) annihilate \(t\Sigma\), \(t^2\Sigma\), and \(k\omega\), and set
\begin{equation}\label{eq:Amult}
 (ts)(tu)=t^2su,\qquad
 (ts)(t^2u)=\tau(su)\omega,\qquad
 (t^2s)(t^2u)=0
 \quad(s,u\in\Sigma).
\end{equation}
Extend these rules by commutativity and bilinearity.

\begin{lemma}\label{lem:A}
The multiplication \eqref{eq:Amult} makes \(A\) a commutative local symmetric algebra.
For \(J=\rad A\), one has
\[
 \begin{split}
 J&=t\Sigma\oplus t^2\Sigma\oplus k\omega,\\
 J^2&=t^2\Sigma\oplus k\omega,\qquad
 J^3=k\omega,\qquad J^4=0,\qquad
 \soc A=k\omega.
 \end{split}
\]
In particular, \(\dim_k A=34\).
\end{lemma}

\begin{proof}
Associativity can be checked on the four summands in \eqref{eq:Aspace}.
Triples containing \(1\) satisfy it by the identity rule.
If a triple has a factor \(\omega\) and no factor \(1\), both bracketings vanish.
For factors from \(t\Sigma\) and \(t^2\Sigma\), the only potentially nonzero triple has all three factors in \(t\Sigma\); its bracketings are
\[
 ((ts)(tu))(tv)=\tau(suv)\omega=(ts)((tu)(tv)).
\]
Every other such triple has total degree at least four and vanishes in both bracketings.
This proves associativity.

The stated subspace \(J\) is an ideal, is nilpotent, and has quotient \(k\), so it is the Jacobson radical.
The multiplication gives the claimed inclusions for its powers; equality follows from
\[
 t^2s=(t1)(ts),\qquad
 \omega=(t1)(t^2z)=(t1)(t1)(tz).
\]
To compute the socle, write \(a=c1+ts+t^2u+d\omega\) and suppose \(Ja=0\).
Multiplication by \(\omega\) gives \(c=0\).
If \(s\ne0\), choose \(v\) with \(\tau(sv)\ne0\); then \((t^2v)a\ne0\), a contradiction.
Thus \(s=0\), and multiplication by \(tv\), with \(\tau(uv)\ne0\) when \(u\ne0\), gives \(u=0\).
Therefore \(\soc A=k\omega\).

Let \(\ell:A\to k\) extract the coefficient of \(\omega\).
The pairing \(\ell(ab)\) pairs \(1\) with \(\omega\) and \(t\Sigma\) with \(t^2\Sigma\) by \(\tau\); these pairings are nondegenerate.
Consequently
\[
 A\longrightarrow\D A,\qquad
 a\longmapsto[b\longmapsto\ell(ba)]
\]
is an isomorphism of \(A\)-bimodules.
This is the defining symmetric form.
Finally \(\dim_k\Sigma=16\), so \(\dim_k A=1+16+16+1=34\).
\end{proof}

The socle quotient is
\begin{equation}\label{eq:B}
 B=A/k\omega=k1\oplus t\Sigma\oplus t^2\Sigma.
\end{equation}
Its positive-degree multiplication is \((ts)(tu)=t^2su\); all products of total degree at least three vanish.
Thus \(\dim_kB=33\).

\begin{proposition}\label{prop:upper}
For \(M_A=A\oplus J\oplus J^2\oplus J^3\), one has
\[
 \gldim\End_A(M_A)^\op\leq4.
\]
In particular, \(\repdim A\leq4\).
\end{proposition}

\begin{proof}
The module \(\D A\) is injective, since
\[
 \Hom_A(X,\D A)\simeq\Hom_k(X,k).
\]
The isomorphism evaluates at \(1\); its inverse sends a functional \(h\) to
\(x\mapsto[a\mapsto h(ax)]\).
The functor on the right is exact.
By Lemma~\ref{lem:A}, \(A\simeq\D A\), so \(A\) is injective.

Every nonzero submodule of \(A\) meets \(k\omega\): its last nonzero radical power is killed by \(J\) and therefore lies in \(\soc A\).
Each of \(A,J,J^2,J^3\) consequently has the same simple essential socle and is indecomposable.
Their dimensions \(34,33,17,1\) make them pairwise nonisomorphic.
Write \(J^0=A\).
Every map \(J^m\to J^n\), composed with \(J^n\hookrightarrow A\), extends to an endomorphism of \(A\), by injectivity.
It is therefore multiplication by some \(c\in A\).
In particular,
\begin{equation}\label{eq:EndJn}
 \End_A(J^n)\simeq A/\ann_A(J^n)
 \qquad(0\leq n\leq3),
\end{equation}
which is a local algebra with residue field \(k\).
Two consequences will be used:
\begin{align}
 m>n&\ \Longrightarrow\
 \im(J^m\longrightarrow J^n)\subseteq J^{n+1},\label{eq:deeper}\\
 f\in\rad\End_A(J^n)&\ \Longleftrightarrow\
 \im f\subseteq J^{n+1}.\label{eq:diagonal}
\end{align}
For \eqref{eq:deeper}, multiplication by \(c\) preserves \(J^m\).
For \eqref{eq:diagonal}, a noninvertible multiplication map has a nonunit representative \(c\), since a unit acts invertibly on \(J^n\).
Hence \(c\in J\).
Conversely, an endomorphism with image in the proper submodule \(J^{n+1}\) cannot be invertible.

Put \(\Lambda_A=\End_A(M_A)^\op\) and
\[
 P_n=\Hom_A(M_A,J^n),\qquad
 S_n=P_n/\rad P_n\quad(0\leq n\leq3),\qquad P_4=0.
\]
The \(P_n\) are the pairwise nonisomorphic indecomposable projective left \(\Lambda_A\)-modules.
Let \(e_m\) be the idempotent corresponding to the projection of \(M_A\) onto \(J^m\).
Then
\[
 e_mP_n=\Hom_A(J^m,J^n),\qquad
 e_mS_n=
 \begin{cases} k,&m=n,\\0,&m\ne n.\end{cases}
\]
We justify the radical description giving the displayed simple supports.
If \(m\ne n\), a composite
\(J^m\xrightarrow{f}J^n\xrightarrow{g}J^m\) cannot be invertible:
otherwise \((gf)^{-1}g\) retracts \(f\), so indecomposability forces \(J^m\simeq J^n\).
By \eqref{eq:EndJn}, \(gf\) belongs to the radical of the local ring \(\End_A(J^m)\), and \(1-gf\) is invertible.
Regard \(f\) as a single block in \(\End_A(M_A)\).
For any \(h\in\End_A(M_A)\), place \(J^m\) first in the direct sum.
The matrix \(1-hf\) is block triangular with diagonal blocks \(1-gf\) and the identity, where \(g\) is the component of \(h\) from \(J^n\) to \(J^m\).
Hence \(1-hf\) is invertible for every \(h\), which puts \(f\) in \(\rad\End_A(M_A)\).
Indeed, a maximal left ideal not containing \(f\) would contain \(1-hf\) for some \(h\), contradicting invertibility.
The same argument handles a noninvertible diagonal block: every \(gf\) then lies in the radical of its local endomorphism ring.
Taking the four diagonal residue classes gives a surjective algebra map
\(\End_A(M_A)\to k^4\), since all diagonal cross terms factor through different summands and vanish in the local residue rings.
Its kernel is the sum of the blocks just proved radical.
Conversely, the four coordinate maps to \(k\) have maximal left ideals as kernels, so their intersection contains the Jacobson radical.
Thus this kernel is exactly the radical.
The quotient of \(\Lambda_A\) by its radical is also \(k^4\), proving the formulas for \(e_mS_n\).

The inclusions \(J^{n+1}\hookrightarrow J^n\) induce injections \(P_{n+1}\hookrightarrow P_n\).
Define
\[
 \Delta_n=P_n/P_{n+1}\qquad(0\leq n\leq3),
\]
using these specified injections.
Thus \(\pd_{\Lambda_A}\Delta_n\leq1\), and \(\Delta_3=P_3\) is projective.
The image of \(P_{n+1}\) lies in \(\rad P_n\): off-diagonal components are radical, and a diagonal component has image in \(J^{n+1}\subsetneq J^n\).
It follows that \(\Delta_n\) has simple top \(S_n\).

The functor \(V\mapsto e_mV\) is exact, since it takes the image of an idempotent.
Equations~\eqref{eq:deeper} and~\eqref{eq:diagonal} give
\[
 e_m\Delta_n=0\quad(m>n),\qquad e_n\Delta_n=k.
\]
The surjection \(e_n\Delta_n\to e_nS_n\) is therefore an isomorphism, so
\(e_n\rad\Delta_n=0\).
By exactness of all the \(e_m\), the composition factors of \(\rad\Delta_n\) are among \(S_0,\ldots,S_{n-1}\).
For \(n=0\) this says \(\Delta_0=S_0\), whence \(\pd S_0\leq1\).
Inductively, if \(\pd S_m\leq m+1\) for \(m<n\), a composition series gives
\(\pd\rad\Delta_n\leq n\).
The exact sequence
\[
 0\longrightarrow\rad\Delta_n\longrightarrow\Delta_n
 \longrightarrow S_n\longrightarrow0
\]
then gives
\[
 \pd S_n\leq
 \max\{\pd\Delta_n,1+\pd\rad\Delta_n\}\leq n+1.
\]
These are all the simple \(\Lambda_A\)-modules.
The radical-filtration argument above therefore gives \(\gldim\Lambda_A\leq4\).
Finally \(A\simeq\D A\) and \(A\) is a summand of \(M_A\), so \(M_A\) is a generator-cogenerator.
\end{proof}

\section{A parameter family and its Hom spaces}\label{sec:family}

From now on \(\operatorname{char}k=2\).
Put
\[
 S=k[x_1,x_2,x_3]/(x_1^2,x_2^2,x_3^2),\qquad
 R=k[\lambda_1,\lambda_2,\lambda_3],\qquad N_R=S\otimes_kR.
\]
Give \(N_R\) a \(\Sigma_R=\Sigma\otimes_kR\)-action by letting \(x_i\) act by multiplication for \(1\leq i\leq3\) and letting \(x_0\) act by
\[
 c_\lambda=\lambda_1x_1+\lambda_2x_2+\lambda_3x_3.
\]
All these operators commute and \(c_\lambda^2=0\), because the characteristic is two and \(x_i^2=0\).
They therefore satisfy the defining relations of \(\Sigma\).
Write \(\sigma_\lambda(s)\) for the resulting operator of \(s\in\Sigma_R\).

For a commutative \(k\)-algebra \(T\) and a \(\Sigma_T\)-module \(N\), define a \(B_T\)-module \(F(N)=N^3\) by
\begin{equation}\label{eq:F}
 (c+ts+t^2u)(n_0,n_1,n_2)
 =(cn_0,\ cn_1+sn_0,\ cn_2+sn_1+un_0).
\end{equation}
Here \(c\in T\), \(s,u\in\Sigma_T\), and juxtaposition denotes the \(\Sigma_T\)-action on \(N\).
Multiplication of the corresponding lower triangular matrices gives the matrix of
\[
 (c+ts+t^2u)(d+ts'+t^2u')
 =cd+t(cs'+ds)+t^2(cu'+du+ss').
\]
This verifies the module axioms.
In particular,
\[
 X_R=F(N_R)
\]
is \(R\)-free of rank \(24\).

We next compute the Hom spaces from \(I=\D B\).
For \(s\in\Sigma\), define \(g_0(s),g_1(s),v\in I\) by
\[
 g_0(s)(t^2u)=\tau(us),\qquad
 g_1(s)(tu)=\tau(us),\qquad v(1)=1,
\]
with each functional zero on all the other summands of \eqref{eq:B}.
The perfect pairing \(\tau\) gives
\[
 I=g_0(\Sigma)\oplus g_1(\Sigma)\oplus kv.
\]
The dual action is \((c\xi)(d)=\xi(dc)\), for \(c,d\in B\) and \(\xi\in I\).
For \(b,s\in\Sigma\), it gives
\begin{equation}\label{eq:Iaction}
\begin{array}{c|ccc}
 &g_0(s)&g_1(s)&v\\ \hline
 tb&g_1(bs)&\tau(bs)v&0\\
 t^2b&\tau(bs)v&0&0.
\end{array}
\end{equation}
For example, \(((tb)g_0(s))(tu)=\tau(ubs)\), and its values on \(1\) and \(t^2\Sigma\) are zero.
The other entries follow by evaluation on the same three summands.
These formulas also define \(I_T=\Hom_T(B_T,T)\) after any commutative base change.

\begin{lemma}\label{lem:Hom}
For every commutative \(k\)-algebra \(T\) and every \(\Sigma_T\)-module \(N\), there is a natural isomorphism
\[
 \Hom_{B_T}(I_T,F(N))
 \simeq N\oplus\Hom_T(\Sigma_T,N).
\]
The pair \((m,f)\) corresponds to the map
\begin{equation}\label{eq:Homformula}
 g_0(s)\longmapsto(0,sm,f(s)),\qquad
 g_1(s)\longmapsto(0,0,sm),\qquad v\longmapsto0.
\end{equation}
\end{lemma}

\begin{proof}
Let \(h:I_T\to F(N)\) be \(B_T\)-linear.
Since \(tv=0\) and \(t=t1\) shifts the three coordinates by the identity, write \(h(v)=(0,0,w)\).
Write \(h(g_0(s))=(a(s),b(s),f(s))\).
The equality \(t^2g_0(s)=\tau(s)v\) gives \(a(s)=\tau(s)w\).
In particular \(a(1)=0\).
Using \((t^2z)g_0(1)=v\) now gives
\[
 h(v)=(t^2z)h(g_0(1))=(0,0,za(1))=0.
\]
Hence \(w=0\), and \(a(s)=0\) for all \(s\).
Since \(g_1(s)=tg_0(s)\), one obtains \(h(g_1(s))=(0,0,b(s))\).
The relation \((tu)g_0(s)=g_1(us)\) implies \(b(us)=u b(s)\).
Putting \(s=1\) shows \(b(u)=um\), where \(m=b(1)\).
The last coordinate \(f\) is \(T\)-linear.

Conversely, take any \(m\in N\) and \(f\in\Hom_T(\Sigma_T,N)\).
The only potentially nonzero compatibility in the first row of \eqref{eq:Iaction} is
\[
 (tu)(0,sm,f(s))=(0,0,usm)=h(g_1(us)).
\]
The image of \((tu)g_1(s)\) is zero, as is the action of \(tu\) on its last-coordinate image.
For the second row both sides are zero, because the first coordinate of \(h(g_0(s))\) and \(h(v)\) vanish.
The action on \(v\) and the unit action also agree.
Thus \eqref{eq:Homformula} gives every \(B_T\)-linear map, uniquely.
\end{proof}

Set
\[
 G=B\oplus I,\qquad \Gamma=\End_B(G)^\op,\qquad
 E_R=\Hom_{B_R}(G_R,X_R).
\]
Evaluation on the \(B_R\)-summand and Lemma~\ref{lem:Hom} give coordinates
\begin{equation}\label{eq:Ecoords}
 E_R=N_R^3\oplus N_R\oplus\Hom_R(\Sigma_R,N_R),
 \qquad (u_0,u_1,u_2;m,f).
\end{equation}
Thus \(E_R\) is \(R\)-free of rank \(3\cdot8+8+16\cdot8=160\).
Since \(\Sigma_R\) is finite free and the formulas hold over every \(T\), they give canonical isomorphisms
\begin{equation}\label{eq:Ebasechange}
 E_R\otimes_RT
 \simeq\Hom_{B_T}(G_T,X_R\otimes_RT)
\end{equation}
for every commutative \(R\)-algebra \(T\).

For \(p\in\Sigma\), define \(B\)-linear maps \(C_p:I\to B\) and \(G_p:B\to I\) by
\begin{equation}\label{eq:CG}
 C_p(g_0(s))=tsp,\quad C_p(g_1(s))=t^2sp,\quad C_p(v)=0,
 \qquad G_p(1)=g_0(p).
\end{equation}
The map \(G_p\) is extended \(B\)-linearly.
For \(C_p\), the nonzero compatibility is
\[
 C_p((tb)g_0(s))=t^2bsp=(tb)C_p(g_0(s)).
\]
The other actions in \eqref{eq:Iaction} give zero on both sides, so \(C_p\) is also \(B\)-linear.
For \(p,r\in\Sigma\), direct evaluation on \(B\) and on the three summands of \(I\), respectively, gives
\begin{equation}\label{eq:CGcomp}
 C_pG_r=tpr\cdot\operatorname{id}_B,\qquad
 G_rC_p=tpr\cdot\operatorname{id}_I.
\end{equation}
For the second identity, the values on \(g_0(s),g_1(s),v\) are \(g_1(prs),\tau(prs)v,0\).
We regard these maps as off-diagonal endomorphisms of \(G\), extended by zero on their other source summands.
They also extend over every coefficient field.

The precomposition action \(\rho_\lambda\) of \(\Gamma\) on \eqref{eq:Ecoords} satisfies
\begin{align}
 \rho_\lambda(C_p^\op)(u_0,u_1,u_2;m,f)
 &=(0,0,0;\sigma_\lambda(p)u_0,\
       [s\mapsto\sigma_\lambda(sp)u_1]),\label{eq:Caction}\\
 \rho_\lambda(G_p^\op)(u_0,u_1,u_2;m,f)
 &=(0,\sigma_\lambda(p)m,f(p);0,0).\label{eq:Gaction}
\end{align}
Indeed the first formula is the composite of the map \(B_R\to X_R\), specified by \((u_0,u_1,u_2)\), with \(C_p\); the second evaluates \eqref{eq:Homformula} at \(g_0(p)\).
In the fixed squarefree monomial bases, the action of every element of \(\Gamma\) has polynomial entries in \(\lambda_1,\lambda_2,\lambda_3\).

\section{A nonzero threefold extension}\label{sec:bar}

Fix a field extension \(K/k\) and a point
\(\alpha=(\alpha_1,\alpha_2,\alpha_3)\in K^3\).
Extend \(\sigma_\lambda\) and \(\rho_\lambda\) to \(K[\lambda_1,\lambda_2,\lambda_3]\).
Let \(X_\alpha\) and \(E_\alpha\) be the specializations of \(X_R\) and \(E_R\) at \(\alpha\), and put
\[
 q=x_0+\alpha_1x_1+\alpha_2x_2+\alpha_3x_3\in\Sigma_K.
\]
Then \(q^2=0\) in \(\Sigma_K\) and \(\sigma_\alpha(q)=0\).
Throughout differentiation below, \(q\) is this fixed element.
In \(\Gamma_K\), define
\[
 a_0=C_1^\op,\qquad a=C_q^\op,\qquad
 b_0=G_1^\op,\qquad b=G_q^\op.
\]
The subscripts on \(a_0,b_0\) indicate coefficient-one block maps.
By \eqref{eq:CGcomp}, the following are identities in \(\Gamma_K\):
\begin{equation}\label{eq:relations}
 a_0b=ab_0,\qquad b_0a=ba_0,\qquad ab=ba=0.
\end{equation}
For example, \(a_0b=(G_qC_1)^\op=(G_1C_q)^\op=ab_0\).
The zero products contain the factor \(q^2\).

Write \(\rho=\rho_\alpha\) for the action on \(E=E_\alpha\).
Take
\[
 u=(1,0,0;0,0),\qquad
 u'=\rho(a_0)u=(0,0,0;1,0).
\]
Let \(\theta:S_K\to K\) extract the coefficient of \(x_1x_2x_3\), and define functionals on \(E\) by
\[
 \psi(u_0,u_1,u_2;m,f)=\theta(u_2),\qquad
 \varphi=\psi\rho(b).
\]
By \eqref{eq:Gaction},
\(\varphi(u_0,u_1,u_2;m,f)=\theta(f(q))\).
Equations~\eqref{eq:Caction}--\eqref{eq:Gaction} and \(\sigma_\alpha(q)=0\) give
\begin{equation}\label{eq:endpoints}
 \rho(a)=0,\quad \rho(b)u'=0,\quad
 \varphi\rho(a_0)=0,\quad \varphi\rho(a)=0,\quad
 \psi\rho(b)=\varphi.
\end{equation}
For the third identity, evaluation of the last coordinate of
\(\rho(a_0)(u_0,u_1,u_2;m,f)\) at \(q\) gives \(\sigma_\alpha(q)u_1=0\).

\subsection{The ordinary bar complex}

For a left \(\Gamma_K\)-module \(E\), its bar resolution has free terms
\[
 P_n=\Gamma_K\otimes_K\Gamma_K^{\otimes n}\otimes_KE
 \qquad(n\geq0),
\]
augmentation \(d_0:P_0\to E\), \(x\otimes v\mapsto\rho(x)v\), and, for \(n\geq1\), differential
\begin{align*}
 d_n(x_0\otimes\cdots\otimes x_n\otimes v)
 &=
 \sum_{j=0}^{n-1}
 x_0\otimes\cdots\otimes x_jx_{j+1}
       \otimes\cdots\otimes x_n\otimes v\\
 &\quad+x_0\otimes\cdots\otimes x_{n-1}\otimes\rho(x_n)v.
\end{align*}
All signs are positive because \(\operatorname{char}K=2\).
Each composition of two faces occurs twice, so \(d_{n-1}d_n=0\).
Exactness follows from the \(K\)-linear contraction which inserts \(1\) at the beginning:
\[
 s_n(x_0\otimes\cdots\otimes x_n\otimes v)
 =1\otimes x_0\otimes\cdots\otimes x_n\otimes v,\qquad
 s_{-1}(v)=1\otimes v.
\]
The first face of \(d_{n+1}s_n\) is the identity and its other faces cancel those of \(s_{n-1}d_n\).
Applying \(\Hom_{\Gamma_K}(-,E)\) gives the ordinary cochain complex
\[
 C^n=\Hom_K(\Gamma_K^{\otimes n},\End_K(E))
\]
computing \(\Ext^n_{\Gamma_K}(E,E)\).
In particular, for any \(f\in C^2\),
\begin{equation}\label{eq:barboundary}
 (df)(x,y,z)=\rho(x)f(y,z)+f(xy,z)+f(x,yz)+f(x,y)\rho(z).
\end{equation}

Define a \(K\)-linear functional \(Z:C^3\to K\) by
\begin{equation}\label{eq:Z}
 \begin{split}
 Z(F)={}&\varphi F(a_0,b,a)u+\varphi F(a,b_0,a)u\\
        &+\varphi F(a,b,a_0)u+\psi F(b,a,b)u'.
 \end{split}
\end{equation}

\begin{lemma}\label{lem:boundary}
For every ordinary two-cochain \(f\in C^2\), one has \(Z(df)=0\).
\end{lemma}

\begin{proof}
Substitute \eqref{eq:relations} and \eqref{eq:endpoints} into each of the four instances of \eqref{eq:barboundary}.
They give
\begin{align*}
 \varphi(df)(a_0,b,a)u
   &=\varphi f(a_0b,a)u,\\
 \varphi(df)(a,b_0,a)u
   &=\varphi f(ab_0,a)u+\varphi f(a,b_0a)u,\\
 \varphi(df)(a,b,a_0)u
   &=\varphi f(a,ba_0)u+\varphi f(a,b)u',\\
 \psi(df)(b,a,b)u'
   &=\varphi f(a,b)u'.
\end{align*}
For the first line, the initial term vanishes by \(\varphi\rho(a_0)=0\), the third by \(ba=0\), and the final term by \(\rho(a)u=0\).
For the second line, the first and final terms vanish by \(\varphi\rho(a)=0\) and \(\rho(a)u=0\).
For the third, the initial term vanishes by \(\varphi\rho(a)=0\), the second by \(ab=0\), and its final term uses \(\rho(a_0)u=u'\).
For the fourth, both internal products vanish, the final term vanishes by \(\rho(b)u'=0\), and the initial term uses \(\psi\rho(b)=\varphi\).
The six terms on the right cancel in three pairs by \eqref{eq:relations} and characteristic two.
\end{proof}

\subsection{Coordinate extensions and their product}

Under the fixed free coordinates \eqref{eq:Ecoords}, define
\[
 D_i(x)=
 \left.\frac{\partial\rho_\lambda(x)}{\partial\lambda_i}\right|_{\lambda=\alpha}
 \quad(x\in\Gamma_K,\ 1\leq i\leq3).
\]
Differentiating the representation identity gives
\begin{equation}\label{eq:derivation}
 D_i(xy)=\rho(x)D_i(y)+D_i(x)\rho(y).
\end{equation}
Thus each \(D_i\) is a bar one-cocycle.
Let \(T_i=K[\epsilon]/(\epsilon^2)\), made an \(R\)-algebra by
\(\lambda_j\mapsto\alpha_j+\delta_{ij}\epsilon\), where \(\delta_{ij}\) is the Kronecker delta.
By \eqref{eq:Ebasechange}, specialization gives an exact sequence of \(\Gamma_K\)-modules
\begin{equation}\label{eq:xi}
 0\longrightarrow E\longrightarrow E_R\otimes_RT_i
 \longrightarrow E\longrightarrow0.
\end{equation}
The injection multiplies a lift by \(\epsilon\), and the surjection reduces modulo \(\epsilon\).
In the ordered coordinates \((\epsilon E,E)\), the action on the middle term is
\[
 \begin{pmatrix}\rho(x)&D_i(x)\\0&\rho(x)\end{pmatrix}.
\]
Consequently \eqref{eq:xi} represents the class
\(\xi_i=[D_i]\in\Ext^1_{\Gamma_K}(E,E)\).

We describe the cup product convention explicitly.
For a one-cocycle \(D\), the cochain \(P_1\to E\) sends
\(x_0\otimes x_1\otimes v\) to \(\rho(x_0)D(x_1)v\).
A degree-one lift is
\[
 L_{D,n}:P_{n+1}\longrightarrow P_n,\qquad
 x_0\otimes\cdots\otimes x_{n+1}\otimes v
 \longmapsto x_0\otimes\cdots\otimes x_n\otimes D(x_{n+1})v.
\]
For \(n\geq1\), the faces preceding the final two factors agree term by term in
\(d_nL_{D,n}=L_{D,n-1}d_{n+1}\).
The remaining equality is
\[
 D(x_nx_{n+1})+D(x_n)\rho(x_{n+1})
 =\rho(x_n)D(x_{n+1}),
\]
which is \eqref{eq:derivation}.
For \(n=0\), the augmentation composed with \(L_{D,0}\) is the stated cochain.
Composing these lifts shows that the Yoneda product
\(\xi_3\xi_2\xi_1\) is represented by the cocycle
\begin{equation}\label{eq:Phi}
 \Phi(x,y,z)=D_3(x)D_2(y)D_1(z).
\end{equation}

\begin{proposition}\label{prop:cup}
For every field extension \(K/k\) and every \(\alpha\in K^3\), the product
\[
 \xi_3\xi_2\xi_1\in\Ext^3_{\Gamma_K}(E_\alpha,E_\alpha)
\]
is nonzero.
\end{proposition}

\begin{proof}
We compute the four terms of \(Z(\Phi)\).
Because \(q\) is fixed, one has
\[
 \left.\partial_i\sigma_\lambda(q)\right|_\alpha
   =\text{multiplication by }x_i.
\]
For the first term, \eqref{eq:Caction}--\eqref{eq:Gaction} give successively
\[
 \begin{split}
 D_1(a)u&=(0,0,0;x_1,0),\\
 D_2(b)D_1(a)u&=(0,x_1x_2,0;0,0),\\
 D_3(a_0)D_2(b)D_1(a)u
   &=(0,0,0;0,[s\mapsto
       (\partial_3\sigma_\lambda(s)|_\alpha)x_1x_2]).
 \end{split}
\]
The functional \(\varphi\) evaluates the last coordinate at \(q\) and then takes the coefficient of \(x_1x_2x_3\).
The first term of \(Z(\Phi)\) is therefore \(1\).

For the second term, \(D_2(b_0)=0\), since both multiplication by \(1\) and evaluation at \(1\) in \eqref{eq:Gaction} are independent of \(\lambda\).
For the third term, \(\rho_\lambda(a_0)u=(0,0,0;1,0)\) is independent of \(\lambda\), so \(D_1(a_0)u=0\).
For the fourth term, \(D_1(b)u'=(0,x_1,0;0,0)\).
Applying \(D_2(a)\) puts the result in the last coordinate \(\Hom_K(\Sigma_K,S_K)\).
On that coordinate the action of \(b\) is evaluation at the fixed \(q\), so \(D_3(b)\) vanishes.
This term is also zero.
Hence
\[
 Z(\Phi)=1+0+0+0=1.
\]
Lemma~\ref{lem:boundary} shows that \(\Phi\) is not a boundary.
\end{proof}

\section{The lower bound for the quotient}\label{sec:lower}

We pass from \(G=B\oplus\D B\) to an arbitrary generator-cogenerator.
For \(0\ne h\in R\), write \(R_h=R[h^{-1}]\).

\begin{lemma}\label{lem:generic}
Let \(M\) be a finite-dimensional \(B\)-module and put
\[
 H_R=\Hom_{B_R}(M_R,X_R).
\]
There is a nonzero \(h\in R\) such that \(H_R\otimes_RR_h\) is finite free over \(R_h\) and, for every commutative \(R_h\)-algebra \(T\), the canonical map
\[
 H_R\otimes_RT
 \longrightarrow\Hom_{B_T}(M_T,X_R\otimes_RT)
\]
is an isomorphism.
\end{lemma}

\begin{proof}
Take a finite free presentation \(B^a\to B^b\to M\to0\).
After extending scalars to \(R\) and applying \(\Hom_{B_R}(-,X_R)\), one identifies \(H_R\) with the kernel of a matrix
\[
 L:X_R^b\longrightarrow X_R^a
\]
over \(R\).
The same presentation identifies the Hom space after any base change with the kernel of the base-changed matrix.
Let \(r\) be the rank of \(L\) over the fraction field of \(R\).
If \(r=0\), the matrix is zero because \(R\) is a domain, and we take \(h=1\).
Otherwise choose a nonzero \(r\)-by-\(r\) minor \(h\).
Over \(R_h\), permutations of rows and columns put the corresponding invertible block \(U\) first.
Block elimination transforms
\[
 \begin{pmatrix}U&V\\W&Z\end{pmatrix}
 \quad\text{into}\quad
 \begin{pmatrix}I_r&0\\0&Z-WU^{-1}V\end{pmatrix}.
\]
The lower-right block is zero over the fraction field, by the definition of \(r\).
It is therefore zero over \(R_h\).
The kernel of the resulting matrix is a free summand spanned by coordinate vectors and remains its kernel after every base change.
Undoing the invertible row and column operations proves both assertions.
\end{proof}

\begin{lemma}\label{lem:separable}
If \(K/k\) is a finite separable extension and \(\Lambda\) is a finite-dimensional \(k\)-algebra, then
\[
 \gldim(K\otimes_k\Lambda)\leq\gldim\Lambda.
\]
\end{lemma}

\begin{proof}
Choose a primitive element \(\theta\) for \(K/k\), with minimal polynomial \(p(T)\).
Under \(K\otimes_kK\simeq K[T]/(p(T))\), where the second copy of \(\theta\) corresponds to \(T\), write
\[
 p(T)=(T-\theta)q_0(T).
\]
Separability gives \(q_0(\theta)=p'(\theta)\ne0\).
The class
\[
 s=q_0(T)/q_0(\theta)\in K\otimes_kK
\]
has product \(1\) under multiplication \(K\otimes_kK\to K\) and satisfies
\((\theta\otimes1)s=(1\otimes\theta)s\).
Since \(K=k[\theta]\), it satisfies the same equality with any \(c\in K\) in place of \(\theta\).
Write \(s=\sum_j a_j\otimes b_j\).

For a \(K\otimes_k\Lambda\)-module \(V\), let \(\operatorname{Res}_\Lambda V\) denote its restriction along \(\Lambda\to K\otimes_k\Lambda\).
The multiplication map
\[
 \mu:K\otimes_k\operatorname{Res}_\Lambda V\longrightarrow V,\qquad
 c\otimes v\longmapsto cv
\]
has the \(K\otimes_k\Lambda\)-linear section
\[
 v\longmapsto\sum_j a_j\otimes b_jv.
\]
Linearity over \(K\) follows from \((c\otimes1)s=(1\otimes c)s\); linearity over \(\Lambda\) follows from commutation with the scalars.
The composite with \(\mu\) is the identity because \(\sum_j a_jb_j=1\).
If \(\gldim\Lambda=d<\infty\), extend a projective \(\Lambda\)-resolution of \(\operatorname{Res}_\Lambda V\) of length at most \(d\) to \(K\).
It becomes a projective resolution of \(K\otimes_k\operatorname{Res}_\Lambda V\).
Its direct summand \(V\) consequently has projective dimension at most \(d\).
This proves the claim; when \(\gldim\Lambda=\infty\), the inequality is automatic.
\end{proof}

\begin{proposition}\label{prop:lower}
The algebra \(B\) in \eqref{eq:B} satisfies \(\repdim B\geq5\).
\end{proposition}

\begin{proof}
Let \(M\) be any generator-cogenerator for \(B\).
Since \(G=B\oplus\D B\in\add M\), replacing \(M\) by \(M\oplus G\) preserves its additive closure.
The module \(\Hom_B(M,M\oplus G)\) is a projective generator over \(\End_B(M)^\op\), and
\[
 \End_{\End_B(M)^\op}\bigl(\Hom_B(M,M\oplus G)\bigr)
 \simeq\End_B(M\oplus G).
\]
Thus the two opposite endomorphism algebras are Morita equivalent.
This follows from the fully faithful functor \(\Hom_B(M,-)\) on \(\add M\); on sums of \(M\) it is the usual matrix identification, and it restricts to direct summands.
Thus the replacement preserves global dimension.
We may take \(M=G\oplus M'\), and write \(\Lambda=\End_B(M)^\op\).

Apply Lemma~\ref{lem:generic} to obtain \(0\ne h\in R\).
Choose a field \(K\) and a point \(\alpha\in K^3\) with \(h(\alpha)\ne0\), as follows.
If \(k\) is infinite, take \(K=k\).
A nonzero polynomial has a nonzero value on \(k^3\): induction on the number of variables reduces this to the fact that a nonzero univariate polynomial has finitely many roots.
If \(k\) is finite, choose such a point in its infinite algebraic closure and let \(K=k(\alpha_1,\alpha_2,\alpha_3)\).
This is a finite extension, and it is separable because finite fields are perfect.
In both cases \(K/k\) is either the identity extension or finite separable.

For \(1\leq i\leq3\), let \(T_i=K[\epsilon]/(\epsilon^2)\), with the coordinate specialization used in \eqref{eq:xi}.
As \(h(\alpha)\ne0\), the image of \(h\) in \(T_i\) is invertible, so this specialization factors through \(R_h\).
Put \(X_i=X_R\otimes_RT_i\).
The \(R\)-free family gives exact sequences of \(B_K\)-modules
\begin{equation}\label{eq:Xjets}
 0\longrightarrow X_\alpha\longrightarrow X_i
 \longrightarrow X_\alpha\longrightarrow0.
\end{equation}
Lemma~\ref{lem:generic} identifies their images under \(\Hom_{B_K}(M_K,-)\) with the reduction sequences of the free \(R_h\)-module \(H_R\otimes_RR_h\).
They are therefore exact.
More explicitly, adjunction gives
\[
 \Hom_{B_K}(M_K,X_i)
 \simeq\Hom_{B_{T_i}}(M_K\otimes_KT_i,X_i)
 \simeq H_R\otimes_RT_i.
\]
These identifications come from kernels of the same presentation matrix.
The presentation matrices commute with multiplication by \(\epsilon\) from the specialized coefficient module to the dual-number coefficient module, and with reduction modulo \(\epsilon\) in the other direction.
Thus the two maps obtained by applying Hom are multiplication by \(\epsilon\) and reduction modulo \(\epsilon\), respectively.
We obtain classes
\[
 \zeta_i\in\Ext^1_{\Lambda_K}(Y,Y),
 \qquad Y=\Hom_{B_K}(M_K,X_\alpha).
\]
Here \(\Lambda_K\simeq\End_{B_K}(M_K)^\op\); the isomorphism follows by expressing the Hom space as the kernel of a finite matrix over \(k\) and using the flatness of \(K/k\).

Let \(e\in\Lambda_K\) correspond to the summand \(G_K\) of \(M_K\).
Flat Hom base change also identifies \(\End_{B_K}(G_K)^\op\) with \(\Gamma_K\).
Thus \(e\Lambda_Ke=\Gamma_K\), and the exact functor
\[
 \Lambda_K\text{-}\mathrm{mod}\longrightarrow\Gamma_K\text{-}\mathrm{mod},
 \qquad V\longmapsto eV
\]
sends \(Y\) to \(E_\alpha\).
By \eqref{eq:Ebasechange}, it sends the sequences representing \(\zeta_i\) to \eqref{eq:xi}, which represent \(\xi_i\).
An exact functor sends equivalent extensions to equivalent extensions and commutes with splicing; it consequently sends zero extension classes to zero and preserves Yoneda products.
Proposition~\ref{prop:cup} therefore implies
\begin{equation}\label{eq:Ext3}
 \zeta_3\zeta_2\zeta_1\ne0
 \quad\text{in }\Ext^3_{\Lambda_K}(Y,Y).
\end{equation}

Since \(\D_K B_K\simeq K\otimes_k\D B\), the module \(M_K\) is a cogenerator.
Take an injective copresentation
\[
 0\longrightarrow X_\alpha\longrightarrow I^0\longrightarrow I^1
\]
with \(I^0,I^1\in\add M_K\).
Such a copresentation is obtained by embedding \(X_\alpha\) in a finite injective module and then embedding its cokernel in a finite injective module.
Every finite injective \(B_K\)-module belongs to \(\add\D_K B_K\subseteq\add M_K\).
Applying \(\Hom_{B_K}(M_K,-)\) gives an exact sequence
\[
 0\longrightarrow Y\longrightarrow P^0\longrightarrow P^1
 \longrightarrow Q\longrightarrow0,
 \qquad P^j=\Hom_{B_K}(M_K,I^j),
\]
where \(P^0,P^1\) are projective and \(Q\) is the cokernel.
Put \(Z=\im(P^0\to P^1)\).
The long exact Ext sequences, in the first variable, for
\[
 0\longrightarrow Y\longrightarrow P^0\longrightarrow Z\longrightarrow0,
 \qquad
 0\longrightarrow Z\longrightarrow P^1\longrightarrow Q\longrightarrow0
\]
give isomorphisms
\[
 \Ext^3_{\Lambda_K}(Y,Y)
 \simeq\Ext^4_{\Lambda_K}(Z,Y)
 \simeq\Ext^5_{\Lambda_K}(Q,Y).
\]
By \eqref{eq:Ext3}, the last group is nonzero, so \(\gldim\Lambda_K\geq5\).
Lemma~\ref{lem:separable} gives \(\gldim\Lambda\geq\gldim\Lambda_K\geq5\).
This holds for every generator-cogenerator \(M\), and proves \(\repdim B\geq5\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:A} gives the commutative local symmetric algebra \(A\), its dimension \(34\), and its socle \(k\omega\).
Equation~\eqref{eq:B} identifies its \(33\)-dimensional socle quotient with \(B\).
Propositions~\ref{prop:upper} and~\ref{prop:lower} give
\(\repdim A\leq4<5\leq\repdim B\).
\end{proof}

% END ORIGINAL BODY RD2_counterexample
\clearpage
\endgroup

\clearpage
\part{Socle quotients (2008)}
\begingroup
\LocalContents{rdthree}
\setlist{itemsep=3pt,topsep=5pt}
% BEGIN ORIGINAL BODY RD3_socle_quotients
\section{Introduction}

Auslander introduced the representation dimension of an Artin algebra in his 1971 Queen Mary College notes \cite{Auslander}. For a finite-dimensional algebra $\Lambda$ over a field $k$, it is
\begin{equation}\label{eq:repdim}
 \repdim\Lambda
 =\inf\{\gldim\End_\Lambda(M):
             \Lambda\oplus D\Lambda\in\add M\},
 \qquad D=\Hom_k(-,k).
\end{equation}
Here $\add M$ consists of the direct summands of finite direct sums of copies of $M$. The modules in \eqref{eq:repdim} are called generator-cogenerators. Auslander's characterization of representation-finite algebras by representation dimension at most two explains the role of this invariant. Iyama proved its finiteness for every Artin algebra \cite{Iyama}. Rouquier's computation for exterior algebras produced arbitrarily large values \cite{Rouquier}, and Oppermann developed lower bounds from parameter families and extension classes \cite{Oppermann}.

Socle quotients occur naturally when an indecomposable projective-injective module is removed from a module category. Let $\Lambda$ be a basic indecomposable finite-dimensional algebra, let $P$ be such a summand of its regular module, and put $\overline\Lambda=\Lambda/\soc P$. The rejection property says that every indecomposable $\Lambda$-module other than $P$ is an $\overline\Lambda$-module; see \cite[Section~1]{EHIS}. Erdmann, Holm, Iyama, and Schr\"oer proved that
\[
 \repdim\overline\Lambda\leq3
 \quad\Longrightarrow\quad
 \repdim\Lambda\leq3
\]
for basic finite-dimensional algebras \cite[Proposition~1.2]{EHIS}. Xi subsequently obtained the comparison
\begin{equation}\label{eq:known-direction}
 \repdim\Lambda\leq\repdim\overline\Lambda
\end{equation}
when $\overline\Lambda$ is nonsemisimple \cite[Proposition~5.1(2)]{Xi2006}. He also proved equality when an optimal generator-cogenerator of $\Lambda$ contains both $\rad P$ and $P/\soc P$ in its additive closure \cite[Remark~(3), p.~634]{Xi2006}.

The problem page for the 2008 Bielefeld workshop, maintained by Ringel and dated February~2, 2008, asks whether equality always holds in \eqref{eq:known-direction} for Artin algebras \cite{Ringel}. Its formulation uses normalized representation dimension, which is $\repdim\Lambda-2$ for nonsemisimple algebras \cite{RingelSurvey}. In the finite-dimensional setting considered here, it asks whether
\begin{equation}\label{eq:question}
 \repdim\Lambda=\repdim(\Lambda/\soc P),
 \qquad \Lambda/\soc P\text{ nonsemisimple}.
\end{equation}

A related invariance theorem concerns two basic connected finite-dimensional selfinjective algebras over the same field with isomorphic socle quotients. Assem, Skowro\'nski, and Trepode proved that such algebras have the same representation dimension \cite{AST}. Question~\eqref{eq:question} compares an algebra with the quotient itself. In the commutative local setting, quotients of Gorenstein rings by their socles were studied by Teter \cite{Teter}. The construction below is a finite-dimensional symmetric algebra with a one-dimensional socle.

\begin{theorem}\label{thm:main}
Let $k$ be a field of characteristic two. There is a commutative local symmetric $k$-algebra $A$ such that
\[
 \dim_k A=34,\qquad \dim_k\soc A=1,
 \qquad \repdim A=4,
 \qquad \repdim(A/\soc A)\geq5.
\]
The quotient $A/\soc A$ has dimension $33$ and is nonsemisimple. The regular module ${}_AA$ is indecomposable and projective-injective.
\end{theorem}

Taking $P={}_AA$ in Theorem~\ref{thm:main} gives a negative answer to \eqref{eq:question}. The construction applies in particular over $\mathbb F_2$ and over its algebraic closure.

The quotient $B=A/\soc A$ used here is the algebra $B_3$ from \cite[Sections~2--4]{Tang}; its lower bound and the canonical Hom construction were developed there in the study of idempotent corners. The present theorem concerns a one-dimensional symmetric extension of that algebra. We give the characteristic-two computation in full. A three-parameter family yields a nonzero product in $\Ext^3$ over $\End_B(B\oplus DB)^{\op}$. A localization argument transfers this product to the endomorphism algebra of every generator-cogenerator. An injective copresentation then raises the degree by two. A twofold product determines the representation dimension of $A$, and the $85$-dimensional module
\[
 A\oplus\rad A\oplus(\rad A)^2\oplus(\rad A)^3
\]
gives its upper bound.

\section{Parameter families and representation dimension}\label{sec:homological}

Throughout the proof, $k$ has characteristic two, and algebras are finite-dimensional associative unital $k$-algebras. We work with finite-dimensional left modules and with parameter families over explicitly specified commutative coefficient rings. Scalar extensions are denoted by subscripts. For example, $\Lambda_K=K\otimes_k\Lambda$ for a field extension $K/k$. Composition is written from right to left. The action of $\End_\Lambda(G)^{\op}$ on $\Hom_\Lambda(G,X)$ is
\[
 f^{\op}h=h\circ f.
\]
Finite-dimensional algebras have equal left and right global dimensions, so the opposite endomorphism algebra can be used in \eqref{eq:repdim}.

\subsection{The bar resolution and coordinate extensions}

Let $\Omega$ be a finite-dimensional algebra over a field $K$ of characteristic two, and let $E$ be a left $\Omega$-module with action $\rho$. The bar resolution of $E$ has terms
\[
 P_n=\Omega\otimes_K\Omega^{\otimes_K n}\otimes_KE
 \qquad(n\geq0).
\]
For $n\geq1$ its differential is
\begin{align*}
 \partial_n(a_0\otimes\cdots\otimes a_n\otimes v)
 ={}&\sum_{j=0}^{n-1}
 a_0\otimes\cdots\otimes a_ja_{j+1}
                  \otimes\cdots\otimes a_n\otimes v\\
 &+a_0\otimes\cdots\otimes a_{n-1}\otimes\rho(a_n)v.
\end{align*}
The augmentation is $a_0\otimes v\mapsto\rho(a_0)v$. Inserting $1$ on the left gives a $K$-linear contraction of the augmented complex: in $\partial s+s\partial$, every term except the original tensor occurs twice. Each $P_n$ is a free left $\Omega$-module. Consequently this resolution computes $\Ext_\Omega(E,E)$.

Applying $\Hom_\Omega(-,E)$ identifies the cochains with
\[
 C^n(\Omega,E)=
 \Hom_K(\Omega^{\otimes_K n},\End_K(E)).
\]
For $f\in C^{n-1}(\Omega,E)$, their differential is
\begin{align}\label{eq:bar-differential}
 (\delta f)(a_1,\ldots,a_n)
 ={}&\rho(a_1)f(a_2,\ldots,a_n)\notag\\
 &+\sum_{j=1}^{n-1}
 f(a_1,\ldots,a_ja_{j+1},\ldots,a_n)\notag\\
 &+f(a_1,\ldots,a_{n-1})\rho(a_n).
\end{align}

Let $\Omega_0$ be a finite-dimensional $k$-algebra, let $R=k[\lambda_1,\ldots,\lambda_r]$, and let $E_R$ be an $\Omega_0\otimes_kR$-module which is finite free over $R$. Write its action as $\rho_\lambda$ in an $R$-basis. For a field extension $K/k$ and a point $\alpha\in K^r$, put $\Omega=(\Omega_0)_K$ and $E_\alpha=E_R\otimes_{R,\alpha}K$. Extend $\rho_\lambda$ to $\Omega$ with coefficients in $K[\lambda_1,\ldots,\lambda_r]$, and define
\[
 D_i(a)=
 \left.\frac{\partial\rho_\lambda(a)}{\partial\lambda_i}
 \right|_{\lambda=\alpha}.
\]
The algebra element $a$ is held fixed during differentiation. Differentiating the identity $\rho_\lambda(ab)=\rho_\lambda(a)\rho_\lambda(b)$ gives
\begin{equation}\label{eq:derivation}
 D_i(ab)=\rho_\alpha(a)D_i(b)+D_i(a)\rho_\alpha(b).
\end{equation}
Thus $D_i$ is a bar $1$-cocycle. Under the coefficient map
\begin{equation}\label{eq:dual-number-map}
 R\longrightarrow K[\varepsilon]/(\varepsilon^2),
 \qquad \lambda_j\longmapsto\alpha_j+\delta_{ij}\varepsilon,
\end{equation}
the module $E_{\alpha,i}=E_R\otimes_RK[\varepsilon]/(\varepsilon^2)$ gives an extension
\begin{equation}\label{eq:coordinate-extension}
 0\longrightarrow E_\alpha
 \xrightarrow{\ v\mapsto\varepsilon v\ }
 E_{\alpha,i}\longrightarrow E_\alpha\longrightarrow0.
\end{equation}
With the submodule listed first, its action matrix is
\[
 \begin{pmatrix}\rho_\alpha(a)&D_i(a)\\0&\rho_\alpha(a)\end{pmatrix}.
\]
To compute its Yoneda class, lift the augmentation of the bar resolution of $E_\alpha$ to $E_{\alpha,i}$ by
\[
 a_0\otimes v\longmapsto
 \bigl(D_i(a_0)v,\rho_\alpha(a_0)v\bigr).
\]
Identity~\eqref{eq:derivation} makes this map $\Omega$-linear. Its composite with $\partial_1$ sends $a_0\otimes a_1\otimes v$ to
\[
 \bigl(\rho_\alpha(a_0)D_i(a_1)v,0\bigr).
\]
Thus the extension class $\xi_i$ is represented by $D_i$.

The chain lifting of this cocycle is
\begin{equation}\label{eq:chain-lift}
 \widetilde D_{i,n}:P_{n+1}\longrightarrow P_n,
 \qquad
 a_0\otimes\cdots\otimes a_{n+1}\otimes v
 \longmapsto
 a_0\otimes\cdots\otimes a_n\otimes D_i(a_{n+1})v.
\end{equation}
For $n\geq1$, the sum of $\partial_n\widetilde D_{i,n}$ and $\widetilde D_{i,n-1}\partial_{n+1}$ has all earlier faces cancelling in pairs. On a tensor $a_0\otimes\cdots\otimes a_{n+1}\otimes v$, the remaining expression is
\[
 a_0\otimes\cdots\otimes a_{n-1}\otimes
 \bigl[\rho_\alpha(a_n)D_i(a_{n+1})+D_i(a_na_{n+1})
       +D_i(a_n)\rho_\alpha(a_{n+1})\bigr]v=0
\]
by \eqref{eq:derivation}. This proves the chain-map identity. At degree zero, composition with the augmentation gives the cocycle $D_i$. For $1\leq d\leq r$, composing these liftings shows that the product $\xi_d\cdots\xi_1$ is represented by
\begin{equation}\label{eq:cup}
 \Phi(a_d,\ldots,a_1)=D_d(a_d)\cdots D_1(a_1).
\end{equation}

\subsection{A lower bound for every generator-cogenerator}

\begin{lemma}\label{lem:generic-Hom}
Let $\Lambda$ be a finite-dimensional $k$-algebra, let $R=k[\lambda_1,\ldots,\lambda_r]$, and let $X_R$ be a $\Lambda\otimes_kR$-module which is finite free over $R$. For every finite-dimensional $\Lambda$-module $M$, there is a nonzero $f\in R$ such that $\Hom_\Lambda(M,X_R)_f$ is finite free over $R_f$ and
\begin{equation}\label{eq:base-change}
 \Hom_\Lambda(M,X_R)_f\otimes_{R_f}T
 \ \xrightarrow{\ \sim\ }\
 \Hom_{\Lambda\otimes_kT}
       (M\otimes_kT,X_R\otimes_RT)
\end{equation}
for every commutative $R_f$-algebra $T$.
\end{lemma}

\begin{proof}
Choose a finite free presentation
\[
 \Lambda^u\longrightarrow\Lambda^v\longrightarrow M\longrightarrow0.
\]
After applying $\Hom_\Lambda(-,X_R)$, the desired Hom module is the kernel of a matrix between finite free $R$-modules. Let $s$ be its rank over the fraction field of $R$. If $s=0$, the matrix is zero and we take $f=1$. Otherwise choose a nonzero $s\times s$ minor $f$. After permuting rows and columns, write the matrix as $\begin{pmatrix}C&D\\E&F\end{pmatrix}$, where $C$ is the corresponding $s\times s$ block. This block is invertible over $R_f$. Block row and column operations reduce the matrix to
\[
 \begin{pmatrix}I_s&0\\0&F-EC^{-1}D\end{pmatrix}.
\]
The lower block is zero over the fraction field by the definition of $s$, and hence is zero over the subring $R_f$. The kernel is therefore a coordinate direct summand. These same invertible operations remain invertible after every base change to $T$, so taking this kernel commutes with that base change. Tensoring the original presentation with the $k$-algebra $T$ is exact, since $k$ is a field. It therefore computes the Hom module on the right of \eqref{eq:base-change}.
\end{proof}

\begin{lemma}\label{lem:lower-bound}
Let $\Lambda$, $R$, and $X_R$ be as in Lemma~\ref{lem:generic-Hom}, and let $G\in\add(\Lambda\oplus D\Lambda)$. Set
\[
 \Gamma=\End_\Lambda(G)^{\op},\qquad
 E_R=\Hom_\Lambda(G,X_R).
\]
Assume that $E_R$ is finite free over $R$ and that its natural Hom base-change map is an isomorphism for every commutative $R$-algebra. Suppose $1\leq d\leq r$ and that, for every field extension $K/k$ and every $\alpha\in K^r$, the first $d$ coordinate extensions satisfy
\[
 \xi_d\cdots\xi_1\neq0
 \quad\text{in }\Ext^d_{\Gamma_K}(E_\alpha,E_\alpha).
\]
Then $\repdim\Lambda\geq d+2$.
\end{lemma}

\begin{proof}
Fix an arbitrary generator-cogenerator $M$. Since $G\in\add M$, replacing $M$ by $M\oplus G$ leaves its additive closure unchanged. The endomorphism algebras of two modules with the same additive closure are Morita equivalent: their Hom functors identify this closure with their respective categories of finitely generated projectives. Their global dimensions are therefore equal. We may assume that $M=G\oplus M'$. Put
\[
 H_R=\Hom_\Lambda(M,X_R),\qquad
 \Theta=\End_\Lambda(M)^{\op}.
\]
Apply Lemma~\ref{lem:generic-Hom} and choose its nonzero polynomial $f$.

If $k$ is infinite, a nonzero polynomial in finitely many variables has a nonzero value at some point of $k^r$. Choose such a point $\alpha$ and take $K=k$. If $k$ is finite, choose a point with $f(\alpha)\neq0$ over an algebraic closure. Its finitely many coordinates lie in a finite extension $K/k$, which is separable.

Every map \eqref{eq:dual-number-map} at this point extends to $R_f$, because the image of $f$ has nonzero constant term. The freeness of $(H_R)_f$ and \eqref{eq:base-change} give coordinate self-extensions of
\[
 Y=\Hom_{\Lambda_K}(M_K,X_\alpha)
\]
as a $\Theta_K$-module. Here
\[
 \End_\Lambda(M)\otimes_kK\simeq\End_{\Lambda_K}(M_K);
\]
this follows by taking the kernel of the linear equations defining a homomorphism and using the exactness of scalar extension over $k$.

Let $e\in\Theta$ be the idempotent given by projection onto $G$. Then $e\Theta e\simeq\Gamma$. The functor $V\mapsto eV$ is exact, and the natural identification
\[
 e\Hom_{\Lambda_K}(M_K,-)=\Hom_{\Lambda_K}(G_K,-)
\]
identifies the images of these coordinate extensions with \eqref{eq:coordinate-extension} for $E_\alpha$. An exact functor preserves splicing of extensions and sends the zero Yoneda class to zero. Thus the product of the first $d$ coordinate classes of $Y$ is nonzero, since its image is $\xi_d\cdots\xi_1$.

Choose an injective copresentation
\[
 0\longrightarrow X_\alpha\longrightarrow I^0\longrightarrow I^1.
\]
The identification $(D\Lambda)_K\simeq D_K(\Lambda_K)$ shows that $M_K$ is a cogenerator. Hence $I^0,I^1\in\add M_K$, and
\[
 P^j=\Hom_{\Lambda_K}(M_K,I^j)\qquad(j=0,1)
\]
are projective $\Theta_K$-modules. Left exactness and the definition of the cokernel $Q$ give
\[
 0\longrightarrow Y\longrightarrow P^0\longrightarrow P^1
   \longrightarrow Q\longrightarrow0.
\]
Writing $Z=\im(P^0\to P^1)$ and applying the long exact Ext sequences in the first variable yields
\begin{equation}\label{eq:two-shifts}
 0\neq\Ext^d_{\Theta_K}(Y,Y)
 \simeq\Ext^{d+1}_{\Theta_K}(Z,Y)
 \simeq\Ext^{d+2}_{\Theta_K}(Q,Y).
\end{equation}
Therefore $\gldim\Theta_K\geq d+2$.

It remains to compare this global dimension with that over $k$ in the finite-field case. For a finite separable extension, take a separability element
\[
 \sum_j a_j\otimes b_j\in K\otimes_kK,
 \quad \sum_j a_jb_j=1,
 \quad
 \sum_j ca_j\otimes b_j=\sum_j a_j\otimes b_jc
 \quad(c\in K).
\]
For every $\Theta_K$-module $V$, multiplication $K\otimes_k\operatorname{Res}V\to V$ has the $\Theta_K$-linear section
\[
 v\longmapsto\sum_j a_j\otimes b_jv.
\]
Extending a $\Theta$-projective resolution of $\operatorname{Res}V$ and taking this direct summand shows that
\[
 \gldim\Theta_K\leq\gldim\Theta.
\]
The inequality is immediate when the right side is infinite; otherwise the preceding construction bounds every projective dimension on the left. Thus $\gldim\End_\Lambda(M)\geq d+2$ for every generator-cogenerator $M$, proving the lemma.
\end{proof}

\section{The symmetric algebra}\label{sec:algebra}

Let
\begin{equation}\label{eq:Sigma}
 \Sigma=k[x_0,x_1,x_2,x_3]/(x_0^2,x_1^2,x_2^2,x_3^2),
 \qquad \tau(s)=[x_0x_1x_2x_3]s.
\end{equation}
The bracket denotes the coefficient in the squarefree monomial basis. This basis has $16$ elements. The pairing $(s,u)\mapsto\tau(su)$ pairs a monomial with its complementary monomial, so it is nondegenerate.

Define a vector space
\begin{equation}\label{eq:A}
 A=k1\oplus t\Sigma\oplus t^2\Sigma\oplus k\omega.
\end{equation}
Here $t\Sigma$ and $t^2\Sigma$ are labelled copies of $\Sigma$. Declare $1$ to be the identity, let $\omega$ annihilate $t\Sigma\oplus t^2\Sigma\oplus k\omega$, and put
\begin{equation}\label{eq:A-product}
 (t^as)(t^bu)=
 \begin{cases}
  t^{a+b}su,&a+b<3,\\
  \tau(su)\omega,&a+b=3,\\
  0,&a+b>3,
 \end{cases}
 \qquad a,b\in\{1,2\}.
\end{equation}
In particular $\omega^2=0$. We write $t$ for $t1$.

\begin{proposition}\label{prop:structure}
The multiplication \eqref{eq:A-product} makes $A$ a commutative local symmetric algebra. If $J=\rad A$, then
\begin{align}\label{eq:radical-powers}
 J&=t\Sigma\oplus t^2\Sigma\oplus k\omega,&
 J^2&=t^2\Sigma\oplus k\omega,\notag\\
 J^3&=k\omega,& J^4&=0.
\end{align}
Moreover, $\soc A=k\omega$, and
\begin{equation}\label{eq:B}
 B=A/k\omega=k1\oplus t\Sigma\oplus t^2\Sigma
\end{equation}
has multiplication inherited from $\Sigma$ in degrees less than three and zero in degrees at least three.
\end{proposition}

\begin{proof}
Commutativity follows from that of $\Sigma$. For three factors from $t\Sigma\oplus t^2\Sigma$, total degree three gives $\tau(suv)\omega$ in either bracketing. At larger total degree, both bracketings give zero: either an inner product is already a multiple of $\omega$, or the outer product has degree greater than three. Products involving $1$ or $\omega$ satisfy associativity directly. Thus $A$ is an associative algebra.

Let $\ell:A\to k$ take the coefficient of $\omega$. The multiplication pairing $\ell(ab)$ pairs $1$ with $\omega$ and $t\Sigma$ with $t^2\Sigma$ through $\tau$. It is nondegenerate and symmetric. Hence
\[
 A\longrightarrow DA,\qquad a\longmapsto[b\mapsto\ell(ba)]
\]
is a bimodule isomorphism. Since $\Hom_A(-,DA)\simeq D(-)$ is exact, $DA$ is injective, and hence $A$ is selfinjective.

The first space in \eqref{eq:radical-powers} is a nilpotent ideal with quotient $k$, so it is $\rad A$. Every $t^2s$ is $(t1)(ts)$. If $z=x_0x_1x_2x_3$, then $\tau(z)=1$ and $t\cdot t\cdot tz=\omega$. Formula~\eqref{eq:A-product} now gives all four powers in \eqref{eq:radical-powers}.

Write $a=c1+ts+t^2u+d\omega$. If $c\neq0$, then $a\omega\neq0$. If $c=0$ and $s\neq0$, choose $v\in\Sigma$ with $\tau(sv)\neq0$; then $a(t^2v)\neq0$. If $c=s=0$ and $u\neq0$, choose $v$ with $\tau(uv)\neq0$; then $a(tv)\neq0$. Therefore the annihilator of $J$ is exactly $k\omega$, proving the socle assertion. The quotient description follows at once. Its radical contains $t$ and has nonzero square $t^2\Sigma$, so $B$ is nonsemisimple.
\end{proof}

\begin{proposition}\label{prop:upper}
For $M=A\oplus J\oplus J^2\oplus J^3$, one has
\[
 \dim_kM=85,
 \qquad\gldim\End_A(M)\leq4.
\]
Consequently $\repdim A\leq4$.
\end{proposition}

\begin{proof}
Put $N_i=J^i$ for $0\leq i\leq3$, put $N_4=0$, and set $\Theta=\End_A(M)^{\op}$. The socle of $A$ is simple and essential: every nonzero submodule of a finite-length module contains a simple submodule, and here every simple submodule lies in $k\omega$. Each $N_i$ contains this socle and therefore is indecomposable. Their dimensions are $34,33,17,1$, so they are pairwise nonisomorphic.

Any homomorphism $h:N_j\to N_i$, followed by $N_i\hookrightarrow A$, extends to an endomorphism $g:A\to A$, by injectivity of $A$. This endomorphism is multiplication by an element of $A$. If $j>i$, then
\[
 h(N_j)=g(J^j)\subseteq J^j\subseteq J^{i+1}.
\]
If $j=i$ and $h$ is not invertible, an extension $g$ cannot be multiplication by a unit, since such multiplication restricts to an automorphism of $J^i$. Thus in this case $g(A)\subseteq J$ and again $h(N_i)\subseteq J^{i+1}$. Every endomorphism of $N_i$ is the restriction of multiplication by some $c1+j$ with $c\in k$ and $j\in J$. Modulo maps with image in $J^{i+1}$, its class is therefore $c$ times the identity, and that identity has nonzero class.

Let $P_i=\Hom_A(M,N_i)$, and let $S_i$ be its simple top. These are the indecomposable projectives and their simple tops for $\Theta$. Let $e_j\in\Theta$ be the idempotent corresponding to the summand $N_j$. With the precomposition action, $P_i\simeq\Theta e_i$ and $e_jP_i\simeq\Hom_A(N_j,N_i)$. Define
\[
 \Delta_i=\operatorname{coker}
 \bigl(\Hom_A(M,N_{i+1})\longrightarrow P_i\bigr).
\]
The map is induced by inclusion and is injective. Thus $\pd\Delta_i\leq1$; $\Delta_3=P_3$ is projective. Write $K_i$ for the image of this injection. For $i\leq2$, if $K_i\not\subseteq\rad P_i$, its image in the simple top would be nonzero, so $K_i+\rad P_i=P_i$. Nakayama's lemma applied to $P_i/K_i$ would give $K_i=P_i$. The resulting surjection $P_{i+1}\to P_i$ would split, and indecomposability would force $P_{i+1}\simeq P_i$, a contradiction. For $i=3$, the image is zero. Thus $K_i\subseteq\rad P_i$ in every case, and the top of $\Delta_i$ is $S_i$.

Since $e_j(-)$ is exact, one has
\[
 e_j\Delta_i\simeq
 \Hom_A(N_j,N_i)/\Hom_A(N_j,N_{i+1}).
\]
The preceding factorizations make this space zero for $j>i$ and $k$ for $j=i$. In the latter case it maps isomorphically onto $e_iS_i$. Thus $e_j\rad\Delta_i=0$ for $j\geq i$. Since $e_jS_\ell$ is $k$ for $j=\ell$ and zero otherwise, every composition factor of $\rad\Delta_i$ is among $S_0,\ldots,S_{i-1}$. Inductively, the sequence
\[
 0\longrightarrow\rad\Delta_i\longrightarrow\Delta_i
   \longrightarrow S_i\longrightarrow0
\]
gives $\pd S_i\leq i+1$: the initial case has $\rad\Delta_0=0$, and for $i>0$ a composition series bounds $\pd(\rad\Delta_i)$ by $i$. The global dimension of a finite-dimensional algebra is the supremum of the projective dimensions of its simple modules. Hence $\gldim\Theta\leq4$.

Finally, $M$ contains $A$, and $DA\simeq A$, so $M$ is a generator-cogenerator. Its dimension is $34+33+17+1=85$. This proves the assertion. This radical-layer argument is the selfinjective case of the classical Loewy-length bound; see \cite[Lemma~2.3(2)]{Xi2000}.
\end{proof}

\section{The parameter family and its Hom module}\label{sec:family}

Set
\begin{equation}\label{eq:parameter-family}
 S=k[x_1,x_2,x_3]/(x_1^2,x_2^2,x_3^2),\quad
 R=k[\lambda_1,\lambda_2,\lambda_3],\quad
 N_R=S\otimes_kR.
\end{equation}
Give $N_R$ a $\Sigma\otimes_kR$-module structure by letting $x_i$ act by multiplication for $i=1,2,3$ and letting $x_0$ act by multiplication by
\[
 c_\lambda=\lambda_1x_1+\lambda_2x_2+\lambda_3x_3.
\]
The operators commute. In characteristic two, $c_\lambda^2=0$, so they satisfy all relations of $\Sigma$. Write their action as $\sigma_\lambda$.

For any $\Sigma$-module $N$, put $F(N)=N_0\oplus N_1\oplus N_2$, with the subscripts denoting three labelled copies. Define the action of $t^as\in B$ to send $v\in N_j$ to $sv\in N_{j+a}$ if $j+a\leq2$, and to zero otherwise. Products of operators agree with multiplication in $B$, since shifts of total length at least three vanish. We use the family
\[
 X_R=F(N_R).
\]
It is free of rank $24$ over $R$ and is also an $A\otimes_kR$-module through $A\to B$.

\subsection{The dual module}

Let $I=DB$. For $s\in\Sigma$ define $g_0(s),g_1(s)\in I$ by
\[
 g_0(s)(t^2u)=\tau(us),\qquad
 g_1(s)(tu)=\tau(us),
\]
with value zero on the other summands of $B$. Let $v\in I$ take the constant coefficient. Nondegeneracy of $\tau$ gives
\[
 I=g_0(\Sigma)\oplus g_1(\Sigma)\oplus kv.
\]
The left dual action is $(b\varphi)(b')=\varphi(b'b)$. It gives, for $b,s\in\Sigma$,
\begin{equation}\label{eq:dual-action}
 \begin{aligned}
 (tb)g_0(s)&=g_1(bs),& (tb)g_1(s)&=\tau(bs)v,\\
 (t^2b)g_0(s)&=\tau(bs)v,& (t^2b)g_1(s)&=0,
 \end{aligned}
 \qquad (t\Sigma\oplus t^2\Sigma)v=0.
\end{equation}

\begin{lemma}\label{lem:Hom-coordinates}
For every $\Sigma$-module $N$, the map
\begin{equation}\label{eq:Hom-coordinates}
 N\oplus\Hom_k(\Sigma,N)\longrightarrow\Hom_B(I,F(N))
\end{equation}
which sends $(m,f)$ to
\begin{equation}\label{eq:Hom-map}
 g_0(s)\longmapsto(0,sm,f(s)),\qquad
 g_1(s)\longmapsto(0,0,sm),\qquad
 v\longmapsto0
\end{equation}
is an isomorphism. The same formulas give the isomorphism over every commutative $k$-algebra.
\end{lemma}

\begin{proof}
Let $h:I\to F(N)$ be $B$-linear. Since $tv=0$ and $t$ acts by the identity shift, write $h(v)=(0,0,z)$. Write
\[
 h(g_0(s))=(h_0(s),h_1(s),h_2(s)).
\]
The identity $t^2g_0(s)=\tau(s)v$ gives $h_0(s)=\tau(s)z$. In particular $h_0(1)=0$, since $\tau(1)=0$. For $z_\Sigma=x_0x_1x_2x_3$ one has $(t^2z_\Sigma)g_0(1)=v$. Applying $h$ gives $z=z_\Sigma h_0(1)=0$, and hence $h_0(s)=0$ for every $s$.

The identity $tg_0(s)=g_1(s)$ now gives $h(g_1(s))=(0,0,h_1(s))$. Comparing the images of $(tb)g_0(s)=g_1(bs)$ yields $h_1(bs)=bh_1(s)$. Thus $h_1(s)=sm$, where $m=h_1(1)$. The last component $h_2$ is an arbitrary $k$-linear map $\Sigma\to N$. Conversely \eqref{eq:Hom-map} satisfies every identity in \eqref{eq:dual-action}: multiplication by $tb$ carries the middle component into the last, and multiplication by $t^2b$ kills the displayed images of $g_0(s)$, $g_1(s)$, and $v$. This proves both directions. The argument uses the displayed identities over the base ring and therefore also proves the last assertion.
\end{proof}

Put
\[
 G=B\oplus I,\qquad
 \Gamma=\End_B(G)^{\op},\qquad
 E_R=\Hom_B(G,X_R).
\]
By evaluation at $1$ on the $B$ summand and Lemma~\ref{lem:Hom-coordinates},
\begin{equation}\label{eq:E-coordinates}
 E_R=U_0\oplus U_1\oplus U_2\oplus V\oplus W_R,
 \qquad W_R=\Hom_R(\Sigma\otimes_kR,N_R),
\end{equation}
where each $U_j$ and $V$ is a copy of $N_R$. Write $\rho_\lambda$ for the representation of $\Gamma$ in these coordinates. Hence $E_R$ is free of rank $24+8+128=160$, and its Hom base-change maps are isomorphisms for all commutative $R$-algebras.

\subsection{Four endomorphisms}

For $p\in\Sigma$, define $B$-homomorphisms
\begin{align}\label{eq:C-G}
 C_p:I\longrightarrow B,&\quad
 C_p(g_0(s))=tsp,\quad C_p(g_1(s))=t^2sp,\quad C_p(v)=0,\notag\\
 G_p:B\longrightarrow I,&\quad G_p(1)=g_0(p).
\end{align}
The map $G_p$ is determined by $B$-linearity. For $C_p$, the first identity of \eqref{eq:dual-action} gives $C_p(g_1(bs))=t^2bsp=(tb)C_p(g_0(s))$; all remaining positive-degree actions give zero on both sides. Thus $C_p$ is also $B$-linear. Extending the maps by zero to the other summands makes them block endomorphisms of $G$.

Their compositions satisfy
\begin{equation}\label{eq:actual-compositions}
 C_pG_r=m_{tpr}\text{ on }B,\qquad
 G_rC_p=m_{tpr}\text{ on }I,
\end{equation}
where $m_{tpr}$ denotes multiplication by $tpr$. Indeed the first composite sends $1$ to $tpr$. On $g_0(s)$ the second sends $g_0(s)$ to $g_1(spr)$; on $g_1(s)$ it has value $\tau(spr)v$; on $v$ it is zero. These are exactly the actions in \eqref{eq:dual-action}.

Fix a field extension $K/k$ and $\alpha\in K^3$, and set
\begin{equation}\label{eq:q}
 q=x_0+\alpha_1x_1+\alpha_2x_2+\alpha_3x_3\in\Sigma_K.
\end{equation}
Then $q^2=0$ and $\sigma_\alpha(q)=0$. In $\Gamma_K$ put
\[
 a_0=C_1^{\op},\qquad a=C_q^{\op},\qquad
 b_0=G_1^{\op},\qquad b=G_q^{\op}.
\]
Equation~\eqref{eq:actual-compositions} implies the algebra identities
\begin{equation}\label{eq:four-relations}
 a_0b=ab_0,\qquad b_0a=ba_0,\qquad ab=ba=0.
\end{equation}

To describe their action on $E_R\otimes_kK$, define
\[
 \eta_\lambda(m)(s)=\sigma_\lambda(s)m.
\]
Precomposing \eqref{eq:Hom-map} and the evaluation map from $B$ with \eqref{eq:C-G} gives
\begin{equation}\label{eq:action-formulas}
 \begin{aligned}
 C_p^{\op}(u_0,u_1,u_2)
   &=(\sigma_\lambda(p)u_0,\eta_\lambda(\sigma_\lambda(p)u_1))
       &&\text{in }V\oplus W_R,\\
 G_p^{\op}(m,f)&=(0,\sigma_\lambda(p)m,f(p))
       &&\text{in }U_0\oplus U_1\oplus U_2.
 \end{aligned}
\end{equation}
They act as zero on the complementary summands. In particular the nonzero blocks are
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Element&First block&Second block\\
\midrule
$a_0$&$U_0\to V:\ 1$&$U_1\to W_R:\ \eta_\lambda$\\
$a$&$U_0\to V:\ \sigma_\lambda(q)$&$U_1\to W_R:\ \eta_\lambda\sigma_\lambda(q)$\\
$b_0$&$V\to U_1:\ 1$&$W_R\to U_2:\ f\mapsto f(1)$\\
$b$&$V\to U_1:\ \sigma_\lambda(q)$&$W_R\to U_2:\ f\mapsto f(q)$\\
\bottomrule
\end{tabular}
\end{center}

\section{The lower bound for the socle quotient}\label{sec:quotient-lower}

Continue with the fixed $K$, $\alpha$, and $q$ of \eqref{eq:q}. In this section $U_j$ and $V$ denote their fibres at $\alpha$, and $W_\alpha=W_R\otimes_{R,\alpha}K$. All actions without a parameter subscript are evaluated at $\alpha$. Let $u=1\in U_0$, and put $u'=a_0u=1\in V$. Define a linear functional $\phi_U:E_\alpha\to K$ by taking the coefficient of $x_1x_2x_3$ in the $U_2$ component, and put $\phi_V=\phi_U\rho_\alpha(b)$. From the action table and $\sigma_\alpha(q)=0$ we obtain
\begin{equation}\label{eq:endpoints}
 au=0,\qquad bu'=0,\qquad
 \phi_Va_0=0,\qquad\phi_Va=0,\qquad\phi_Ub=\phi_V.
\end{equation}
For example, the only possible component in $\phi_Va_0$ evaluates $\eta_\alpha(m)$ at $q$, and this is $\sigma_\alpha(q)m=0$. The action of $a$ on all of $E_\alpha$ is zero.

For $F\in C^3(\Gamma_K,E_\alpha)$ define
\begin{align}\label{eq:detector}
 \mathcal Z(F)={}&\phi_VF(a_0,b,a)u
                 +\phi_VF(a,b_0,a)u\notag\\
                &+\phi_VF(a,b,a_0)u
                 +\phi_UF(b,a,b)u'.
\end{align}

\begin{lemma}\label{lem:boundary}
For every $f\in C^2(\Gamma_K,E_\alpha)$ one has $\mathcal Z(\delta f)=0$.
\end{lemma}

\begin{proof}
For $x,y,z\in\Gamma_K$, formula~\eqref{eq:bar-differential} reads
\[
 (\delta f)(x,y,z)=
 \rho_\alpha(x)f(y,z)+f(xy,z)+f(x,yz)+f(x,y)\rho_\alpha(z).
\]
Using \eqref{eq:endpoints} and $ab=ba=0$ gives the four expansions
\begin{align*}
 \phi_V(\delta f)(a_0,b,a)u
   &=\phi_Vf(a_0b,a)u,\\
 \phi_V(\delta f)(a,b_0,a)u
   &=\phi_Vf(ab_0,a)u+\phi_Vf(a,b_0a)u,\\
 \phi_V(\delta f)(a,b,a_0)u
   &=\phi_Vf(a,ba_0)u+\phi_Vf(a,b)u',\\
 \phi_U(\delta f)(b,a,b)u'
   &=\phi_Vf(a,b)u'.
\end{align*}
The first terms in the first two lines agree by $a_0b=ab_0$. The remaining term of the second line agrees with the first term of the third by $b_0a=ba_0$. The last terms of the third and fourth lines agree. Their sum is zero in characteristic two.
\end{proof}

Extend $\rho_\lambda$ to $\Gamma_K$ with coefficients in $K[\lambda_1,\lambda_2,\lambda_3]$, and put
\[
 D_i=\left.\frac{\partial\rho_\lambda}{\partial\lambda_i}
                 \right|_{\lambda=\alpha},\qquad
 \Phi(z,y,x)=D_3(z)D_2(y)D_1(x).
\]
Here $q$, and consequently $a_0,a,b_0,b$, remain fixed during differentiation.

\begin{lemma}\label{lem:nonzero-cup}
One has $\mathcal Z(\Phi)=1$. In particular the coordinate classes satisfy
\[
 \xi_3\xi_2\xi_1\neq0
 \quad\text{in }\Ext^3_{\Gamma_K}(E_\alpha,E_\alpha).
\]
\end{lemma}

\begin{proof}
For the first term of \eqref{eq:detector}, the successive operations are
\[
 u\xmapsto{D_1(a)}x_1\in V
 \xmapsto{D_2(b)}x_1x_2\in U_1
 \xmapsto{D_3(a_0)}
 \bigl[s\mapsto (\partial_3\sigma_\lambda(s)|_\alpha)x_1x_2\bigr]
 \in W_\alpha.
\]
The functional $\phi_V$ evaluates this last map at $q$ and then takes the coefficient of $x_1x_2x_3$. Since $\partial_3\sigma_\lambda(q)|_\alpha$ is multiplication by $x_3$, the value is $1$.

The second term is zero because every block of $b_0$ is independent of $\lambda$, so $D_2(b_0)=0$. The third term is zero because $a_0$ acts as the identity from $U_0$ to $V$, so $D_1(a_0)u=0$. In the fourth term, $D_1(b)u'$ belongs to $U_1$, and $D_2(a)$ sends $U_1$ into $W_\alpha$. On that summand $b$ is the fixed map $f\mapsto f(q)$, so $D_3(b)|_{W_\alpha}=0$. Thus the four terms have values $1,0,0,0$.

By \eqref{eq:cup}, $\Phi$ represents the indicated Yoneda product. Lemma~\ref{lem:boundary} shows that every coboundary has zero value under $\mathcal Z$, whereas $\mathcal Z(\Phi)=1$. This proves the nonvanishing.
\end{proof}

The preceding calculation holds for every $K/k$ and every $\alpha\in K^3$. The family $E_R$ satisfies the freeness and base-change assumptions of Lemma~\ref{lem:lower-bound} by Lemma~\ref{lem:Hom-coordinates}. Applying that lemma with $\Lambda=B$, $G=B\oplus DB$, and $d=r=3$ proves
\begin{equation}\label{eq:B-lower}
 \repdim B\geq5.
\end{equation}

\section{The representation dimension of the symmetric algebra}\label{sec:A-lower}

Use the same family $X_R$ as an $A\otimes_kR$-module via $A\to B$, and write $\rho_\lambda^A$ for this action. Fix $K/k$ and $\alpha\in K^3$. For $q$ as in \eqref{eq:q}, put
\[
 z=tq\in A_K.
\]
Its square is $t^2q^2=0$. Its action on $X_\alpha$ is zero, because it shifts one layer and applies $\sigma_\alpha(q)=0$.

Let $w=1\in (N_\alpha)_0$. Define $\psi:X_\alpha\to K$ to take the coefficient of the monomial $x_1x_2$ in the last layer and to be zero on the other two layers. For $F\in C^2(A_K,X_\alpha)$ put
\[
 \mathcal Z_A(F)=\psi F(z,z)w.
\]
Every $1$-cochain $f$ satisfies
\[
 (\delta f)(z,z)=\rho_\alpha^A(z)f(z)+f(z^2)+f(z)\rho_\alpha^A(z)=0,
\]
so $\mathcal Z_A$ vanishes on coboundaries. If $D_i^A$ denotes the derivative of the $A_K$ action on $X_R\otimes_kK$, then $D_i^A(z)$ shifts one layer and multiplies by $x_i$. Therefore
\[
 D_2^A(z)D_1^A(z)w=x_1x_2\in(N_\alpha)_2,
 \qquad
 \psi D_2^A(z)D_1^A(z)w=1.
\]
The bar calculation of Section~\ref{sec:homological} gives a nonzero product of the first two coordinate extension classes in $\Ext^2_{A_K}(X_\alpha,X_\alpha)$.

Take $\Lambda=A$ and $G=A$ in Lemma~\ref{lem:lower-bound}. Evaluation at $1$ identifies $\Hom_A(A,X_R)$ with $X_R$, and $\End_A(A)^{\op}\simeq A$ identifies the precomposition action with its given $A$-action. These identifications commute with all base changes. With $r=3$ and $d=2$, that lemma gives $\repdim A\geq4$. Proposition~\ref{prop:upper} gives the reverse inequality, and hence
\[
 \repdim A=4.
\]

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:structure} gives $\dim_k A=34$, $\soc A=k\omega$, and the nonsemisimple quotient $B$ of dimension $33$. The computations above give $\repdim A=4$ and \eqref{eq:B-lower}. Since $A$ is local, the regular module is indecomposable. It is projective by definition and injective by symmetry. Thus it satisfies all the asserted properties.
\end{proof}

% END ORIGINAL BODY RD3_socle_quotients
\clearpage
\endgroup

\clearpage
\part{Square-zero ideals (2002) and triangular extensions (2008)}
\begingroup
\LocalContents{rdfourseven}
\setlist{itemsep=3pt,topsep=5pt}
% BEGIN ORIGINAL BODY RD4_RD7_counterexample
\section{Introduction}

Let $B$ be a finite-dimensional algebra over a field $k$, and
write $D=\Hom_k(-,k)$. Its representation dimension is
\begin{equation}\label{eq:definition}
 \repdim B=
 \inf\{\gldim\End_B(G)^{\op}:
        B\oplus DB\in\add G\}.
\end{equation}
Here $\gldim$ denotes global dimension, the superscript $\op$
denotes the opposite algebra, and $\add G$ consists of the
direct summands of finite direct sums of copies of $G$.
The condition in \eqref{eq:definition} says that
$G$ is a generator and a cogenerator. All modules in this paper are
finite-dimensional left modules unless a coefficient ring is specified.

Auslander introduced representation dimension in 1971 and proved that
representation-finite algebras are precisely those with representation
dimension at most $2$ \cite{Aus71}. For a nonsemisimple
representation-finite algebra the value is $2$. The next possible value,
$3$, is therefore the first one relevant to representation-infinite
algebras. Iyama proved that the invariant is finite for every Artin
algebra \cite{Iya03}. Rouquier's calculation for exterior algebras
produced arbitrarily large values \cite{Rou06}. These results leave
the behavior of representation dimension under elementary algebra
constructions as a separate problem.

One such construction is passage from an algebra to a quotient by a
square-zero ideal. Xi's manuscript dated December 15, 2002
contains the following question \cite[Section~5, Question~4]{Xi04}.
He included it in his January 2003 problem list \cite{XiProblems};
the paper appeared in 2004, and the question was restated in
\cite[p.~633]{Xi06}.

\begin{question}[Xi]\label{qu:xi}
Let $I$ be an ideal of an Artin algebra $B$. If $I^2=0$ and
$B/I$ is representation-finite, must $\repdim B\leq3$?
\end{question}

The radical-square-zero case belongs to the classical positive results
on representation dimension. Xi proved a more general sufficient
condition: if
$I\rad B=\rad B\,I=0$ and $B/I$ is representation-finite, then
$\repdim B\leq3$ \cite[Theorem~5.2]{Xi06}.
Here $\rad B$ denotes the Jacobson radical.
The distinction between an
ideal whose square vanishes and one annihilated on both sides by the
radical is relevant to Question~\ref{qu:xi}.

A related question concerns a triangular decomposition. Ringel's
problem list of February 2008 \cite{RingelProblems} asks whether an
idempotent $e\in B$ satisfying $(1-e)Be=0$ necessarily gives
\begin{equation}\label{eq:ringel}
 \nrepdim B\leq
 1+\max\{0,\nrepdim eBe\}
   +\max\{0,\nrepdim(1-e)B(1-e)\}.
\end{equation}
In the normalization used there, a nonsemisimple algebra has
$\nrepdim B=\repdim B-2$, and a semisimple algebra has normalized
value $-1$ \cite{RingelSurvey}. In particular, when both diagonal
algebras are nonsemisimple and representation-finite, the proposed
bound \eqref{eq:ringel} is $\repdim B\leq3$. More generally, for
nonsemisimple diagonal blocks $B_1,B_2$, it reads
$\repdim B\leq\repdim B_1+\repdim B_2-1$.

The existing results for triangular matrix algebras depend on the
diagonal algebras and the connecting bimodule. For example,
for a hereditary algebra over an algebraically closed field,
Yin and Zhang obtain upper bounds of $3$ in Dynkin type and
$4$ in the remaining cases for its $2$ by $2$ triangular matrix
algebra \cite{YZ13}. The triangular
algebras considered below instead have the same nonsemisimple
representation-finite algebra on both diagonal blocks and two
copies of its regular bimodule between them.

Write $K_2$ for the quiver with vertices $Y,X$ and two arrows
from $Y$ to $X$, and put $H=kK_2$. For $n\geq1$, set
$R_n=k[x]/(x^n)$. The main result is the following.

\begin{theorem}\label{thm:main}
For every field $k$ and every integer $n\geq6$, the algebra
\begin{equation}\label{eq:algebra}
 A_n=R_n\otimes_k H
 \cong
 \begin{pmatrix}R_n&R_n\oplus R_n\\0&R_n\end{pmatrix}
\end{equation}
satisfies $\repdim A_n\geq4$.
\end{theorem}

\begin{corollary}\label{cor:questions}
For every field $k$, the algebra $A_6$ has dimension $24$ and an ideal
\[
 I=\begin{pmatrix}0&R_6\oplus R_6\\0&0\end{pmatrix}
\]
such that $I^2=0$ and $A_6/I\cong R_6\times R_6$ is
representation-finite. Both diagonal algebras have representation
dimension $2$, whereas $\repdim A_6\geq4$.
Consequently Question~\ref{qu:xi} and \eqref{eq:ringel} have
negative answers.
\end{corollary}

Tensor products provide a second comparison. For finite-dimensional
algebras $B,C$ over a perfect field, Xi proved the bound
\cite[Theorem~3.5]{Xi00}
\[
 \repdim(B\otimes_k C)\leq\repdim B+\repdim C.
\]
Ringel computed the value $m+2$
for a tensor product of $m$ representation-infinite path algebras
of bipartite quivers \cite[Corollary~9.4]{RingelTensor}.
In Theorem~\ref{thm:main}, the factor $R_n$ is representation-finite.

The construction uses a classical family of submodules of
$R_6\oplus R_4\oplus R_2$. Birkhoff's work on subgroups of abelian
groups is the starting point for this family \cite{Bir35}.
Ringel and Schmidmeier developed the corresponding theory of invariant
subspaces of nilpotent operators \cite{RS08}; their later account
gives the standard Birkhoff family explicitly
\cite[Section~2.7]{RS25}. We use the embedding
\[
 R_4u\oplus R_2v\longrightarrow R_6e\oplus R_4f\oplus R_2g,
 \qquad
 u\longmapsto x^2e+xf+sg,\quad
 v\longmapsto x^2f+xg.
\]
Four coefficients distinguish its parameter derivative from every
infinitesimal change of basis in the source and target.

The lower-bound argument is related to Oppermann's use of polynomial
module families and Yoneda products
\cite[Corollary~4.9]{Opp09}; see also
\cite[Theorem~3.5]{OppOne}. We add a second parameter through the
two Kronecker arrows and compute the product after applying
$\Hom_{A_n}(A_n\oplus DA_n,-)$. The computation takes place in
the full endomorphism algebra of $A_n\oplus DA_n$. If the product
were zero, its arbitrary second-order corrections would force the
Birkhoff derivative to come from changes of basis at the two
endpoints. The coefficient calculation excludes this.

Finally, a maximal-minor argument transfers the two parameter
extensions to the endomorphism algebra of any generator-cogenerator.
An injective copresentation then gives a nonzero fourth extension
group. We give these steps explicitly, including the scalar-extension
argument for finite fields.

\section{Parameter extensions and ordinary Yoneda products}

We first record the elementary form of the obstruction calculation.
Let $B$ be a finite-dimensional $k$-algebra, let $W$ be a
$B$-module, and write $\rho:B\to\End_k(W)$ for its action.
A $k$-linear map $d:B\to\End_k(W)$ is a derivation relative to
$\rho$ if
\[
 d(ab)=\rho(a)d(b)+d(a)\rho(b).
\]
It defines a self-extension of $W$ whose action on $W\oplus W$ is
\begin{equation}\label{eq:extensionmatrix}
 a\longmapsto
 \begin{pmatrix}\rho(a)&d(a)\\0&\rho(a)\end{pmatrix}.
\end{equation}

If $\rho_{s,t}$ is a polynomial family of representations on a fixed
free $k[s,t]$-module, evaluation of its two derivatives at a point
$(s_0,t_0)$ gives derivations $d_s,d_t$. Their extension classes
will be denoted by $\xi_s,\xi_t$. Equivalently, these are the
extensions obtained by restricting the family to
$s=s_0+\varepsilon,t=t_0$ and to
$s=s_0,t=t_0+\varepsilon$, respectively, with $\varepsilon^2=0$.
We use the product in which the $s$-extension is the left factor.

\begin{lemma}\label{lem:ordinary}
The product $\xi_s\xi_t\in\Ext_B^2(W,W)$ is represented in the
ordinary bar complex by
\[
 (a,b)\longmapsto d_s(a)d_t(b).
\]
If it is zero, there exists a $k$-linear map
$\theta:B\to\End_k(W)$ satisfying
\begin{equation}\label{eq:barboundary}
 \rho(a)\theta(b)-\theta(ab)+\theta(a)\rho(b)
     =d_s(a)d_t(b).
\end{equation}
Equivalently,
\begin{equation}\label{eq:threeblocks}
 a\longmapsto
 \begin{pmatrix}
  \rho(a)&d_s(a)&-\theta(a)\\
  0&\rho(a)&d_t(a)\\
  0&0&\rho(a)
 \end{pmatrix}
\end{equation}
is a representation of $B$.
\end{lemma}

\begin{proof}
The bar resolution of $W$ has terms
$B\otimes_k B^{\otimes_k m}\otimes_k W$ in degree $m$.
They are free left $B$-modules. For $m\geq1$, its differential is
\[
\begin{aligned}
 \partial_m(b_0\otimes\cdots\otimes b_m\otimes w)
 ={}&\sum_{j=0}^{m-1}(-1)^j
 b_0\otimes\cdots\otimes b_jb_{j+1}\otimes\cdots\otimes b_m\otimes w\\
 &+(-1)^m b_0\otimes\cdots\otimes b_{m-1}\otimes\rho(b_m)w.
\end{aligned}
\]
The augmentation is $b_0\otimes w\mapsto\rho(b_0)w$.
Inserting $1$ as a new first tensor factor, including
$w\mapsto1\otimes w$ in degree $-1$, gives maps $h_m$
satisfying $\partial_{m+1}h_m+h_{m-1}\partial_m=\id$:
the first summand of $\partial h$ is the identity and the
remaining summands cancel those of $h\partial$.
Thus the augmented complex is exact.
Applying $\Hom_B(-,W)$ identifies
degree $m$ with
$\Hom_k(B^{\otimes m},\End_k W)$. In degrees one and two its
differential on $\theta$ is the left-hand side of
\eqref{eq:barboundary}.

The identification of the product can also be seen from extensions.
Apply $\Ext_B^1(W,-)$ to the $s$-extension
$0\to W\to E_s\to W\to0$. Its connecting homomorphism sends
$\xi_t$ to $\xi_s\xi_t$. Lifting the derivation $d_t$ to a
cochain with values in $E_s=W\oplus W$ introduces a first
component $-\theta$. The condition that this lift be a cocycle
is precisely \eqref{eq:barboundary}. This also proves that
the correction variable $\theta$ ranges over the full space
of $k$-linear cochains.
Multiplication of the three block matrices gives the equivalence
with \eqref{eq:threeblocks}.
\end{proof}

Suppose now that $B$ is presented by a quiver with relations and that
the vertex spaces of the polynomial family are fixed. Then both
derivations vanish on the vertex idempotents.

\begin{lemma}\label{lem:idempotents}
In \eqref{eq:threeblocks}, the upper-right corrections to all
vertex idempotents can be made zero by a change of basis that
leaves the diagonal and the two adjacent blocks unchanged.
After this change of basis, the relation equations admit all
maps between the prescribed vertex spaces of each arrow or
loop as correction variables.
\end{lemma}

\begin{proof}
Write $e_0,\ldots,e_m$ for the vertex idempotents and write
$\kappa=-\theta$ for the upper-right cochain in
\eqref{eq:threeblocks}. Its restriction to
$k e_0\oplus\cdots\oplus k e_m$ is a derivation, since the
adjacent blocks vanish there. Set
\[
 Q=\sum_i\kappa(e_i)\rho(e_i).
\]
Using $e_ie_j=\delta_{ij}e_j$ in the derivation identity gives
\[
 Q\rho(e_j)=\kappa(e_j)\rho(e_j),\qquad
 \rho(e_j)Q=-\kappa(e_j)(1-\rho(e_j)).
\]
Subtracting gives $Q\rho(e_j)-\rho(e_j)Q=\kappa(e_j)$.
Conjugation by the identity matrix
with upper-right block $-Q$ therefore removes each
$\kappa(e_j)$. Products involving an upper-right block and an
adjacent strictly upper-triangular block are zero, so the two
derivations are unchanged. For an arrow $a=e_jae_i$, its
upper-right block consequently belongs to
$\Hom_k(e_iW,e_jW)$. The same assertion applies to loops.
\end{proof}

We shall use the following sign convention for the resulting
relation equations. The correction attached to a generator is its
value under $\theta$, so that its upper-right block in
\eqref{eq:threeblocks} is the negative of that correction.
For a quadratic zero relation $ab=0$, the equation is
\begin{equation}\label{eq:relationlinear}
 \rho(a)\theta(b)+\theta(a)\rho(b)=d_s(a)d_t(b).
\end{equation}
For a difference of quadratic paths, the corresponding equations
are subtracted. This follows directly by taking the upper-right
block of the relation in \eqref{eq:threeblocks}.

\section{A family of embeddings}

Fix $n\geq6$ and write $R=R_n$.
For $1\leq j\leq n$, the notation $R_j$ also denotes the
$R$-module obtained from the quotient $R\to k[x]/(x^j)$.
For any $R$-module $U$, let $x_U$ denote the endomorphism
given by multiplication by $x$.

The bilinear form on $R$ defined by
\[
 (a,b)\longmapsto [x^{n-1}](ab)
\]
where $[x^{n-1}]$ extracts the coefficient of $x^{n-1}$,
is nondegenerate and associative. Indeed, the monomial bases pair
$x^i$ with $x^{n-1-i}$. It identifies $R$ with $DR$ as an
$R$-bimodule. Evaluation at $1$ identifies
$\Hom_R(U,DR)$ with $DU$ for every finite $R$-module $U$.
Since $k$-duality is exact, $DR$, and hence $R$, is injective.
Every finite projective $R$-module is a direct summand of a finite
sum of copies of $R$, so it is injective as well.

Put
\begin{equation}\label{eq:EZ}
 E=R_6e\oplus R_4f\oplus R_2g,\qquad
 Z=R_4u\oplus R_2v.
\end{equation}
Over $k[s]$, define an $R$-linear map $i_s:Z\to E$ by
\begin{equation}\label{eq:birkhoff}
 i_s(u)=x^2e+xf+sg,\qquad
 i_s(v)=x^2f+xg.
\end{equation}
All modules and maps in a polynomial formula are extended by
scalars to the displayed coefficient ring.

\begin{lemma}\label{lem:embedding}
The map $i_s$ is a split injection as a $k[s]$-module map.
It remains injective after every change of coefficient ring.
\end{lemma}

\begin{proof}
The formulas respect the relations $x^4u=x^2v=0$.
Let $T$ be any commutative $k$-algebra with a chosen value of $s$.
If $i_s(a(x)u+b(x)v)=0$, take $a$ and $b$ of degrees less
than $4$ and $2$, respectively. The $e$-component is $x^2a(x)$
in $T[x]/(x^6)$, so all four coefficients of $a$ are zero.
The remaining $f$-component is $x^2b(x)$ in $T[x]/(x^4)$,
so both coefficients of $b$ are zero.

More explicitly, order the columns by
$(u,xu,x^2u,x^3u,v,xv)$.
The minor on the rows
\[
 (x^2e,x^3e,x^4e,x^5e,x^2f,x^3f)
\]
has diagonal blocks $I_4,I_2$ and zero
upper-right block. Its determinant is $1$, which gives a
$k[s]$-linear left inverse.
\end{proof}

For an $R$-linear map $T:Z\to E$, define
\begin{equation}\label{eq:detector}
 \ell_s(T)=[g]T(u)-s[xf]T(u)
              +s[x^2f]T(v)-s[xg]T(v).
\end{equation}
The notation $[x^jf]$ means the coefficient of $x^jf$ in the
$R_4f$ summand, and similarly for $g$.

\begin{lemma}\label{lem:detector}
For every scalar value of $s$ and every field $k$,
\[
 \ell_s(h i_s)=0,\qquad
 \ell_s(i_s q)=0,\qquad
 \ell_s(i_s')=1
\]
for all $h\in\End_R(E)$ and $q\in\End_R(Z)$.
Here $i_s'$ is the derivative of \eqref{eq:birkhoff}.
\end{lemma}

\begin{proof}
An $R$-linear map $R_b\to R_a$ sends the cyclic generator to
an element divisible by $x^{\max(a-b,0)}$.
This determines which coefficients can occur in
\eqref{eq:detector}. Let
$\alpha=[f]h(f)$ and $\beta=[g]h(g)$.
The four coefficients of $h i_s$, in the order appearing in
\eqref{eq:detector}, are
\begin{equation}\label{eq:hcoefficients}
 (s\beta,\alpha,\alpha,\beta).
\end{equation}
For the first one, the summands $x^2h(e)$ and $xh(f)$
contribute no constant $g$ coefficient.
For the second, $x^2h(e)$ has $f$-degree at least $2$,
and the $f$-component of $h(g)$ is divisible by $x^2$.
For the third, the $f$-component of $xh(g)$ is divisible
by $x^3$.
For the fourth, $x^2h(f)$ has zero $g$-component.
These observations prove every entry of \eqref{eq:hcoefficients}.
Its value under the weights $(1,-s,s,-s)$ is zero.

Every endomorphism of $Z$ has the form
\[
 q(u)=a(x)u+b(x)v,\qquad
 q(v)=x^2c(x)u+d(x)v.
\]
The same four coefficients of $i_s q$ are
\[
 (s a(0),a(0),d(0),d(0)).
\]
Their weighted sum is again zero. Finally,
$i_s'(u)=g$ and $i_s'(v)=0$, so
$\ell_s(i_s')=1$.
\end{proof}

\section{The canonical endomorphism algebra}

We use the convention that an $H$-module is a tuple
$(X,Y;F_0,F_1)$ with $F_i:Y\to X$. Let
$\iota_i:k\to k^2$ and $\pi_i:k^2\to k$, for $i=0,1$,
be the coordinate inclusions and projections.
The indecomposable projective and injective $H$-modules are
\[
 P_X=(k,0),\qquad
 P_Y=(k^2,k;\iota_0,\iota_1),\qquad
 I_X=(k,k^2;\pi_0,\pi_1),\qquad
 I_Y=(0,k).
\]
Write
\[
 \mathcal E=\End_H(H\oplus DH)^{\op}.
\]

\begin{lemma}\label{lem:canonicalalgebra}
The algebra $\mathcal E$ has quiver
\[
 0\xrightarrow{a_0,a_1}1
  \xrightarrow{b_0,b_1}2
  \xrightarrow{c_0,c_1}3
\]
and defining relations
\begin{equation}\label{eq:sixrelations}
\begin{gathered}
 b_0a_1=b_1a_0=0,\qquad b_0a_0=b_1a_1,\\
 c_0b_1=c_1b_0=0,\qquad c_0b_0=c_1b_1 .
\end{gathered}
\end{equation}
For $A=A_n$ and $G_0=A\oplus DA$, one has
\begin{equation}\label{eq:gamma}
 \Gamma:=\End_A(G_0)^{\op}\cong R\otimes_k\mathcal E.
\end{equation}
Thus a complete presentation of $\Gamma$ is obtained by adding
a loop $x_j$ at each vertex $j$, with relations
$x_j^n=0$ and
$x_{\mathrm{target}(a)}a=a x_{\mathrm{source}(a)}$
for each of the six arrows $a$.
\end{lemma}

\begin{proof}
A morphism of Kronecker representations is a pair
$(f_X,f_Y)$ satisfying $f_XF_i=F_i'f_Y$ for $i=0,1$.
Solving these equations for the four displayed modules gives the
following dimensions, with sources indexing rows:
\[
\begin{array}{c|rrrr}
 \dim_k\Hom_H(-,-)&P_X&P_Y&I_X&I_Y\\ \hline
 P_X&1&2&1&0\\
 P_Y&0&1&2&1\\
 I_X&0&0&1&2\\
 I_Y&0&0&0&1
\end{array}
\]
For completeness, the three two-dimensional Hom spaces have
bases consisting of the maps
\[
 P_X\to P_Y:\ (\iota_i,0),\qquad
 P_Y\to I_X:\ (\pi_i,\iota_i),\qquad
 I_X\to I_Y:\ (0,\pi_i).
\]
The two further off-diagonal Hom spaces are generated by
$P_X\to I_X$ with $X$-component $\id_k$ and
$P_Y\to I_Y$ with $Y$-component $\id_k$.
The endomorphisms of each of the four modules are scalar:
for $P_Y$ and $I_X$ this follows by applying both coordinate
inclusions or projections. The equations for every reverse
Hom space force both components to be zero.

Order the summands as $(I_Y,I_X,P_Y,P_X)$ and pass to the
opposite endomorphism algebra. The displayed bases become
the arrows $a_i,b_i,c_i$. Their adjacent compositions are
the pairings $\pi_i\iota_j=\delta_{ij}$, which give
\eqref{eq:sixrelations}.
Every path of length three is zero. For example,
$c_0b_0a_0=c_1b_1a_0=0$ and
$c_1b_1a_1=c_0b_0a_1=0$; the other paths contain a
zero off-diagonal adjacent pair.
The presented algebra therefore has four vertex paths, six
arrows, and two length-two basis paths. Its dimension is $12$,
equal to the sum of the Hom dimensions above. The maps just
listed give a surjection onto the opposite endomorphism algebra,
so the dimension equality proves that the presentation is complete.

The symmetric form on $R$ gives $DR\cong R$, and hence
$G_0\cong R\otimes_k(H\oplus DH)$.
For finite $H$-modules $U,V$, evaluation on $1\otimes U$
identifies
\[
 \Hom_{R\otimes H}(R\otimes U,R\otimes V)
       \cong R\otimes_k\Hom_H(U,V).
\]
This identification respects composition, proving
\eqref{eq:gamma}. The loop presentation is exactly the
tensor-product presentation.
\end{proof}

Choose the natural projective cover
\begin{equation}\label{eq:cover}
 0\longrightarrow K\xrightarrow{j}P=R\oplus R
       \xrightarrow{p}Z\longrightarrow0,
 \qquad p(a,b)=au+bv.
\end{equation}
Here $K=x^4R\oplus x^2R\cong R_{n-4}\oplus R_{n-2}$.
Set $S=k[s,t]$ and $C_s=i_s p$. Define a family $L$ of
$A$-modules over $S$ by
\begin{equation}\label{eq:family}
 L_X=E,\qquad L_Y=P\oplus E,\qquad
 F_0(a,e)=e,\qquad F_1(a,e)=C_s a-te.
\end{equation}
The $R$-actions on $P,E$ are constant.
Both arrows are $R$-linear, so \eqref{eq:family} is an
$A$--$S$ bimodule free of rank $2n+24$ over $S$.

\begin{lemma}\label{lem:homcoordinates}
The $\Gamma$--$S$ bimodule $N=\Hom_A(G_0,L)$ has vertex
modules
\begin{equation}\label{eq:vertices}
 N_0=K,\qquad N_1=P\oplus K,\qquad
 N_2=P\oplus E,\qquad N_3=E.
\end{equation}
Its arrows are
\begin{equation}\label{eq:arrows}
\begin{gathered}
 a_0=\binom{0}{\id_K},\qquad
 a_1=\binom{j}{-t\id_K},\\
 b_0=\begin{pmatrix}t\id_P&j\\ C_s&0\end{pmatrix},
 \qquad
 b_1=\begin{pmatrix}\id_P&0\\0&0\end{pmatrix},\\
 c_0=(0,\id_E),\qquad c_1=(C_s,-t\id_E).
\end{gathered}
\end{equation}
Every vertex loop is the constant direct-sum action of $x$.
These coordinates commute with every change of coefficient
ring from $S$.
\end{lemma}

\begin{proof}
Evaluation on $1\otimes U$ gives
$\Hom_A(R\otimes U,L)=\Hom_H(U,L)$.
For $U=P_X,P_Y$, these spaces are respectively $L_X,L_Y$,
giving vertices $3,2$.
For $U=I_Y$, they are the common kernel of $F_0,F_1$.
By \eqref{eq:family} this is $jK\oplus0$, giving vertex $0$.

A map $I_X\to L$ is specified by $z\in E$ and
$y_0,y_1\in P\oplus E$ with
$F_i y_j=\delta_{ij}z$.
The equation $F_0y_1=0$ gives $y_1=(b,0)$.
Then $F_1y_1=z$ gives $z=C_s b$.
Write $y_0=(a,C_s b)$ using $F_0y_0=z$.
The remaining equation becomes $C_s(a-tb)=0$.
Since $i_s$ is injective, this is equivalent to
$p(a-tb)=0$, and hence to $a=tb+jw$ for a unique $w\in K$.
Thus the full Hom space is parametrized uniquely by
\begin{equation}\label{eq:homsolution}
 z=C_s b,\qquad
 y_0=(tb+jw,C_s b),\qquad y_1=(b,0),
 \quad (b,w)\in P\oplus K.
\end{equation}

Precomposition with the three bases of maps in the proof of
Lemma~\ref{lem:canonicalalgebra} now gives
\eqref{eq:arrows}. For example, the first two maps insert
a common-kernel vector into $y_0$ or $y_1$ in
\eqref{eq:homsolution}; these give $(0,w)$ and $(jw,-tw)$.
The next two maps evaluate $y_0,y_1$, and the last two
evaluate $F_0,F_1$.
All maps in \eqref{eq:homsolution} are $R$-linear, so the
vertex loop actions have the stated form.

The exact sequence \eqref{eq:cover} is split over $k$,
and Lemma~\ref{lem:embedding} gives injectivity over every
coefficient ring. The same solution of the Hom equations
therefore works after every base change, proving the last
assertion.
\end{proof}

\section{The nonzero parameter product}

\begin{proposition}\label{prop:nonzero}
At every point $(s_0,t_0)\in k^2$, the family $N$ in
Lemma~\ref{lem:homcoordinates} has
\[
 \xi_s\xi_t\neq0
       \quad\hbox{in }\Ext_\Gamma^2(N_{s_0,t_0},N_{s_0,t_0}).
\]
This holds over every field $k$.
\end{proposition}

\begin{proof}
We first reduce to $t_0=0$. For any scalar $\tau$, replace
the generators by
\begin{equation}\label{eq:translation}
 a_1+\tau a_0,\qquad b_0-\tau b_1,\qquad
 c_1+\tau c_0
\end{equation}
in place of $a_1,b_0,c_1$, and leave the other generators
fixed. This preserves all relations of $\Gamma$.
For example,
\[
 (b_0-\tau b_1)(a_1+\tau a_0)
 =\tau(b_0a_0-b_1a_1)=0
\]
and
\[
 (c_1+\tau c_0)(b_0-\tau b_1)
 =\tau(c_0b_0-c_1b_1)=0.
\]
The remaining pairing relations are preserved directly, and
the loops commute with these linear combinations. The inverse
substitution uses $-\tau$. In \eqref{eq:arrows} this replaces
$t$ by $t-\tau$, so choose $\tau=t_0$.

Fix $s=s_0$ and $t=0$, and abbreviate $i=i_{s_0}$,
$C=C_{s_0}$, $i'=i_{s_0}'$, and $C'=i'p$.
Differentiating \eqref{eq:arrows} gives the following
nonzero entries:
\[
\begin{array}{c|cc}
 &d_s&d_t\\ \hline
 a_1&0&\binom{0}{-\id_K}\\[2pt]
 b_0&\begin{pmatrix}0&0\\C'&0\end{pmatrix}
       &\begin{pmatrix}\id_P&0\\0&0\end{pmatrix}\\[5pt]
 c_1&(C',0)&(0,-\id_E).
\end{array}
\]
The other three arrows and all loops have zero derivatives.
For the six relations \eqref{eq:sixrelations}, the only
nonzero ordered product on the right of
\eqref{eq:relationlinear} is
\begin{equation}\label{eq:cupcoordinate}
 c_1b_0:\qquad d_s(c_1)d_t(b_0)=(C',0).
\end{equation}
For example, $d_s(b_0)d_t(a_1)=0$ because the first
matrix vanishes on the $K$ summand.
Both derivatives of every loop are zero, so the product
terms for all loop-commutation and nilpotence relations
are zero as well.

Suppose that the product is zero. Lemmas~\ref{lem:ordinary}
and \ref{lem:idempotents} give corrections to all six
arrows and all four loops. Write the corrections relevant
to \eqref{eq:cupcoordinate} as
\begin{equation}\label{eq:corrections}
 \theta(a_1)=\binom{u_0}{v_0},\qquad
 \theta(b_0)=
 \begin{pmatrix}q_{00}&q_{01}\\q_{10}&q_{11}\end{pmatrix},
 \qquad
 \theta(c_1)=(z_0,z_1).
\end{equation}
Their domains and codomains are those of the arrows in
\eqref{eq:vertices}. In particular,
$v_0:K\to K$, $q_{00}:P\to P$, and $z_1:E\to E$
are initially $k$-linear maps.

At $t=0$, the $P$-component of the correction equation
for $b_0a_1=0$ is
\begin{equation}\label{eq:qkernel}
 q_{00}j+jv_0=0.
\end{equation}
Indeed, $a_1=\binom j0$ and
$b_0=\bigl(\begin{smallmatrix}0&j\\C&0\end{smallmatrix}\bigr)$.
Thus $q_{00}$ preserves $\ker p$ and induces a
$k$-linear map $\bar q:Z\to Z$ characterized by
$p q_{00}=\bar q p$.
Restricting the equation for $c_1b_0$ to the $P$
summand of its source gives
\begin{equation}\label{eq:orbitk}
 Cq_{00}+z_1C=C',\qquad i'=z_1i+i\bar q.
\end{equation}
The second equality follows from the first by substituting
$C=ip$ and using the surjectivity of $p$.

We next use the loop corrections to replace $z_1,\bar q$
by $R$-linear maps. For a $k$-linear map $T:U\to V$,
write
\[
 [x,T]=x_VT-Tx_U.
\]
Let $U_1=\theta(x_1)$ and $U_2=\theta(x_2)$ be
the complete corrections to the loops at $P\oplus K$
and $P\oplus E$. Denote their blocks
$P\to K$ and $E\to P$ by
\[
 D_0:P\to K,\qquad H_0:E\to P,
\]
respectively.
For any arrow $a:i\to j$, its loop-commutation relation
has correction equation
\begin{equation}\label{eq:looplinear}
 [x,\theta(a)]=a\,\theta(x_i)-\theta(x_j)a.
\end{equation}
All matrices on the right are evaluated at the fixed point.

In \eqref{eq:looplinear} for $c_1=(C,0)$, take the
$E$ summand of the source. It gives
\begin{equation}\label{eq:zcomm}
 [x,z_1]=C H_0=i pH_0.
\end{equation}
For $b_0$, take the block $P\to P$. It gives
\begin{equation}\label{eq:qcomm}
 [x,q_{00}]=jD_0-H_0 C.
\end{equation}
Apply $p$ to this equality. Since $p$ commutes with $x$,
$pj=0$, and $p q_{00}=\bar q p$, surjectivity of $p$
gives
\begin{equation}\label{eq:qbarcomm}
 [x,\bar q]=-pH_0 i.
\end{equation}
These equations contain the arbitrary loop blocks
$D_0,H_0$.

The $E\to P$ block of the correction equation for
$x_2^n=0$ is
\begin{equation}\label{eq:loopnil}
 \sum_{r=0}^{n-1}x_P^r H_0 x_E^{\,n-1-r}=0.
\end{equation}
There are no products of first-order loop corrections,
because all first derivatives of the loops vanish.
Equation~\eqref{eq:loopnil} says exactly that
\[
 \begin{pmatrix}x_P&H_0\\0&x_E\end{pmatrix}^{n}=0.
\]
This matrix therefore defines an $R$-module extension
of $E$ by $P$. The module $P$ is injective, so the
extension splits. A section has the form
$e\mapsto(-Te,e)$ for a $k$-linear map $T:E\to P$.
Its $R$-linearity gives
\begin{equation}\label{eq:splitloop}
 H_0=x_PT-Tx_E=[x,T].
\end{equation}

Define
\begin{equation}\label{eq:hq}
 h=z_1-i pT,\qquad q=\bar q+pTi.
\end{equation}
Equations~\eqref{eq:zcomm}, \eqref{eq:qbarcomm},
and \eqref{eq:splitloop} give
$[x,h]=[x,q]=0$. Thus
$h\in\End_R(E)$ and $q\in\End_R(Z)$.
The two added terms in \eqref{eq:hq} cancel in
\eqref{eq:orbitk}, giving
\begin{equation}\label{eq:impossible}
 i'=hi+iq.
\end{equation}
Applying Lemma~\ref{lem:detector} to
\eqref{eq:impossible} yields $1=0$.
This contradiction proves the proposition.
\end{proof}

\section{The representation dimension lower bound}

We complete the passage from the canonical endomorphism algebra
to every generator-cogenerator.

\begin{lemma}\label{lem:generic}
Let $B$ be a finite-dimensional $k$-algebra, let
$S=k[s,t]$, and let $L$ be a $B$--$S$ bimodule
free of finite rank over $S$.
For any finite $B$-module $G$, there is a nonzero
$f\in S$ such that $\Hom_B(G,L)_f$ is a finite free
$S_f$-module and the natural map
\begin{equation}\label{eq:basechange}
 \Hom_B(G,L)_f\otimes_{S_f}T
       \longrightarrow\Hom_B(G,L_f\otimes_{S_f}T)
\end{equation}
is an isomorphism for every $S_f$-module $T$.
\end{lemma}

\begin{proof}
Choose a $k$-basis $b_1,\ldots,b_d$ of $B$, a
$k$-basis of $G$, and an $S$-basis of $L$.
The $B$-linear maps are the kernel of
the matrix over $S$ that sends an $S$-valued matrix $V$
to the tuple
\[
 \bigl(\rho_L(b_j)V-V\rho_G(b_j)\bigr)_{j=1}^{d}.
\]
Here $\rho_L$ and $\rho_G$ denote the action matrices in
the chosen bases.
Call this matrix $\Phi$.
Let $r$ be its rank over $k(s,t)$.
If $r=0$, the matrix is zero and we may take $f=1$.
Otherwise choose a nonzero $r$ by $r$ minor $f$.
After permuting rows and columns, write
$\Phi=\bigl(\begin{smallmatrix}D&B_0\\C_0&E_0\end{smallmatrix}\bigr)$
with $\det D=f$.
Over $S_f$, block elimination reduces it to a matrix
with diagonal blocks $I_r$ and
$E_0-C_0D^{-1}B_0$.
The latter block is zero, since the rank over the
fraction field is $r$. It is already zero over $S_f$,
which embeds in that field.
Thus invertible operations over $S_f$ put $\Phi$
in the form $\operatorname{diag}(I_r,0)$.

This description exhibits its kernel as a free direct
summand and remains valid after tensoring by every $T$.
The kernel of the tensor product matrix consists exactly
of the $B$-linear maps on the right of
\eqref{eq:basechange}, proving the assertion.
\end{proof}

\begin{lemma}\label{lem:shift}
Let $G$ be a generator-cogenerator for a finite-dimensional
algebra $B$, and put $\Delta=\End_B(G)^{\op}$.
If $Y=\Hom_B(G,M)$ and
$\Ext_\Delta^2(Y,Y)\neq0$, then $\gldim\Delta\geq4$.
\end{lemma}

\begin{proof}
Choose an injective copresentation
$0\to M\to J^0\to J^1$, exact at $M$ and $J^0$.
For example, embed $M$ in an injective $J^0$ and
embed its cokernel in an injective $J^1$.
Since $G$ is a cogenerator, $J^0,J^1$ belong to
$\add G$. Hence
$Q^i=\Hom_B(G,J^i)$ are projective $\Delta$-modules.
Left exactness gives an exact sequence
\[
 0\longrightarrow Y\longrightarrow Q^0
 \longrightarrow Q^1\longrightarrow T_0\longrightarrow0,
\]
where $T_0$ is the cokernel of the displayed map.
Put $U=\im(Q^0\to Q^1)$.
The two short exact sequences, with the projectivity
of $Q^0,Q^1$, give
\[
 \Ext_\Delta^2(Y,Y)
 \cong\Ext_\Delta^3(U,Y)
 \cong\Ext_\Delta^4(T_0,Y).
\]
The last group is nonzero, proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $G$ be any generator-cogenerator for $A=A_n$.
Replacing $G$ by $G\oplus G_0$, where $G_0=A\oplus DA$,
does not change $\add G$. The corresponding endomorphism
algebras are Morita equivalent and have the same global
dimension. We may therefore assume that $G_0$ is an
actual summand of $G$. Set $\Delta=\End_A(G)^{\op}$,
and let $e\in\Delta$ be its summand idempotent.
Then $e\Delta e=\Gamma$.

Apply Lemma~\ref{lem:generic} to the family $L$ in
\eqref{eq:family}. On $S_f$, the module
$\mathcal Y=\Hom_A(G,L)_f$ is free, and the Hom
identification commutes with every coefficient-module
base change. Suppose first that $k$ is infinite.
Choose $(s_0,t_0)\in k^2$ with $f(s_0,t_0)\neq0$.
Such a point exists because a nonzero polynomial in
two variables cannot vanish on all of $k^2$ over
an infinite field.

The specializations
\[
 S_f/\bigl((s-s_0)^2,t-t_0\bigr),\qquad
 S_f/\bigl(s-s_0,(t-t_0)^2\bigr)
\]
give two self-extensions of
$Y=\Hom_A(G,L_{s_0,t_0})$ as a $\Delta$-module.
They are exact because $\mathcal Y$ is free over $S_f$.
The functor $e(-)$ is exact: it is the projection onto
the summand selected by an idempotent. It sends these
two extensions to the parameter extensions of
$\Hom_A(G_0,L_{s_0,t_0})$ in
Lemma~\ref{lem:homcoordinates}.
Exact functors preserve splicing of extensions and
the zero extension class. Their Yoneda product is
therefore nonzero, by Proposition~\ref{prop:nonzero}.
Thus $\Ext_\Delta^2(Y,Y)\neq0$, and
Lemma~\ref{lem:shift} gives $\gldim\Delta\geq4$.

Now let $k$ be finite. Choose a point of the same
nonempty principal open set over an algebraic closure.
Its two coordinates lie in a finite extension $k'/k$,
which is separable. Over $k'$, the preceding construction
at that point gives a nonzero fourth extension group
for $\Delta_{k'}=k'\otimes_k\Delta$.
Here
\[
 A_{k'}=k'\otimes_kA,\qquad
 \Delta_{k'}\cong\End_{A_{k'}}(k'\otimes_kG)^{\op},
\]
since the finite linear equations defining Hom commute
with the flat extension $k'/k$.
The base-changed module $k'\otimes_kG$ is still a
generator-cogenerator: $k'\otimes_kDA$ is the $k'$-dual
of $A_{k'}$, and the relevant summand decompositions
base-change. Proposition~\ref{prop:nonzero} applies
over $k'$ as well.

If $\gldim\Delta\leq3$, then
$\gldim\Delta_{k'}\leq3$, as can be checked directly.
For a finite $\Delta_{k'}$-module $V$, restrict it to
$\Delta$ and choose a projective resolution of length
at most $3$. Inducing it to $\Delta_{k'}$ is exact and
gives the same bound for
$\Delta_{k'}\otimes_\Delta V$.
We construct the separability element used to split the
induced module. Write $k'=k(\alpha)$, with separable minimal
polynomial $m(z)\in k[z]$, and identify
$k'\otimes_k k'$ with $k'[z]/(m(z))$, where
$z=1\otimes\alpha$ and $k'$ acts through the first factor.
Put $q(z)=m(z)/(z-\alpha)$ in $k'[z]$.
Then $q(\alpha)=m'(\alpha)\neq0$. The element
$\eta=q(z)/q(\alpha)$ has multiplication image $1$ and
satisfies $(z-\alpha)\eta=0$. Since $\alpha$ generates
$k'$ over $k$, it follows that
$(c\otimes1)\eta=(1\otimes c)\eta$ for every $c\in k'$.
Writing $\eta=\sum_i a_i\otimes b_i$ gives
$\sum_i a_ib_i=1$ and
$\sum_i ca_i\otimes b_i=\sum_i a_i\otimes b_ic$
for every $c\in k'$.
The map
\[
 V\longrightarrow\Delta_{k'}\otimes_\Delta V,\qquad
 v\longmapsto\sum_i(a_i\otimes1)\otimes b_i v
\]
is a $\Delta_{k'}$-linear section of the multiplication
map. Hence $V$ is a direct summand of the induced
module and has projective dimension at most $3$.
This contradicts the nonzero fourth extension group.
It follows that $\gldim\Delta\geq4$ over a finite
field also.

The inequality holds for every $G$ in
\eqref{eq:definition}, proving $\repdim A_n\geq4$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:questions}]
The tensor-product description gives
$\dim_k A_6=6\dim_k H=24$.
Multiplication of triangular matrices shows that
the indicated ideal $I$ has square zero and that
$A_6/I=R_6\times R_6$.
Every finite $R_6$-module is a direct sum of
$R_1,\ldots,R_6$: this is the decomposition into
Jordan blocks of a nilpotent operator, valid over
every field. Thus both diagonal blocks and their
product are representation-finite and nonsemisimple.
Auslander's characterization gives representation
dimension $2$ for each.

For $e=\operatorname{diag}(1,0)$, one has
$(1-e)A_6e=0$ and
$eA_6e\cong(1-e)A_6(1-e)\cong R_6$.
The right-hand side of \eqref{eq:ringel} is therefore
$1$, whereas Theorem~\ref{thm:main} gives
$\nrepdim A_6\geq2$.
The same theorem contradicts the bound in
Question~\ref{qu:xi}.
\end{proof}

In this example the connecting bimodule $R_6\oplus R_6$
is free of rank $2$ on both sides. Moreover,
$I\rad A_6=\rad A_6\,I$ identifies with
$xR_6\oplus xR_6$ and is nonzero.
Thus the example also separates the square-zero
hypothesis in Question~\ref{qu:xi} from the radical
annihilation hypothesis of Xi's theorem.

% END ORIGINAL BODY RD4_RD7_counterexample
\clearpage
\endgroup

\clearpage
\part{The bound for monomial algebras (2008)}
\begingroup
\LocalContents{rdfive}
\setlist{itemsep=3pt,topsep=5pt}
% BEGIN ORIGINAL BODY RD5_monomial_counterexample
\section{Introduction}

Auslander introduced representation dimension in his 1971 Queen Mary
College notes \cite{Auslander}. For a finite-dimensional algebra $A$ over
a field $k$, it is defined by
\begin{equation}\label{eq:repdim-definition}
 \repdim A=\inf\{\gldim\End_A(G)^{\op}:
                  A\oplus DA\in\add G\},
 \qquad D=\Hom_k(-,k).
\end{equation}
Here $\add G$ consists of the direct summands of finite direct sums of
copies of the finite-dimensional left $A$-module $G$. The condition in
\eqref{eq:repdim-definition} says that $G$ is a generator and a
cogenerator. We use left modules throughout; the opposite endomorphism
algebra in this formula gives the same numerical invariant as the usual
endomorphism-algebra convention. Auslander proved that an algebra is of
finite representation type precisely when its representation dimension
is at most two.

Iyama proved that every Artin algebra has finite representation dimension
\cite{Iyama}. Rouquier subsequently computed the representation dimension
of the exterior algebra on an $n$-dimensional vector space as $n+1$
for $n\geq1$ \cite{Rouquier}. For a
generator-cogenerator $G$, the inequality
$\gldim\End_A(G)\leq3$ is equivalent to the existence, for every module
$X$, of an exact sequence
\[
 0\longrightarrow G_1\longrightarrow G_0\longrightarrow X
 \longrightarrow0
\]
with $G_0,G_1\in\add G$ which remains exact after applying
$\Hom_A(G,-)$; see \cite[Lemma 2.1]{EHIS}.

A finite-dimensional monomial algebra is a quotient $k\mathcal Q/I$ of
the path algebra of a finite quiver by an admissible ideal generated by
paths. In his problem list for the 2008 Bielefeld workshop,
Ringel listed the question whether every monomial algebra has normalized
representation dimension at most one \cite{RingelQuestions}. The
normalization subtracts two from ordinary representation dimension for
nonsemisimple algebras \cite{RingelSurvey}. Thus the question is whether
\begin{equation}\label{eq:question}
                    \repdim A\leq3
\end{equation}
for every finite-dimensional monomial algebra $A$.

Several classes of monomial algebras satisfy this bound.
Erdmann, Holm, Iyama and Schr\"oer proved that a radical embedding into
an algebra of finite representation type yields representation dimension
at most three \cite[Theorem 1.1]{EHIS}; their applications include
special biserial algebras. Dugas, Huisgen-Zimmermann and Learned proved
the bound for truncated path algebras, whose defining ideal is generated
by all paths of one fixed length \cite[Corollary 2.3]{DHL}.
Ringel established it for torsionless-finite Artin algebras, meaning that
there are only finitely many isomorphism classes of indecomposable
submodules of projective modules \cite[Corollary 4.2]{Ringel2012}.
Over an algebraically closed field, Schroll constructed radical embeddings
for monomial special multiserial algebras and obtained the same bound
\cite[Theorem 1 and Corollary 2]{Schroll}. In the special multiserial
condition, every arrow has at most one permitted successor and at most
one permitted predecessor. In a recent preprint, Chen, Chen, Wen and Xia
prove the same upper bound for tame algebras over algebraically closed
fields \cite[Theorem 1.3]{CCWX}. The construction below uses branching at a
single central vertex to obtain a nonzero twofold extension product.

For lower bounds, Oppermann developed a method using families of modules
over commutative parameter rings \cite{Oppermann}. A family which is finite
projective over a polynomial ring in $d$ variables gives the bound $d+2$ when the induced
map on degree-$d$ Yoneda extensions is nonzero on a dense set of closed
points. The two-variable case is also stated in
\cite[Theorem 3.5]{OppermannOnePoint}. We give a direct proof of the
free two-variable case used here.

\begin{theorem}\label{thm:main}
For every field $k$, the quiver and the 39 quadratic monomial relations
specified in Section~\ref{sec:algebra} define an algebra $A$ satisfying
\[
 \dim_k A=168,\qquad (\rad A)^3=0,\qquad
 \gldim A=2,\qquad \repdim A\geq4.
\]
\end{theorem}

The algebra has twelve source vertices, one central vertex and thirteen
sink vertices. Its relations admit a family over $k[s,t]$ of rank
twenty-eight. The matrices of this family describe points and lines in
three homogeneous coordinates. Two coordinate self-extensions of each
fiber have a product detected by an integral polynomial functional with
value $-1$. An explicit projective resolution computes the entire
degree-two boundary space. The resulting nonzero extension persists
after applying $\Hom_A(G,-)$ at a suitable parameter for each
generator-cogenerator $G$. An injective copresentation then gives a
nonzero degree-four extension over $\End_A(G)^{\op}$.

Theorem~\ref{thm:main} answers \eqref{eq:question} negatively. The
quiver and its zero relations are the same over every field, and the
failure occurs already at global dimension two.

\section{The algebra and its polynomial family}\label{sec:algebra}

Let
\[
\begin{split}
 \PP&=\{E_x,E_y,O,D,P,Q,P_y,Q_y,P_1,Q_1,R,S\},\\
 \LL&=\{X,Y,I,H,T_s,T_t,V_s,V_t,H_s,H_t,M_s,M_t,V_{st}\}.
\end{split}
\]
These are sets of formal vertex labels. The subscripts are part of the
labels. Let $\mathcal Q$ have vertex set $\PP\sqcup\{c\}\sqcup\LL$
and arrows
\[
 a_p:p\longrightarrow c\quad(p\in\PP),\qquad
 b_\ell:c\longrightarrow\ell\quad(\ell\in\LL).
\]
Paths are composed from right to left, so $b_\ell a_p$ starts at $p$
and ends at $\ell$.

\begin{definition}\label{def:algebra}
Let $\ZZ\subset\PP\times\LL$ consist of the pairs in
Table~\ref{tab:relations}, and set
\[
                A=k\mathcal Q/(b_\ell a_p:(p,\ell)\in\ZZ).
\]
\end{definition}

\begin{table}[htbp]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
$p$ & $\ell$ such that $(p,\ell)\in\ZZ$\\
\midrule
$E_x$ & $I,H,H_s,H_t$\\
$E_y$ & $I,V_s,V_t,V_{st}$\\
$O$ & $X,Y,M_s,M_t$\\
$D$ & $I,T_s,T_t$\\
$P$ & $X,T_s,V_s$\\
$Q$ & $X,T_t,V_t$\\
$P_y$ & $Y,T_s,H_s$\\
$Q_y$ & $Y,T_t,H_t$\\
$P_1$ & $H,V_s,M_s$\\
$Q_1$ & $H,V_t,M_t$\\
$R$ & $H_t,M_s,V_{st}$\\
$S$ & $H_s,M_t,V_{st}$\\
\bottomrule
\end{tabular}
\caption{The complete set of defining zero relations.}\label{tab:relations}
\end{table}

The ideal in Definition~\ref{def:algebra} is generated by 39 distinct
paths of length two. The quiver has no paths of length three, and hence
the ideal is admissible. The vertex paths, the 25 arrows and the
$12\cdot13-39=117$ remaining paths of length two form a basis of $A$.
It follows that
\begin{equation}\label{eq:dimension}
 \dim_k A=26+25+117=168,\qquad (\rad A)^3=0.
\end{equation}
Indeed, the ideal generated by the arrows is nilpotent and its quotient
is $k^{26}$, so it is the Jacobson radical.

Put $B=k[s,t]$. Assign $B$ to each source and each sink and $B^3$ to
$c$. Let $a_p$ act by the column $\uu_p$ and let $b_\ell$ act by the
row $\vv_\ell$ in Table~\ref{tab:vectors}. The table writes the
transpose of each column for readability.

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}ll@{\hspace{15mm}}ll@{}}
\toprule
$p$ & $\uu_p^{\mathsf T}$ & $\ell$ & $\vv_\ell$\\
\midrule
$E_x$ & $(1,0,0)$ & $X$ & $(0,1,0)$\\
$E_y$ & $(0,1,0)$ & $Y$ & $(1,0,0)$\\
$O$ & $(0,0,1)$ & $I$ & $(0,0,1)$\\
$D$ & $(1,-1,0)$ & $H$ & $(0,1,-1)$\\
$P$ & $(s,0,1)$ & $T_s$ & $(1,1,-s)$\\
$Q$ & $(t,0,1)$ & $T_t$ & $(1,1,-t)$\\
$P_y$ & $(0,s,1)$ & $V_s$ & $(1,0,-s)$\\
$Q_y$ & $(0,t,1)$ & $V_t$ & $(1,0,-t)$\\
$P_1$ & $(s,1,1)$ & $H_s$ & $(0,1,-s)$\\
$Q_1$ & $(t,1,1)$ & $H_t$ & $(0,1,-t)$\\
$R$ & $(st,t,1)$ & $M_s$ & $(1,-s,0)$\\
$S$ & $(st,s,1)$ & $M_t$ & $(1,-t,0)$\\
 & & $V_{st}$ & $(1,0,-st)$\\
\bottomrule
\end{tabular}
\caption{The matrices of the polynomial family.}\label{tab:vectors}
\end{table}

\begin{lemma}\label{lem:family}
These matrices define an $A$--$B$-bimodule $L$ which is free of rank
28 as a right $B$-module.
\end{lemma}

\begin{proof}
For each pair in Table~\ref{tab:relations}, the product
$\vv_\ell\uu_p$ is zero in $\mathbb Z[s,t]$. The products for the
twelve successive rows of that table are, in their displayed order,
\[
\begin{array}{c|l}
E_x &(0,0,0,0)\\
E_y &(0,0,0,0)\\
O   &(0,0,0,0)\\
D   &(0,1-1,1-1)\\
P   &(0,s-s,s-s)\\
Q   &(0,t-t,t-t)\\
P_y &(0,s-s,s-s)\\
Q_y &(0,t-t,t-t)\\
P_1 &(1-1,s-s,s-s)\\
Q_1 &(1-1,t-t,t-t)\\
R   &(t-t,st-st,st-st)\\
S   &(s-s,st-ts,st-st).
\end{array}
\]
Thus the prescribed arrow maps satisfy every defining relation.
Their entries commute with the right action of $B$, and the underlying
right $B$-module has rank $12+3+13=28$.
\end{proof}

For $(\sigma,\tau)\in k^2$ write
\[
 M_{\sigma,\tau}=L\otimes_B B/(s-\sigma,t-\tau).
\]
This module has one-dimensional source and sink spaces and a
three-dimensional central space. The two paths $b_Xa_{E_x}$ and
$b_Ya_{E_y}$ belong to the basis counted in \eqref{eq:dimension}; their
actions on $L$ are zero.

\section{A projective resolution}\label{sec:resolution}

Write $\mathcal Q_0$ for the vertex set of $\mathcal Q$.
For a vertex $v$, let $e_v$ denote its idempotent in $A$ and set
$P_v=Ae_v$. For a left $A$-module $N$, write $N_v=e_vN$. Define
\begin{align*}
 \mathsf P_0(N)&=\bigoplus_{v\in\mathcal Q_0}P_v\otimes_kN_v,\\
 \mathsf P_1(N)&=\bigoplus_{\alpha:u\to v}P_v\otimes_kN_u,\\
 \mathsf P_2(N)&=\bigoplus_{(p,\ell)\in\ZZ}P_\ell\otimes_kN_p.
\end{align*}
Each term is a projective $A$-module: a $k$-basis of each $N_v$
expresses it as a direct sum of modules $Ae_u$.
Define the augmentation by
$\varepsilon(q\otimes x)=qx$. On the summand of $\mathsf P_1(N)$
indexed by $\alpha:u\to v$, put
\begin{equation}\label{eq:d1}
 d_1(q\otimes x)=(q\alpha\otimes x)_u-(q\otimes\alpha x)_v.
\end{equation}
On the summand of $\mathsf P_2(N)$ indexed by $(p,\ell)$, put
\begin{equation}\label{eq:d2}
 d_2(q\otimes x)=(qb_\ell\otimes x)_{a_p}
                         +(q\otimes a_px)_{b_\ell}.
\end{equation}
Subscripts specify the summands containing the indicated terms.

\begin{proposition}\label{prop:resolution}
For every left $A$-module $N$, the sequence
\begin{equation}\label{eq:resolution}
0\longrightarrow\mathsf P_2(N)\xrightarrow{d_2}
\mathsf P_1(N)\xrightarrow{d_1}\mathsf P_0(N)
\xrightarrow{\varepsilon}N\longrightarrow0
\end{equation}
is exact. In particular, $\gldim A\leq2$.
\end{proposition}

\begin{proof}
The maps are $A$-linear. The identity $\varepsilon d_1=0$ follows
from \eqref{eq:d1}. Applying $d_1$ to \eqref{eq:d2}, the two terms
in the central summand cancel, and the remaining terms are
$qb_\ell a_p\otimes x$ and $-q\otimes b_\ell a_px$; both vanish.

We check exactness after multiplication by each vertex idempotent.
At a source $p$, the positive-degree terms are zero and the
augmentation is the identity of $N_p$. At $c$, the sequence is
\[
0\longrightarrow\bigoplus_{p\in\PP}N_p
\longrightarrow N_c\oplus\bigoplus_{p\in\PP}N_p
\longrightarrow N_c\longrightarrow0,
\]
with maps
\[
 (z_p)_p\longmapsto\left(-\sum_pa_pz_p,(z_p)_p\right),
 \qquad (y,(z_p)_p)\longmapsto y+\sum_pa_pz_p.
\]
These maps give an exact sequence.

Fix a sink $\ell$, and put
\[
 \ZZ_\ell=\{p:(p,\ell)\in\ZZ\},\qquad
 F_\ell=\PP\setminus\ZZ_\ell.
\]
At this vertex the three projective terms have the coordinate forms
\begin{align*}
 e_\ell\mathsf P_2(N)&=\bigoplus_{p\in\ZZ_\ell}N_p,\\
 e_\ell\mathsf P_1(N)&=N_c\oplus\bigoplus_{p\in\PP}N_p,\\
 e_\ell\mathsf P_0(N)&=N_\ell\oplus N_c\oplus
                             \bigoplus_{p\in F_\ell}N_p.
\end{align*}
The last two maps are
\begin{align}
d_1(y,(z_p)_p)
 &=\left(-b_\ell y,\ y-\sum_pa_pz_p,\ (z_p)_{p\in F_\ell}\right),
 \label{eq:sink-d1}\\
\varepsilon(w,y,(z_p)_{F_\ell})
 &=w+b_\ell y+\sum_{p\in F_\ell}b_\ell a_pz_p.
 \label{eq:sink-eps}
\end{align}
The map $d_2$ inserts the coordinates $z_p$ indexed by $\ZZ_\ell$
into the source coordinates of $e_\ell\mathsf P_1(N)$ and has central
coordinate $\sum_{p\in\ZZ_\ell}a_pz_p$. It is injective.
If \eqref{eq:sink-d1} is zero, then $z_p=0$ for $p\in F_\ell$ and
$y=\sum_{p\in\ZZ_\ell}a_pz_p$. Its first coordinate vanishes by the
relations. Thus $\ker d_1=\im d_2$.

Finally let $(w,y,(z_p)_{F_\ell})$ lie in the kernel of
\eqref{eq:sink-eps}. Extend $(z_p)_{F_\ell}$ by zero on
$\ZZ_\ell$ and take $y'=y+\sum_{p\in F_\ell}a_pz_p$.
Equation~\eqref{eq:sink-d1} sends $(y',(z_p)_p)$ to
$(w,y,(z_p)_{F_\ell})$, because the first coordinate is
$-b_\ell y'=w$. The augmentation is surjective from its $N_\ell$
summand. This proves exactness at every vertex and hence
\eqref{eq:resolution}.
\end{proof}

Fix a fiber $M=M_{\sigma,\tau}$. Applying $\Hom_A(-,M)$ to
\eqref{eq:resolution} gives, in degrees one and two,
\[
 C^1=\bigoplus_{p\in\PP}k^3\ \oplus\!
                    \bigoplus_{\ell\in\LL}(k^3)^*,
 \qquad C^2=\bigoplus_{(p,\ell)\in\ZZ}k.
\]
Write a degree-one cochain as columns $x_p$ and rows $y_\ell$.
The differential obtained from \eqref{eq:d2} is
\begin{equation}\label{eq:boundary}
 (d^1(x,y))_{p\ell}=
             \vv_\ell(\sigma,\tau)x_p+y_\ell\uu_p(\sigma,\tau).
\end{equation}
Consequently
\begin{equation}\label{eq:ext-quotient}
 \Ext_A^2(M,M)=k^{39}/\im d^1.
\end{equation}
The vectors $x_p$ and $y_\ell$ are arbitrary, so
\eqref{eq:boundary} gives the full degree-two coboundary space of this
projective resolution.

\section{A nonzero product of coordinate extensions}\label{sec:product}

Assign a polynomial $w_{p\ell}\in\mathbb Z[s,t]$ to each pair in
$\ZZ$ by Table~\ref{tab:weights}. A table entry $\ell:w$ means
$w_{p\ell}=w$. Set $w_{p\ell}=0$ for $(p,\ell)\notin\ZZ$.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
$p$ & $\ell:w_{p\ell}$\\
\midrule
$E_x$ & $I:st(s-t),\quad H:st(s-t),\quad H_s:st^2,\quad H_t:-s^2t$\\
$E_y$ & $I:st(t-s),\quad V_s:-t,\quad V_t:s,\quad V_{st}:t-s$\\
$O$ & $X:t-s,\quad Y:s-t,\quad M_s:t-1,\quad M_t:1-s$\\
$D$ & $I:st(t-s),\quad T_s:-st,\quad T_t:st$\\
$P$ & $X:-t,\quad T_s:t,\quad V_s:-t$\\
$Q$ & $X:s,\quad T_t:-s,\quad V_t:s$\\
$P_y$ & $Y:t,\quad T_s:-t,\quad H_s:t$\\
$Q_y$ & $Y:-s,\quad T_t:s,\quad H_t:-s$\\
$P_1$ & $H:-st,\quad V_s:t,\quad M_s:-t$\\
$Q_1$ & $H:st,\quad V_t:-s,\quad M_t:s$\\
$R$ & $H_t:s,\quad M_s:1,\quad V_{st}:-1$\\
$S$ & $H_s:-t,\quad M_t:-1,\quad V_{st}:1$\\
\bottomrule
\end{tabular}
\caption{The polynomial weights.}\label{tab:weights}
\end{table}

\begin{lemma}\label{lem:balance}
The weights satisfy the identities
\begin{equation}\label{eq:balances}
 \sum_{\ell:(p,\ell)\in\ZZ}w_{p\ell}\vv_\ell=0
 \quad(p\in\PP),\qquad
 \sum_{p:(p,\ell)\in\ZZ}w_{p\ell}\uu_p=0
 \quad(\ell\in\LL)
\end{equation}
over $\mathbb Z[s,t]$.
\end{lemma}

\begin{proof}
For the twelve source vertices, the sums in \eqref{eq:balances} are
the following row vectors:
\begin{align*}
E_x:\ &st\bigl((s-t)(\vv_I+\vv_H)+t\vv_{H_s}-s\vv_{H_t}\bigr)=0,\\
E_y:\ &st(t-s)\vv_I-t\vv_{V_s}+s\vv_{V_t}+(t-s)\vv_{V_{st}}=0,\\
O:\ &(t-s)\vv_X+(s-t)\vv_Y+(t-1)\vv_{M_s}+(1-s)\vv_{M_t}=0,\\
D:\ &st\bigl((t-s)\vv_I-\vv_{T_s}+\vv_{T_t}\bigr)=0,\\
P:\ &t(-\vv_X+\vv_{T_s}-\vv_{V_s})=0,\\
Q:\ &s(\vv_X-\vv_{T_t}+\vv_{V_t})=0,\\
P_y:\ &t(\vv_Y-\vv_{T_s}+\vv_{H_s})=0,\\
Q_y:\ &s(-\vv_Y+\vv_{T_t}-\vv_{H_t})=0,\\
P_1:\ &t(-s\vv_H+\vv_{V_s}-\vv_{M_s})=0,\\
Q_1:\ &s(t\vv_H-\vv_{V_t}+\vv_{M_t})=0,\\
R:\ &s\vv_{H_t}+\vv_{M_s}-\vv_{V_{st}}=0,\\
S:\ &-t\vv_{H_s}-\vv_{M_t}+\vv_{V_{st}}=0.
\end{align*}
For example, the vector in parentheses in the $E_x$ row is
\[
 (s-t)(0,1,0)+t(0,1,-s)-s(0,1,-t)=(0,0,0),
\]
since $\vv_I+\vv_H=(0,1,0)$.
For the thirteen sink vertices, the sums are the following columns:
\begin{align*}
I:\ &st(t-s)(-\uu_{E_x}+\uu_{E_y}+\uu_D)=0,\\
H:\ &st\bigl((s-t)\uu_{E_x}-\uu_{P_1}+\uu_{Q_1}\bigr)=0,\\
H_s:\ &t(st\uu_{E_x}+\uu_{P_y}-\uu_S)=0,\\
H_t:\ &s(-st\uu_{E_x}-\uu_{Q_y}+\uu_R)=0,\\
V_s:\ &t(-\uu_{E_y}-\uu_P+\uu_{P_1})=0,\\
V_t:\ &s(\uu_{E_y}+\uu_Q-\uu_{Q_1})=0,\\
V_{st}:\ &(t-s)\uu_{E_y}-\uu_R+\uu_S=0,\\
X:\ &(t-s)\uu_O-t\uu_P+s\uu_Q=0,\\
Y:\ &(s-t)\uu_O+t\uu_{P_y}-s\uu_{Q_y}=0,\\
M_s:\ &(t-1)\uu_O-t\uu_{P_1}+\uu_R=0,\\
M_t:\ &(1-s)\uu_O+s\uu_{Q_1}-\uu_S=0,\\
T_s:\ &t(-s\uu_D+\uu_P-\uu_{P_y})=0,\\
T_t:\ &s(t\uu_D-\uu_Q+\uu_{Q_y})=0.
\end{align*}
Each displayed equality follows by substituting the three coordinates
from Table~\ref{tab:vectors}. For instance, the $M_s$ row becomes
\[
 (t-1)(0,0,1)^{\mathsf T}
 -t(s,1,1)^{\mathsf T}+(st,t,1)^{\mathsf T}=0.
\]
The displays include every source and every sink, and therefore prove
all identities in \eqref{eq:balances}.
\end{proof}

At a point $(\sigma,\tau)$, define a linear functional on $C^2$ by
\begin{equation}\label{eq:functional}
 \Phi_{\sigma,\tau}(z)=
       \sum_{(p,\ell)\in\ZZ}w_{p\ell}(\sigma,\tau)z_{p\ell}.
\end{equation}
By \eqref{eq:boundary} and Lemma~\ref{lem:balance},
\begin{align*}
\Phi_{\sigma,\tau}(d^1(x,y))
 &=\sum_p\left(\sum_\ell w_{p\ell}\vv_\ell\right)x_p
   +\sum_\ell y_\ell\left(\sum_p w_{p\ell}\uu_p\right)=0,
\end{align*}
where all polynomial coefficients are evaluated at $(\sigma,\tau)$.
Thus $\Phi_{\sigma,\tau}$ induces a functional on
$\Ext_A^2(M_{\sigma,\tau},M_{\sigma,\tau})$.

\subsection{The two extensions and their product}

Fix $(\sigma,\tau)$ and put $M=M_{\sigma,\tau}$ and
$k_{\sigma,\tau}=B/(s-\sigma,t-\tau)$. Consider the short exact
sequences of $B$-modules
\begin{align}
0\longrightarrow k_{\sigma,\tau}
 &\xrightarrow{\ 1\mapsto s-\sigma\ }
 B/((s-\sigma)^2,t-\tau)
 \longrightarrow k_{\sigma,\tau}\longrightarrow0,
 \label{eq:s-extension}\\
0\longrightarrow k_{\sigma,\tau}
 &\xrightarrow{\ 1\mapsto t-\tau\ }
 B/(s-\sigma,(t-\tau)^2)
 \longrightarrow k_{\sigma,\tau}\longrightarrow0.
 \label{eq:t-extension}
\end{align}
Tensoring with the free right $B$-module $L$ gives self-extensions
$\xi_s$ and $\xi_t$ of $M$, with middle modules $E_s$ and $E_t$.
The product $\xi_s\xi_t$ is the class obtained by placing the
$s$-extension on the left and splicing with the $t$-extension.

For an arrow $\alpha$, let $L(\alpha)$ be its polynomial action matrix
and put $M(\alpha)=L(\alpha)(\sigma,\tau)$. Define
\[
 \theta_s(\alpha)=
       (\partial_sL(\alpha))(\sigma,\tau),\qquad
 \theta_t(\alpha)=
       (\partial_tL(\alpha))(\sigma,\tau).
\]
Using the basis $(s-\sigma,1)$ of the middle ring in
\eqref{eq:s-extension}, the arrow maps of $E_s$ are
\begin{equation}\label{eq:extension-matrix}
 E_s(\alpha)=
 \begin{pmatrix}M(\alpha)&\theta_s(\alpha)\\0&M(\alpha)\end{pmatrix}.
\end{equation}
The first copy of $M$ is the submodule. The analogous formula with
$\theta_t$ gives $E_t$. Differentiating each relation shows that
$\theta_s$ and $\theta_t$ are cocycles for \eqref{eq:boundary}.

We compute the class of the product using
Proposition~\ref{prop:resolution}. Lift the augmentation
$\mathsf P_0(M)\to M$ to $E_t$ by sending a vertex generator $x$ to
$(0,x)$. Its composite with $d_1$ sends an arrow generator $x$ to
$(\theta_t(\alpha)x,0)$, so the cocycle representing $\xi_t$ is
$\theta_t$. Lift this cocycle to an $A$-linear map
$\widetilde\theta_t:\mathsf P_1(M)\to E_s$ by sending each arrow
generator $x$ to $(0,\theta_t(\alpha)x)$. On a generator indexed by
$(p,\ell)$ in $\mathsf P_2(M)$, the composite with $d_2$ is
\begin{align*}
 &E_s(b_\ell)(0,\partial_t\uu_p\,x)
                    +(0,\partial_t\vv_\ell\,\uu_px)\\
 &\hspace{12mm}=
 \left(\partial_s\vv_\ell\,\partial_t\uu_p\,x,
       (\vv_\ell\partial_t\uu_p+
                          \partial_t\vv_\ell\,\uu_p)x\right)\\
 &\hspace{12mm}=
                (\partial_s\vv_\ell\,\partial_t\uu_p\,x,0).
\end{align*}
Here all matrices and derivatives are evaluated at $(\sigma,\tau)$.
The second coordinate is zero because it is the derivative of a
defining relation. This is the connecting homomorphism for
$0\to M\to E_s\to M\to0$. Consequently $\xi_s\xi_t$ is represented
in \eqref{eq:ext-quotient} by
\begin{equation}\label{eq:cup}
 c_{p\ell}=(\partial_s\vv_\ell\,\partial_t\uu_p)(\sigma,\tau).
\end{equation}

\begin{proposition}\label{prop:nonzero}
For every field $k$ and every $(\sigma,\tau)\in k^2$, the class
$\xi_s\xi_t$ is nonzero in
$\Ext_A^2(M_{\sigma,\tau},M_{\sigma,\tau})$.
\end{proposition}

\begin{proof}
Every $\partial_t\uu_p$ has third coordinate zero. Among the rows
$\partial_s\vv_\ell$, the only one with a nonzero first or second
coordinate is
\[
                     \partial_s\vv_{M_s}=(0,-1,0).
\]
The sources paired with $M_s$ in $\ZZ$ are $O,P_1,R$.
The first two columns have zero $t$-derivative, whereas
\[
                     \partial_t\uu_R=(s,1,0)^{\mathsf T}.
\]
Therefore \eqref{eq:cup} has a single nonzero coordinate:
\[
                  c_{R,M_s}=-1.
\]
Since $w_{R,M_s}=1$, equation~\eqref{eq:functional} gives
\begin{equation}\label{eq:minus-one}
                       \Phi_{\sigma,\tau}(c)=-1.
\end{equation}
The functional vanishes on every coboundary, so the class is nonzero.
The polynomial identities and the value $-1$ hold over every field.
\end{proof}

\begin{corollary}\label{cor:gldim}
The algebra $A$ has global dimension two over every field.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:resolution} gives the upper bound two, and
Proposition~\ref{prop:nonzero}, for example at $(0,0)$, gives a
nonzero degree-two extension and hence the lower bound two.
\end{proof}

\section{From two extensions to representation dimension}\label{sec:lower}

We prove the free two-variable case of the lattice lower-bound method
of \cite{Oppermann,OppermannOnePoint}. For a $k$-algebra or $k$-module
$X$ and a field extension $K/k$, write $X_K=X\otimes_kK$.

\begin{lemma}\label{lem:hom-base-change}
Let $\Lambda$ be a finite-dimensional $k$-algebra, $B=k[s,t]$, and
$L$ a $\Lambda$--$B$-bimodule which is free of finite rank over $B$.
For every finite-dimensional $\Lambda$-module $G$, there is a nonzero
$f\in B$ such that, with $B_f=B[f^{-1}]$ and $L_f=L\otimes_BB_f$,
the module $H=\Hom_\Lambda(G,L_f)$ is finite free over $B_f$ and
the natural map
\begin{equation}\label{eq:hom-base-change}
 H\otimes_{B_f}T\longrightarrow
 \Hom_\Lambda(G,L_f\otimes_{B_f}T)
\end{equation}
is an isomorphism for every $B_f$-module $T$. These isomorphisms are
natural in $T$ and commute with precomposition by $\End_\Lambda(G)$.
\end{lemma}

\begin{proof}
Choose $k$-bases of $\Lambda$ and $G$ and a $B$-basis of $L$.
Write $L(a)$ and $G(a)$ for the action matrices of $a\in\Lambda$.
A $k$-linear map from $G$ to $L$ is a vector in a finite free
$B$-module. The equations
\[
                 L(a)h=hG(a)\qquad(a\text{ in the chosen basis of }\Lambda)
\]
are finitely many homogeneous linear equations over $B$. Let $\mathcal D$ be
their matrix and let $r$ be its rank over $k(s,t)$. If $r=0$, the
matrix is zero and take $f=1$. Otherwise, after permuting rows and
columns, write
\[
 \mathcal D=\begin{pmatrix}T_0&U_0\\V_0&W_0\end{pmatrix},
 \qquad f=\det T_0\ne0,
\]
where $T_0$ is $r$ by $r$. Over $B_f$, elementary invertible block
operations transform $\mathcal D$ into
\[
 \begin{pmatrix}I_r&0\\0&W_0-V_0T_0^{-1}U_0\end{pmatrix}.
\]
The lower block is zero over $k(s,t)$ by the definition of $r$.
Since $B_f$ embeds in this field, it is already zero over $B_f$.
The kernel is therefore a free direct summand, and the same normal
form computes the kernel after tensoring with any $T$. This proves
\eqref{eq:hom-base-change}. The map is the canonical one obtained by
tensoring homomorphisms, so its naturality and compatibility with
precomposition follow from its definition.
\end{proof}

\begin{lemma}\label{lem:separable}
Let $K/k$ be a finite separable field extension and $\Gamma$ a
finite-dimensional $k$-algebra of finite global dimension. Then
\[
                  \gldim(\Gamma\otimes_kK)\leq\gldim\Gamma.
\]
\end{lemma}

\begin{proof}
There is an element $\sum_i x_i\otimes y_i\in K\otimes_kK$ such that
\begin{equation}\label{eq:separability-element}
 \sum_i x_iy_i=1,\qquad
 \sum_i ax_i\otimes y_i=\sum_i x_i\otimes y_i a\quad(a\in K).
\end{equation}
For completeness, choose a primitive element $\vartheta$ for $K/k$
with separable minimal polynomial $q(T)$. Under
$K\otimes_kK\simeq K[T]/(q(T))$, where $T$ represents
$1\otimes\vartheta$, write $q(T)=(T-\vartheta)g(T)$.
The class of $g(T)/q'(\vartheta)$ maps to one under multiplication
$K\otimes_kK\to K$ and is killed by $T-\vartheta$.
Every element of $K$ is a polynomial in $\vartheta$, so this class
satisfies \eqref{eq:separability-element}.

Let $N$ be a $\Gamma_K$-module. The multiplication
map $K\otimes_kN\to N$ has the section
\[
                 n\longmapsto\sum_i x_i\otimes y_i n.
\]
It is $\Gamma$-linear, and \eqref{eq:separability-element} makes it
$K$-linear. Hence $N$ is a direct summand of $K\otimes_kN$ as a
$\Gamma_K$-module. Regard $N$ as a $\Gamma$-module and take a
projective resolution of length at most $\gldim\Gamma$.
Tensoring it over $k$ with $K$ gives a projective $\Gamma_K$-resolution
of $K\otimes_kN$ of the same length. The bound passes to its direct
summand $N$, proving the assertion.
\end{proof}

\begin{proposition}\label{prop:lattice-bound}
Let $\Lambda$ be a finite-dimensional $k$-algebra and let $L$ be a
$\Lambda$--$k[s,t]$-bimodule, free of finite rank over $k[s,t]$.
Suppose that for every finite separable extension $K/k$ and every
$(\sigma,\tau)\in K^2$, the images under
$L_K\otimes_{K[s,t]}-$ of the two coordinate extensions
\eqref{eq:s-extension} and \eqref{eq:t-extension} have nonzero Yoneda
product. Then $\repdim\Lambda\geq4$.
\end{proposition}

\begin{proof}
Let $G$ be an arbitrary finite-dimensional generator-cogenerator for
$\Lambda$. Some finite direct sum $G^{\oplus n}$ has $\Lambda$ as a
direct summand. Replacing $G$ by $G^{\oplus n}$ replaces its
endomorphism algebra by a matrix algebra, which is Morita equivalent
to the original one and has the same global dimension. We may
therefore write $G=\Lambda\oplus G'$.

Set $\Gamma=\End_\Lambda(G)^{\op}$. The space
$\Hom_\Lambda(G,X)$ is a left $\Gamma$-module by
\[
                         u^{\op}\cdot h=h\circ u.
\]
Let $e\in\Gamma$ be the idempotent corresponding to the $\Lambda$
summand. Right multiplication on the left regular module gives
\begin{equation}\label{eq:evaluation}
 e\Gamma e\simeq\End_\Lambda(\Lambda)^{\op}\simeq\Lambda,
 \qquad e\Hom_\Lambda(G,X)\simeq X.
\end{equation}
The latter isomorphism sends a homomorphism restricted to $\Lambda$
to its value at $1$. It respects the left $\Lambda$-action, since
$h(a)=ah(1)$. The functor $Z\mapsto eZ$ is exact: it selects the
image of an idempotent on each module in an exact sequence.

Apply Lemma~\ref{lem:hom-base-change} to $G$, retaining its notation
$B_f,L_f,H$, and fix the resulting nonzero polynomial $f$.
First assume that there is
$(\sigma,\tau)\in k^2$ with $f(\sigma,\tau)\ne0$.
Both middle terms of the coordinate extensions at this point are
$B_f$-modules: the image of $f$ in each of their local Artin rings
has a nonzero residue and is therefore a unit. The endpoints are
$B_f$-modules as well. The functor
\[
 T\longmapsto\Hom_\Lambda(G,L_f\otimes_{B_f}T)
              \simeq H\otimes_{B_f}T
\]
is exact because $H$ is free. It consequently sends the two
coordinate extensions and their splice to exact sequences of
$\Gamma$-modules. With
\[
 M=L\otimes_B k_{\sigma,\tau},\qquad
 Y=\Hom_\Lambda(G,M),
\]
the spliced sequence defines a class in $\Ext^2_\Gamma(Y,Y)$.
Applying the exact functor $e(-)$ and using \eqref{eq:evaluation}
recovers the prescribed nonzero product in $\Ext^2_\Lambda(M,M)$.
Exact functors preserve Yoneda equivalence and the zero extension
class. Thus
\begin{equation}\label{eq:gamma-ext2}
                           \Ext^2_\Gamma(Y,Y)\ne0.
\end{equation}

Choose an injective copresentation
\[
                   0\longrightarrow M\longrightarrow I^0
                                      \longrightarrow I^1
\]
in finite-dimensional $\Lambda$-modules. Such a copresentation is
obtained by embedding $M$ into an injective module and then embedding
the cokernel into another injective module. Since $G$ is a
cogenerator, $I^0,I^1\in\add G$. Hence
$P^j=\Hom_\Lambda(G,I^j)$ is a projective $\Gamma$-module. Left
exactness of Hom gives
\begin{equation}\label{eq:coresolution}
             0\longrightarrow Y\longrightarrow P^0
                \longrightarrow P^1\longrightarrow C\longrightarrow0,
\end{equation}
where $C$ is the cokernel. Set $W=\im(P^0\to P^1)$.
The long exact Ext sequences for
$0\to Y\to P^0\to W\to0$ and
$0\to W\to P^1\to C\to0$ yield
\begin{equation}\label{eq:shift}
 \Ext^2_\Gamma(Y,Y)\simeq\Ext^3_\Gamma(W,Y)
                         \simeq\Ext^4_\Gamma(C,Y).
\end{equation}
Equations~\eqref{eq:gamma-ext2} and \eqref{eq:shift} imply
$\gldim\Gamma\geq4$.

If $k$ is infinite, a nonzero polynomial in $k[s,t]$ has a nonzero
value at some point of $k^2$. Indeed, choose a value of one variable
at which a nonzero coefficient polynomial remains nonzero, and
then use the one-variable root bound for the other variable. The
preceding argument therefore applies to every $G$.

Suppose now that $k$ is finite. Choose a finite extension $K/k$
whose cardinality exceeds both $\deg_s f$ and $\deg_t f$.
Successive applications of the one-variable root bound give a pair
$(\sigma,\tau)\in K^2$ with $f(\sigma,\tau)\ne0$. This extension
is separable. Scalar extension preserves the split matrix normal
form in Lemma~\ref{lem:hom-base-change}. It also gives
\[
 \End_{\Lambda_K}(G_K)^{\op}\simeq\Gamma\otimes_kK.
\]
To see the latter identity, express the endomorphisms as the kernel
of the finite system of linear equations commuting with a basis of
$\Lambda$; tensoring with the field $K$ preserves this kernel.
Write $D_K=\Hom_K(-,K)$. Moreover $G_K$ is a generator-cogenerator, since
$\Lambda_K$ and
$D_K\Lambda_K\simeq(D\Lambda)\otimes_kK$ lie in $\add G_K$.
The hypothesis on $L_K$ and the chosen point now give
$\gldim(\Gamma\otimes_kK)\geq4$ by the same extension and
dimension-shifting argument. If $\gldim\Gamma\leq3$,
Lemma~\ref{lem:separable} gives the opposite inequality
$\gldim(\Gamma\otimes_kK)\leq3$, a contradiction.
Thus $\gldim\Gamma\geq4$ also in this case.

As $G$ was arbitrary, formula~\eqref{eq:repdim-definition} proves
$\repdim\Lambda\geq4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Definition~\ref{def:algebra} and \eqref{eq:dimension} give the
monomial presentation, the dimension and the radical bound.
Corollary~\ref{cor:gldim} gives $\gldim A=2$.
The family of Lemma~\ref{lem:family} is free of rank 28 over
$k[s,t]$. Its defining matrices and the identities in
Lemma~\ref{lem:balance} have integer coefficients. After every
finite separable extension $K/k$, the computation in
Proposition~\ref{prop:nonzero} still gives the value $-1$ at every
point of $K^2$. All hypotheses of
Proposition~\ref{prop:lattice-bound} hold, so $\repdim A\geq4$.
\end{proof}

% END ORIGINAL BODY RD5_monomial_counterexample
\clearpage
\endgroup

\clearpage
\part{Koszul duality (2008)}
\begingroup
\LocalContents{rdsix}
% BEGIN ORIGINAL BODY Koszul_dual_algebras_RD6
\section{Introduction}

Auslander introduced representation dimension in 1971 to measure the
homological complexity of the module category of an Artin algebra
\cite{Auslander}. For a finite-dimensional algebra $\Lambda$ over a field $k$,
write $D=\Hom_k(-,k)$, and let $\add M$ consist of the direct summands of finite
direct sums of a finite-dimensional left $\Lambda$-module $M$. The module $M$
is a generator if $\Lambda\in\add M$ and a cogenerator if
$D\Lambda\in\add M$, where $D\Lambda=D(\Lambda_\Lambda)$ is a left module.
It is a generator-cogenerator if both conditions hold. Then
\[
 \repdim\Lambda
 =\inf\{\gldim\End_\Lambda(M):
                  \Lambda\oplus D\Lambda\in\add M\}.
\]
A finite-dimensional algebra has finite representation type if it has
only finitely many isomorphism classes of indecomposable finite-dimensional
modules, and infinite representation type otherwise. A nonsemisimple
algebra has representation dimension two precisely when it has finite
representation type. A hereditary algebra of infinite representation
type has representation dimension three. These classical results, also
recorded in \cite[Lemma 2.3]{Xi}, will be proved in the form needed here.

The invariant is finite for every Artin algebra by Iyama's theorem
\cite{Iyama}. Rouquier subsequently proved that the exterior algebra of an
$n$-dimensional vector space, for $n\geq1$, has representation dimension
$n+1$ \cite{Rouquier}. Thus representation dimension takes arbitrarily large
finite values. Questions about its behavior under constructions relating
module categories form part of the Bielefeld 2008 program on representation
dimension \cite{BielefeldProblems,BielefeldSurvey}.

Koszul duality originates in Priddy's theory of linear resolutions
\cite{Priddy}. In the framework of Beilinson, Ginzburg and Soergel
\cite{BGS}, a positively graded algebra $C=\bigoplus_{r\geq0}C_r$ with
semisimple $C_0$ is Koszul if $C_0$ has a graded projective resolution whose
term in homological degree $r$ is generated in internal degree $r$.
Throughout this paper, its Yoneda algebra is
\[
 E(C)=\bigoplus_{r\geq0}\Ext_C^r(C_0,C_0),
\]
with Ext computed in ordinary left modules and multiplication given by
Yoneda composition. Its grading is the cohomological grading. This
convention fixes the direction of the arrows in the explicit duality below.

The last item under ``General problems'' in the Bielefeld list, dated
February 2, 2008, asks whether two finite-dimensional Koszul dual Artin
algebras have the same normalized representation dimension
\cite{BielefeldProblems}. For a nonsemisimple algebra, the normalization used
there is $\repdim\Lambda-2$ \cite{BielefeldSurvey}. The following family gives
the values one and zero.

Let $m\geq3$, and let $Q_m$ have vertices $1,\ldots,m$ and arrows
\begin{equation}\label{eq:quiver}
 a_i:i\longrightarrow i+1\quad(1\leq i<m),
 \qquad b:1\longrightarrow m.
\end{equation}
Let $J_m$ be the ideal of $kQ_m$ generated by all arrows, and set
\[
 A_m=kQ_m,\qquad B_m=kQ_m/J_m^2.
\]
Write $e_i$ for the trivial path at $i$, and also for its image in a
quotient path algebra. Both algebras are graded by path length, with
$(A_m)_0=(B_m)_0=\bigoplus_{i=1}^m ke_i\cong k^m$.

\begin{theorem}\label{thm:main}
For every field $k$ and every integer $m\geq3$, the algebras $A_m$ and $B_m$
are finite-dimensional Koszul algebras, and there are graded algebra
isomorphisms
\[
 E(A_m)\cong B_m,\qquad E(B_m)\cong A_m.
\]
Moreover,
\[
 \repdim A_m=3,\qquad \repdim B_m=2,
 \qquad
 \dim_k A_m=\frac{m(m+1)}2+1,\qquad \dim_k B_m=2m.
\]
There are exactly $2m+3$ isomorphism classes of indecomposable
finite-dimensional $B_m$-modules.
\end{theorem}

Over an algebraically closed field, Vossieck classified algebras with
discrete derived categories \cite{Vossieck};
Bobi\'nski, Gei\ss{} and Skowro\'nski gave standard forms and classified their
derived equivalence classes \cite{BGSdiscrete}. Their standard family
$A(r,n,s)$ includes $B_m$, with parameters
$(r,n,s)=(m-2,m-1,1)$ and a relabeling of vertices.
Aquino, Marcos and Trepode studied when a Koszul algebra and its Yoneda
algebra are derived equivalent \cite{AMT}. Their 2012 preprint,
Proposition 4.6(2), applies to $A_m$. This path algebra is gentle: each
vertex has at most two incoming and two outgoing arrows, each arrow has
at most one predecessor and one successor, and the relation set is empty.
Its underlying unoriented cycle has $m-1$ arrows in one direction and
one in the other. The empty relation set satisfies the clock condition,
which equates the numbers of quadratic zero relations in the two directions. That
proposition implies that $E(A_m)$ is derived-discrete over an algebraically
closed field.

Derived-discreteness means that each prescribed sequence
of dimensions of cohomology groups occurs for only finitely many
isomorphism classes of indecomposable objects of the bounded derived
category. Applying this to modules concentrated in degree zero gives
finitely many indecomposable modules of every fixed total dimension, up
to isomorphism. Over an algebraically closed field,
the second Brauer--Thrall theorem then gives finite representation type;
see also \cite[Remark 2.4]{BPP}. Consequently the representation-dimension
comparison in Theorem~\ref{thm:main}, over algebraically closed fields, is
already a consequence of these earlier results and Auslander's
characterization. The proof here is elementary over every field: it
computes both Yoneda products, classifies the modules on the finite-type
side, and derives the required representation-dimension bounds directly.

All modules below are finite-dimensional left modules, except for the
explicitly indicated right endomorphism-ring modules. A product $\beta\alpha$
of arrows means first $\alpha$, then $\beta$; thus an arrow $\alpha:i\to j$
belongs to $e_j(kQ)e_i$.

\section{Representation dimension and representation type}

Write $\pd_\Lambda X$ for the projective dimension of a module $X$.
For finite-dimensional algebras, global dimension can be computed
using finite-dimensional modules. Indeed, a uniform projective-dimension
bound for finite modules bounds the simple modules. Taking direct sums
gives the same bound for arbitrary semisimple modules, and the finite radical
filtration gives it for arbitrary modules. Left and right global dimensions
agree: the duality $D$ identifies
$\Ext^r_\Lambda(X,Y)$ with
$\Ext^r_{\Lambda^{\op}}(DY,DX)$ for finite modules, and vanishing of these
groups characterizes the bound. We use right modules when computing the
global dimension of an endomorphism ring.

\begin{lemma}\label{lem:injectives}
The module $D\Lambda$ is injective, every finite left $\Lambda$-module embeds
in a finite direct sum of copies of $D\Lambda$, and the finite injective
modules are precisely the objects of $\add D\Lambda$.
\end{lemma}

\begin{proof}
The left action on $D\Lambda$ is $(a\varphi)(b)=\varphi(ba)$.
There is a natural isomorphism
\[
 \Hom_\Lambda(X,D\Lambda)\longrightarrow DX,
 \qquad f\longmapsto [x\mapsto f(x)(1)].
\]
Its inverse sends $\lambda\in DX$ to the map
$f_\lambda(x)(a)=\lambda(ax)$. This map is $\Lambda$-linear because
$f_\lambda(bx)(a)=\lambda(abx)=(b f_\lambda(x))(a)$.
The exactness of $D$ proves injectivity. Choose a basis
$\lambda_1,\ldots,\lambda_s$ of $DX$ and let $f_i:X\to D\Lambda$ correspond
to it. The map $(f_1,\ldots,f_s)$ is injective: an element in its kernel is
annihilated by every $\lambda_i$. A finite injective module splits off such
an embedding. Conversely, finite sums and direct summands of injectives
are injective.
\end{proof}

\begin{lemma}\label{lem:fully-faithful}
Let $\Lambda\in\add M$, put $\Gamma=\End_\Lambda(M)$, and regard
$F=\Hom_\Lambda(M,-)$ as taking values in right $\Gamma$-modules by
precomposition. Then $F$ is fully faithful. It identifies $\add M$ with the
finite projective right $\Gamma$-modules. In particular, $FX$ is projective
if and only if $X\in\add M$.
\end{lemma}

\begin{proof}
Every finite module is a quotient of a finite sum of copies of $M$, since
$\Lambda\in\add M$. This implies faithfulness: if $Ff=0$ for a map
$f:X\to Y$, compose $f$ with such an epimorphism onto $X$.

For fullness, let $\Phi:FX\to FY$ be $\Gamma$-linear and choose a $k$-basis
$p_1,\ldots,p_r$ of $FX$. The evaluation map
$p=(p_1,\ldots,p_r):M^r\to X$ is surjective, since the images of all maps
$M\to X$ generate $X$. Let $K=\ker p$, choose an epimorphism $M^s\to K$,
and write its composite with $K\hookrightarrow M^r$ as a matrix
$q=(q_{ij})$, with $q_{ij}\in\Gamma$. For every column $j$,
\[
 \sum_i p_iq_{ij}=0,
 \qquad
 \sum_i\Phi(p_i)q_{ij}
 =\Phi\Bigl(\sum_i p_iq_{ij}\Bigr)=0.
\]
Hence the map $h:M^r\to Y$ with components $\Phi(p_i)$ kills $K$ and
descends to $f:X\to Y$. Then $fp_i=\Phi(p_i)$ for every $i$. Since
$k\,1_M\subseteq\Gamma$, the map $\Phi$ is $k$-linear, so $Ff=\Phi$.

As $FM=\Gamma$, the functor sends $\add M$ to finite projectives. Conversely,
a finite projective is the image of an idempotent on $\Gamma^r=F(M^r)$.
Full faithfulness lifts the idempotent to an idempotent of $M^r$, whose
image belongs to $\add M$. Finally, if $FX$ is projective, it is isomorphic
to $FU$ for such a $U$; full faithfulness lifts this isomorphism and its
inverse, giving $X\cong U$.
\end{proof}

\begin{lemma}\label{lem:upper}
Let $M$ be a generator and $r\geq0$. Suppose that every $X$ has an exact
sequence
\[
 0\longrightarrow M_r\longrightarrow\cdots\longrightarrow M_0
 \longrightarrow X\longrightarrow0,
 \qquad M_i\in\add M,
\]
which remains exact after applying $F=\Hom_\Lambda(M,-)$. Then
$\gldim\End_\Lambda(M)\leq r+2$.
\end{lemma}

\begin{proof}
Put $\Gamma=\End_\Lambda(M)$. By Lemma~\ref{lem:fully-faithful}, the displayed sequence gives
$\pd_\Gamma FX\leq r$. For an arbitrary finite right $\Gamma$-module $Y$,
take a projective presentation
$FU_1\to FU_0\to Y\to0$, where $U_0,U_1\in\add M$.
Lift the first map to $u:U_1\to U_0$ and put $K=\ker u$.
Left exactness gives
\[
 0\longrightarrow FK\longrightarrow FU_1\longrightarrow FU_0
 \longrightarrow Y\longrightarrow0.
\]
Splicing a projective resolution of $FK$ of length at most $r$ gives
$\pd_\Gamma Y\leq r+2$.
\end{proof}

\begin{proposition}\label{prop:finite-type}
A nonsemisimple finite-dimensional algebra has representation dimension
two if and only if it has finite representation type. An algebra of
infinite representation type has representation dimension at least three.
\end{proposition}

\begin{proof}
Let $M$ be a generator-cogenerator, put $\Gamma=\End_\Lambda(M)$,
and write $F=\Hom_\Lambda(M,-)$.
For any $X$, Lemma~\ref{lem:injectives} gives an exact injective
copresentation $0\to X\to I^0\to I^1$, with $I^0,I^1\in\add M$:
embed $X$ into $I^0$ and embed $I^0/X$ into $I^1$.
Putting $C=\operatorname{coker}(FI^0\to FI^1)$ gives
\begin{equation}\label{eq:copresentation}
 0\longrightarrow FX\longrightarrow FI^0\longrightarrow FI^1
 \longrightarrow C\longrightarrow0.
\end{equation}
If $\gldim\Gamma\leq2$, dimension shifting along its two projective
terms yields, for every finite right $\Gamma$-module $Z$,
\[
 \Ext^1_\Gamma(FX,Z)\cong\Ext^3_\Gamma(C,Z)=0.
\]
Consequently $FX$ is projective: a finite free epimorphism onto $FX$ splits
by the vanishing of its extension class. Lemma~\ref{lem:fully-faithful}
then gives $X\in\add M$. Krull--Schmidt for finite-length modules shows
that every indecomposable $X$ is isomorphic to an indecomposable summand
of $M$, so there are only finitely many such isomorphism classes.

If $\gldim\Gamma\leq1$, let $L$ be the image of $FI^0\to FI^1$.
Every submodule of a projective right $\Gamma$-module is projective:
for $L\subseteq P$ and $P$ projective,
$\Ext^1_\Gamma(L,Z)\cong\Ext^2_\Gamma(P/L,Z)=0$.
Thus $0\to FX\to FI^0\to L\to0$ splits. Full faithfulness lifts its
retraction to a retraction $I^0\to X$; faithfulness shows that the
composite with $X\hookrightarrow I^0$ is the identity. Hence every finite
$X$ is injective. Every short exact sequence of finite modules now splits,
so a composition series of $\Lambda$ splits and $\Lambda$ is semisimple.
It follows that a nonsemisimple algebra has representation dimension at
least two.

Conversely, suppose that the indecomposable modules have representatives
$X_1,\ldots,X_s$. Finite-dimensional modules decompose into finite direct
sums of indecomposables, so $M=\bigoplus_iX_i$ is a
generator-cogenerator and every module belongs to $\add M$.
Lemma~\ref{lem:upper} with $r=0$ gives $\gldim\End_\Lambda(M)\leq2$.
The lower bound proves equality. The same arguments rule out values zero,
one and two for an algebra of infinite representation type.
\end{proof}

\begin{proposition}\label{prop:hereditary}
If $\Lambda$ is hereditary, then
$\gldim\End_\Lambda(\Lambda\oplus D\Lambda)\leq3$.
If it has infinite representation type, then $\repdim\Lambda=3$.
\end{proposition}

\begin{proof}
Here hereditary means that every module has projective dimension at most
one. A quotient $V$ of an injective module $I$ is injective: from
$0\to U\to I\to V\to0$ one obtains
$\Ext^1_\Lambda(Z,V)\hookrightarrow\Ext^2_\Lambda(Z,U)=0$.
Likewise, a submodule $K$ of a projective $P$ is projective, by
$\Ext^1_\Lambda(K,Z)\cong\Ext^2_\Lambda(P/K,Z)=0$.

For $X$, let $T$ be the sum of the images of all maps $D\Lambda\to X$.
Taking a basis of $\Hom_\Lambda(D\Lambda,X)$ expresses $T$ as a quotient of
a finite sum of copies of $D\Lambda$, so $T$ is injective.
Its inclusion in $X$ splits; write $X=T\oplus Y$. Every map
$D\Lambda\to Y$, composed with this inclusion, has image in $T\cap Y=0$.
Thus $\Hom_\Lambda(D\Lambda,Y)=0$.

Choose a finite projective epimorphism $P\to Y$ and let $K$ be its kernel.
The exact sequence
\[
 0\longrightarrow K\longrightarrow T\oplus P\longrightarrow T\oplus Y=X
 \longrightarrow0
\]
has its first two terms in $\add(\Lambda\oplus D\Lambda)$.
It stays exact under $\Hom_\Lambda(\Lambda\oplus D\Lambda,-)$:
maps from $\Lambda$ lift by projectivity, and maps from $D\Lambda$ land in
$T$ and lift along the identity of $T$. Lemma~\ref{lem:upper} with $r=1$
proves the bound. Proposition~\ref{prop:finite-type} gives the equality
for infinite representation type.
\end{proof}

\section{The two Koszul algebras}

For a graded module $X$, use the shift
$(X\langle r\rangle)_n=X_{n-r}$; thus a generator of degree zero has degree
$r$ in $X\langle r\rangle$. In this section $Q$ is any finite acyclic quiver,
$J$ is its arrow ideal, and $S_i$ denotes the simple left module supported at
the vertex $i$. For both $kQ$ and $kQ/J^2$, the degree-zero module is
the direct sum of these simples. Thus the direct sum of their linear
resolutions is the resolution required for Koszulity.

\begin{proposition}\label{prop:path}
The path algebra $kQ$ is finite-dimensional, hereditary and Koszul, and
$E(kQ)\cong kQ/J^2$ as graded algebras.
\end{proposition}

\begin{proof}
A path in a finite acyclic quiver visits each vertex at most once, so there
are only finitely many paths. For each vertex $i$ there is an exact sequence
of graded projectives
\begin{equation}\label{eq:path-resolution}
 0\longrightarrow
 \bigoplus_{\alpha:i\to j}(kQ)e_j\langle1\rangle
 \xrightarrow{d}(kQ)e_i\longrightarrow S_i\longrightarrow0,
 \qquad d(x\text{ in the }\alpha\text{-summand})=x\alpha.
\end{equation}
The paths of positive length starting at $i$ are uniquely partitioned by
their first arrow. Hence $d$ is injective and has image $Je_i$, which is
the kernel of the last map. This proves exactness and linearity. Every
simple has projective dimension at most one. Induction on a composition
series, using the long exact Ext sequence, gives the same bound for every
finite module; hence $kQ$ is hereditary.

Applying $\Hom_{kQ}(-,S_j)$ to \eqref{eq:path-resolution} gives zero
differentials, because maps to a simple module kill the radical.
Moreover, $\Hom_{kQ}((kQ)e_v,S_j)\cong e_vS_j$, which is $k$ for $v=j$
and zero otherwise. Thus $\Ext^1_{kQ}(S_i,S_j)$ has a basis indexed by
the arrows $i\to j$, and all higher Ext groups vanish. Degree zero has
the orthogonal identity idempotents of the $S_i$. For the class of an
arrow $i\to j$, left multiplication by the $j$-idempotent and right
multiplication by the $i$-idempotent fix it. All products of two
positive-degree classes vanish. These are exactly the multiplication
rules of $kQ/J^2$.
\end{proof}

\begin{proposition}\label{prop:radical-square-zero}
The algebra $B=kQ/J^2$ is Koszul, and $E(B)\cong kQ$ as graded algebras.
\end{proposition}

\begin{proof}
Write $\mathfrak r=J/J^2$ for the radical of $B$. Paths used to index the
following resolution are paths of $Q$. For a vertex $i$, let
\begin{equation}\label{eq:B-resolution}
 P_i^r=\bigoplus_{\substack{p\text{ starts at }i\\ |p|=r}}
                 Be_{t(p)}\langle r\rangle\qquad(r\geq0),
\end{equation}
where $|p|$ is the length and $t(p)$ is the terminal vertex. The trivial
path contributes $P_i^0=Be_i$. Write $x[p]$ for $x$ in the summand indexed
by $p$. If $r\geq1$ and $p=\alpha_r\cdots\alpha_1$, put
$p^-=\alpha_{r-1}\cdots\alpha_1$ and define
\begin{equation}\label{eq:differential}
 d_r(x[p])=x\alpha_r[p^-].
\end{equation}
At $r=1$, $p^-$ is the trivial path at $i$.
The map $d_r$ preserves internal degree. For $r\geq2$, the composite $d_{r-1}d_r$
vanishes because it contains a product of two arrows in $B$.

Each $Be_v$ has basis $e_v$ and the arrows starting at $v$; its radical is
spanned by those arrows. The radical of each summand of $P_i^r$ is killed
by $d_r$. On the top of the $p$-summand, $d_r$ sends its basis vector to
$\alpha_r[p^-]$. For a fixed $p^-$, different extensions $p$ have
different last arrows, so these images form a basis of the radical of
that summand of $P_i^{r-1}$. Therefore
\[
 \ker d_r=\mathfrak r P_i^r,\qquad
 \im d_r=\mathfrak r P_i^{r-1}\quad(r\geq1).
\]
Together with the quotient map $P_i^0\to S_i$, these equalities prove
exactness. At the last nonzero term all terminal vertices are sinks, so
its radical is zero as required. The resolution is minimal and its term
$P_i^r$ is generated in degree $r$. Thus $B$ is Koszul.

After applying $\Hom_B(-,S_j)$, all differentials vanish. It follows that
$\Ext_B^r(S_i,S_j)$ has a basis $\xi_p$ indexed by paths of length $r$
from $i$ to $j$: the corresponding cochain projects the $p$-summand of
$P_i^r$ onto $S_j$ and kills the other summands.

We compute the Yoneda products using comparison maps of projective
resolutions in ordinary modules, forgetting the internal grading.
Write $\varepsilon_j:P_j^0\to S_j$ for the augmentation.
Fix a path $p:i\to j$ of length $r$. For each $s\geq0$, define
\[
 L_{p,s}:P_i^{r+s}\longrightarrow P_j^s
\]
by deleting the initial path $p$: on a summand indexed by $up$ it sends
$x[up]$ to $x[u]$, and it is zero on the other summands. Here $u$ is a
path of length $s$ starting at $j$. Then $\varepsilon_jL_{p,0}$ is the
cochain representing $\xi_p$. For $s\geq1$, deleting the initial $p$
and deleting the last arrow commute, giving
\begin{equation}\label{eq:comparison}
 d_s L_{p,s}=L_{p,s-1}d_{r+s}.
\end{equation}
On a path whose initial segment is not $p$, both sides are zero:
deleting the last arrow leaves at least $r$ arrows and preserves that
initial segment.

For $r\geq1$, put $\Omega^r S_i=\im(d_r:P_i^r\to P_i^{r-1})$.
The cochain $\varepsilon_jL_{p,0}$ vanishes on $\im d_{r+1}$ and thus
factors, via $d_r$, as a map $\overline f_p:\Omega^r S_i\to S_j$.
In the cochain description of Ext, $\xi_p$ is the pushout along
$\overline f_p$ of the exact sequence
\[
 0\longrightarrow\Omega^r S_i\longrightarrow P_i^{r-1}
 \longrightarrow\cdots\longrightarrow P_i^0
 \longrightarrow S_i\longrightarrow0.
\]
At its left end the pushout replaces $P_i^{r-1}$ by
$(S_j\oplus P_i^{r-1})/
 \{(\overline f_p(z),-z):z\in\Omega^r S_i\}$.
The lift $y\mapsto[0,y]$ sends $d_rx$ to
$[0,d_rx]=[\overline f_p(d_rx),0]$, so its associated cochain is
$\overline f_p d_r=\varepsilon_jL_{p,0}$.
The tail
\[
 \cdots\longrightarrow P_i^{r+1}\longrightarrow P_i^r
 \longrightarrow\Omega^r S_i\longrightarrow0
\]
is a projective resolution of this syzygy, with the displayed
differentials. Equation~\eqref{eq:comparison} says that the $L_{p,s}$
lift its map to $S_j$ to the resolution of $S_j$. If
$q:j\to\ell$ has length $s$, pullback of the extension representing
$\xi_q$ along this syzygy map, followed by dimension shifting, is
represented by the cochain
\[
 \varepsilon_\ell L_{q,0}L_{p,s}:P_i^{r+s}\longrightarrow S_\ell.
\]
This is the Yoneda splice $\xi_q\xi_p$: the dimension shift uses the
exact sequence from $\Omega^r S_i$ through $P_i^{r-1},\ldots,P_i^0$
to $S_i$. On every summand, the composite removes first $p$ and then
$q$. It therefore equals $\varepsilon_\ell L_{qp,0}$, and
\[
 \xi_q\xi_p=\xi_{qp}.
\]
For $r=0$ or $s=0$, the corresponding trivial path represents the
identity of its simple module, and the same formula follows directly.
Products with unmatched endpoints vanish by the orthogonal
degree-zero idempotents. The correspondence $p\mapsto\xi_p$ is therefore
a multiplicative bijection of the path basis with a homogeneous basis
of $E(B)$, proving $E(B)\cong kQ$.
\end{proof}

\begin{corollary}\label{cor:duality}
The algebras $A_m$ and $B_m$ of Theorem~\ref{thm:main} are finite-dimensional
Koszul algebras with $E(A_m)\cong B_m$ and $E(B_m)\cong A_m$. Their dimensions
are $m(m+1)/2+1$ and $2m$, respectively.
\end{corollary}

\begin{proof}
The quiver $Q_m$ is acyclic, so the propositions apply.
For every $1\leq i\leq j\leq m$, the long chain has one path from $i$ to
$j$, including the trivial paths for $i=j$. These give $m(m+1)/2$ paths.
The arrow $b$ is one additional path; it has no predecessor or successor,
since $1$ is a source and $m$ is a sink. This gives the dimension of $A_m$.
In $B_m$, only the $m$ trivial paths and the $m$ arrows survive.
\end{proof}

\begin{remark}
If the quadratic dual is defined on the opposite quiver, it is
$B_m^{\op}$ in place of $B_m$. The vertex map $i\mapsto m+1-i$
sends $a_i^{\op}$ to $a_{m-i}$ and $b^{\op}$ to $b$, and gives a graded
isomorphism $B_m^{\op}\cong B_m$. Thus the displayed pair also
represents that convention.
\end{remark}

\section{The representation types}

\begin{proposition}\label{prop:infinite}
The algebra $A_m$ has infinite representation type over every field.
\end{proposition}

\begin{proof}
For each integer $d\geq1$, let $X^{(d)}$ have the vector space
$k[t]/(t^d)$ at every vertex of $Q_m$. Let every $a_i$ act as the identity,
and let $b$ act as multiplication by $t$. This defines a representation
of the path algebra. In an endomorphism of $X^{(d)}$, commutation with
the identity maps $a_i$ forces all vertex maps to be the same linear map
$u$. Commutation with $b$ means that $u$ commutes with multiplication
by $t$, so $u$ is $k[t]$-linear. It is determined by $u(1)$, and every
element of $k[t]/(t^d)$ occurs in this way. Thus
\[
 \End_{A_m}(X^{(d)})\cong k[t]/(t^d).
\]
This ring is local: an element is invertible exactly when its constant
term is nonzero. In that case its inverse is given by a finite geometric
series after factoring out the constant term. Its nonunits form the ideal
$(t)$. A local ring has only the idempotents zero and one, whereas a
nontrivial direct-sum decomposition gives a nontrivial projection
idempotent. Hence $X^{(d)}$ is indecomposable. Their dimensions $md$ are
distinct, so these modules give infinitely many isomorphism classes.
\end{proof}

For a finite quiver $Q$, its separated quiver
$Q^{\mathrm s}$ has vertices $i^+,i^-$ for every vertex $i$ of $Q$, and
one arrow $i^+\to j^-$ for every arrow $i\to j$ of $Q$. A representation
assigns a vector space to each vertex and a linear map to each arrow.

\begin{lemma}\label{lem:separation}
Let $J$ be the arrow ideal of $kQ$, put $C=kQ/J^2$ and
$\mathfrak r=J/J^2$. Isomorphism classes of finite
$C$-modules correspond to isomorphism classes of representations
$(T_i,R_i,f_\alpha)$ of $Q^{\mathrm s}$, with $T_i$ at $i^+$ and $R_i$
at $i^-$, satisfying
\begin{equation}\label{eq:admissible}
 R_j=\sum_{\alpha:i\to j}\im f_\alpha
 \quad\text{at every negative vertex }j^-.
\end{equation}
Call such data admissible. The correspondence preserves and reflects direct sums and
indecomposability. Condition~\eqref{eq:admissible} is equivalent to the
absence of a direct summand which is a simple representation at a
negative vertex.
\end{lemma}

\begin{proof}
For a module $X$, put $X_i=e_iX$,
$R_i=e_i\mathfrak r X$, and $T_i=X_i/R_i$. An arrow $\alpha:i\to j$
annihilates $R_i$, because $\mathfrak r^2=0$, and has image in $R_j$.
It therefore induces $f_\alpha:T_i\to R_j$. The equality
$\mathfrak r X=\sum_\alpha\alpha X$ gives
\eqref{eq:admissible}.

Conversely, for data satisfying \eqref{eq:admissible}, define
\begin{equation}\label{eq:reconstruction}
 X_i=T_i\oplus R_i,
 \qquad X_\alpha(t,r)=(0,f_\alpha(t)).
\end{equation}
Every two-arrow product acts as zero. Condition~\eqref{eq:admissible}
identifies $R_i$ with $e_i\mathfrak r X$, so the top is $T_i$.
Starting from a module, choose a vector-space splitting of each
$X_i\to T_i$. Since arrows kill $R_i$, these splittings identify it with
\eqref{eq:reconstruction}.

A module map preserves the radical and induces maps $u_i:T_i\to T'_i$
and $v_i:R_i\to R'_i$ satisfying
$v_jf_\alpha=f'_\alpha u_i$. Conversely, such maps lift to a module map
by the block-diagonal maps $u_i\oplus v_i$ in the coordinates
\eqref{eq:reconstruction}. An isomorphism of modules induces
isomorphisms on top and radical, and an isomorphism of the separated
data lifts to an isomorphism of modules. This proves the claimed
bijection of isomorphism classes.

The construction commutes with direct sums. If admissible separated
data split, projecting \eqref{eq:admissible} onto each summand shows
that each summand is admissible. Each nonzero summand reconstructs to
a nonzero module. These facts prove both directions of the
indecomposability assertion.

Finally, at a negative vertex $j^-$ choose a complement in $R_j$ to the
sum of the incoming images. Negative vertices are sinks, so this
complement is a direct summand supported only at $j^-$. A nonzero
complement is a sum of copies of the simple at $j^-$. Conversely, a
negative simple summand receives no incoming image and violates
\eqref{eq:admissible}. This proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:intervals}
For the four-vertex quiver
\begin{equation}\label{eq:A4}
 V\xleftarrow{f}U\xrightarrow{g}W\xleftarrow{h}Z,
\end{equation}
every finite representation is a direct sum of interval representations:
one copy of $k$ at each vertex of a nonempty consecutive interval of
the displayed line, zero elsewhere, and identity maps on its internal
arrows. These ten intervals are pairwise nonisomorphic and indecomposable.
The corresponding counts for a single arrow and an isolated vertex are
three and one.
\end{lemma}

\begin{proof}
A complement to $\im f$ in $V$ splits off copies of the simple at $V$.
The subspace $\ker h$ splits off copies of the simple at $Z$, by choosing
a complement in $Z$. We may therefore assume that $f$ is surjective
and $h$ is injective. Set
\[
 K=\ker f,\qquad G=\im g,\qquad S=g(K),\qquad H=\im h.
\]
There is a basis of $W$ adapted simultaneously to $S\subseteq G$ and
to $H$. Here is an explicit construction. Choose complements successively
so that
\begin{align*}
 L&=S\cap H,& G\cap H&=L\oplus E,& S&=L\oplus F_0,\\
 G&=L\oplus E\oplus F_0\oplus G_0,
 &H&=L\oplus E\oplus H_0,\\
 W&=L\oplus E\oplus F_0\oplus G_0\oplus H_0\oplus W_0.
\end{align*}
The indicated sums are direct: $F_0\cap(G\cap H)=0$, since
$F_0\subseteq S$ and $F_0\cap(S\cap H)=0$, and $H_0\cap G=0$, since
$H_0$ complements $G\cap H$ in $H$. Bases of the six summands give the
required basis of $W$.

For each basis vector of $S$, choose a $g$-preimage in $K$. For each
remaining basis vector of $G$, choose any $g$-preimage in $U$.
Adjoin a basis of $\ker g$ adapted to $K\cap\ker g$. These vectors form
a basis of $U$, since the chosen preimages map to a basis of $G$.
They are also adapted to $K$: if $u\in K$, subtract the chosen lift of
$g(u)\in S$, leaving an element of $K\cap\ker g$.
Thus the basis vectors outside $K$ map under $f$ to a basis of $V$.
Choose this basis of $V$, and use the $h$-preimages of the basis of $H$
as a basis of $Z$.

In these bases each arrow map takes a basis vector either to zero or
to one basis vector, and its nonzero images are pairwise distinct.
Form a graph whose vertices are all these basis vectors and whose
edges are the nonzero arrow images. At a basis vector of $U$ or $W$
there is at most one edge toward each neighboring space; at $V$ or
$Z$ there is at most one edge. Each connected component therefore
projects injectively onto a consecutive interval in the four-vertex
line: a repetition of a position would force a reversal using two
edges toward the same neighbor. The spans of the components give a
direct-sum decomposition into the stated intervals.

There are $4+3+2+1=10$ nonempty intervals. In an endomorphism of an
interval, the scalars at adjacent nonzero vertices must agree, so its
endomorphism ring is $k$ and it is indecomposable. Different intervals
have different dimension vectors. For a single arrow, choosing bases
for its kernel, image and a complement to its image gives the two
vertex simples and the identity-arrow interval. An isolated vertex
has only its one-dimensional simple.
\end{proof}

\begin{proposition}\label{prop:count}
The algebra $B_m$ has exactly $2m+3$ isomorphism classes of
indecomposable finite-dimensional modules.
\end{proposition}

\begin{proof}
The arrows $a_1,b,a_{m-1}$ give the following component of the
separated quiver:
\[
 2^-\xleftarrow{a_1}1^+\xrightarrow{b}m^-
       \xleftarrow{a_{m-1}}(m-1)^+.
\]
For $2\leq i\leq m-2$, the arrow $a_i$ gives a separate two-vertex
component $i^+\to(i+1)^-$. The remaining vertices $1^-$ and $m^+$
are isolated. These exhaust the vertices and arrows. At $m=3$ the
four vertices $2^-,1^+,3^-,2^+$ are distinct, and there are no
two-vertex components.

A representation of a disjoint union splits over its components.
Lemma~\ref{lem:intervals} gives ten indecomposables on the four-vertex
component, three on each of the $m-3$ two-vertex components, and one
on each isolated vertex. By Lemma~\ref{lem:separation}, the negative
vertex simples are precisely those to remove. There are two of them
on the four-vertex component, one on each two-vertex component, and
the isolated $1^-$ simple. The isolated $m^+$ simple remains. Hence
the required count is
\[
 (10-2)+(m-3)(3-1)+1=2m+3.
\]
Every retained interval is admissible, since each of its negative
vertices has a nonzero incoming arrow unless the interval is that
negative simple alone. The correspondence in
Lemma~\ref{lem:separation} proves that the list is exhaustive and
has no repetitions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Corollary~\ref{cor:duality} gives finite dimensionality, Koszulity,
the two Yoneda algebra isomorphisms and the dimension formulas.
Propositions~\ref{prop:path} and \ref{prop:infinite} show that $A_m$
is hereditary of infinite representation type, so
Proposition~\ref{prop:hereditary} gives $\repdim A_m=3$.
Proposition~\ref{prop:count} gives the asserted count for $B_m$.
Its radical is nonzero, since its arrows survive modulo $J_m^2$.
It is therefore nonsemisimple, and
Proposition~\ref{prop:finite-type} gives $\repdim B_m=2$.
\end{proof}

\section{The three-vertex example}

For $m=3$, write the arrows as
\[
 a:1\longrightarrow2,\qquad c:2\longrightarrow3,
 \qquad b:1\longrightarrow3.
\]
Then $A_3$ has basis $e_1,e_2,e_3,a,b,c,ca$, whereas
$B_3=A_3/(ca)$ has basis $e_1,e_2,e_3,a,b,c$. Thus
\[
 \dim_k A_3=7,\qquad\dim_k B_3=6,
 \qquad\repdim A_3=3,\qquad\repdim B_3=2.
\]
The nine indecomposable $B_3$-modules are displayed below. The dimension
vector lists the dimensions at vertices $1,2,3$, and each scalar $1$
denotes the identity map of $k$.

\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ccccc@{}}
\toprule
Module & Dimension vector & $a$ & $b$ & $c$\\
\midrule
$S_1$ & $(1,0,0)$ & $0$ & $0$ & $0$\\
$S_2$ & $(0,1,0)$ & $0$ & $0$ & $0$\\
$S_3$ & $(0,0,1)$ & $0$ & $0$ & $0$\\
$M_a$ & $(1,1,0)$ & $1$ & $0$ & $0$\\
$M_b$ & $(1,0,1)$ & $0$ & $1$ & $0$\\
$M_c$ & $(0,1,1)$ & $0$ & $0$ & $1$\\
$M_{ab}$ & $(1,1,1)$ & $1$ & $1$ & $0$\\
$M_{bc}$ & $(1,1,1)$ & $0$ & $1$ & $1$\\
$N$ & $(1,2,1)$ & $\binom10$ & $1$ & $\begin{pmatrix}0&1\end{pmatrix}$\\
\bottomrule
\end{tabular}
\end{center}

For $N$, the first coordinate at vertex $2$ is the radical line
$\im a$, and the second is a complement to it. Every row satisfies
$ca=0$; for the last row this is
$\begin{pmatrix}0&1\end{pmatrix}\binom10=0$.
The first eight modules have endomorphism ring $k$: all nonzero vertex
spaces have dimension one, and the connected support of their nonzero
arrows forces the vertex scalars to agree. For $N$, let an endomorphism
have scalars $\lambda,\nu$ at vertices $1,3$ and a matrix $F$ at vertex
$2$. The arrow equations are
\[
 F\binom10=\binom10\lambda,
 \qquad
 \begin{pmatrix}0&1\end{pmatrix}F
       =\nu\begin{pmatrix}0&1\end{pmatrix},
 \qquad\nu=\lambda.
\]
They are equivalent to
\[
 F=\begin{pmatrix}\lambda&\mu\\0&\lambda\end{pmatrix},
 \qquad\lambda,\mu\in k.
\]
Composition identifies $\End_{B_3}(N)$ with
$k[\varepsilon]/(\varepsilon^2)$, by
$(\lambda,\mu)\mapsto\lambda+\mu\varepsilon$. Its nonunits are precisely
the multiples of $\varepsilon$, so it is local. All nine modules are
therefore indecomposable. Their dimension vectors distinguish them
except for $M_{ab},M_{bc}$, which are distinguished by the rank of $a$.
The eight admissible intervals of the four-vertex separated component
give the eight rows other than $S_3$; the isolated vertex $3^+$ gives
$S_3$. Proposition~\ref{prop:count} proves completeness.

% END ORIGINAL BODY Koszul_dual_algebras_RD6
\clearpage
\endgroup

\clearpage
\part{The Happel--Zacharia bound on global dimension (2012)}
\begingroup
\LocalContents{gdthree}
% BEGIN ORIGINAL BODY GD3_counterexample
\section{Introduction}

Let \(A\) be a finite-dimensional algebra over an algebraically closed field
\(k\). Its global dimension is the supremum of the projective dimensions of
left \(A\)-modules. When this number is finite, it equals the largest
projective dimension of a simple module.

Schofield proved in 1985 that there is a function
\(f\colon\N\to\N\) such that
\[
 \gldim A\leq f(d)
 \quad\text{whenever}\quad
 \dim_k A\leq d\ \text{and}\ \gldim A<\infty
\]
\cite{Schofield}. His argument uses the parameter space of algebra
structures on a fixed-dimensional vector space. Thus finite global
dimension has a uniform bound when the dimension of the algebra is fixed.
The size of such a bound is a separate question.

Classical results explain the distinction between dimension and
other elementary invariants. Green constructed algebras with two simple
modules and arbitrarily large finite global dimension
\cite{Green}. Kirkman and Kuzmanovich obtained such examples with fourth
radical power zero \cite{KK}. In the other direction, Gustafson proved that
a Nakayama algebra of finite global dimension with \(n\) simple modules
has global dimension at most \(2n-2\) \cite{Gustafson}.
Igusa and Zacharia established dimension bounds for monomial algebras
\cite{IZ}; in particular, their results imply
\(\gldim A\leq\dim_k A\) when \(A\) is monomial and has finite global
dimension. These results concern different restrictions on the algebra.
They leave open the comparison with its total vector-space dimension
in the general case.

In their 2012 preprint, published in 2013, Happel and Zacharia asked
whether a finite-dimensional bound-quiver algebra of finite global
dimension always satisfies
\begin{equation}\label{eq:HZ}
                    \gldim A\leq\dim_k A
\end{equation}
\cite[Question~4.3(3)]{HZ}. Their setting is a finite quiver without
loops and a quotient by an admissible ideal. The same inequality appears
as Conjecture~13.38 in Schr\"oer's \emph{FD-Atlas} \cite{Schroer}.
We give an explicit family of counterexamples.

\begin{theorem}\label{thm:main}
Let \(k\) be an algebraically closed field. For every pair of integers
\(N\geq2\) and \(h\geq0\), there is a finite-dimensional split basic
\(k\)-algebra \(A_{N,h}\) such that
\begin{equation}\label{eq:main}
 \dim_k A_{N,h}=8h+4N+8,
 \qquad
 \gldim A_{N,h}=N(h+3)-1.
\end{equation}
Its Jacobson radical \(J\) satisfies \(J^4=0\), and every primitive
vertex idempotent \(e\) satisfies \(eA_{N,h}e=ke\).
Its radical layers have dimensions
\begin{equation}\label{eq:layers-main}
 \bigl(\dim_k A_{N,h}/J,\dim_k J/J^2,\dim_k J^2/J^3,\dim_k J^3\bigr)
 =
 (2h+4,\ 4h+N+5,\ 2h+2N,\ N-1).
\end{equation}
\end{theorem}

Here split basic means that the semisimple quotient is a finite product
of copies of \(k\). The construction and proof work over any field
containing \(N\) distinct scalars. For the concrete counterexample we use
\(k=\C\) and the scalars \(0,1,\ldots,13\).

\begin{corollary}\label{cor:96}
There is a \(96\)-dimensional split basic complex algebra of global
dimension \(97\). It has \(12\) simple modules and a loopless Gabriel
quiver with \(35\) arrows.
\end{corollary}

\begin{proof}
Take \(N=14\) and \(h=4\) in Theorem~\ref{thm:main}. The numbers of
vertices and arrows are the first two entries of
\eqref{eq:layers-main}. The primitive-corner assertion gives the
absence of loops.
\end{proof}

The family also gives a quadratic lower bound for a dimension-dependent
upper bound on finite global dimension. Setting \(N=2h+6\), we obtain
\begin{equation}\label{eq:quadratic-intro}
 d:=\dim_k A_{2h+6,h}=16(h+2),\qquad
 \gldim A_{2h+6,h}=\frac{d^2}{128}+\frac d4+1.
\end{equation}
In particular, the ratio in the abstract tends to infinity with \(h\).

The construction starts with the four-dimensional Kronecker algebra
\(B\). We choose \(N\) distinct parameters and form a \(B\)-bimodule
\(Q\) from two-dimensional left and right modules. Their derived tensor
pairing is a two-term complex whose differential is the difference of
the parameters. Consequently, only consecutive indices contribute to
an iterated tensor product. We compute every derived tensor power of
\(Q\), including its exact vanishing at the \(N\)th power.

A radical-square-zero chain algebra \(C\) supplies a second parameter \(h\).
Two off-diagonal bimodules over \(B\times(B\otimes_k C)\) have derived
composite \(Q[h]\). Passing to their square-zero extension gives
\(A_{N,h}\). The dimension of this algebra is additive in \(N\) and
\(h\), whereas its global dimension contains the product \(Nh\).
We compute the projective dimensions of all its simple modules.

The homological dimension of trivial extensions was studied by
Palm\'er and Roos \cite{PR}, Fossum, Griffith and Reiten \cite{FGR},
and L\"ofwall \cite{Lofwall}. Minamoto and Yamaura expressed the
dimension formulas in terms of iterated derived tensor products
\cite{MY}. The formula used here is their inflated-module formula
\cite[arXiv v1, Corollary~4.11]{MY}. We give its bar-complex proof in
Section~\ref{sec:bar}. The two-block realization by a chain algebra
and the corresponding bar argument also occur in
\cite[Sections~5--6]{OpenAI} and \cite[Sections~5--6]{Tang}.
Our input is the explicit finite sequence of Kronecker modules, for
which the entire bimodule has a nilpotent derived tensor power.
This gives both finite global dimension and the exact value
in \eqref{eq:main}.

For comparison, Orlov's subspace construction gives another description
of algebras with large finite global dimension and includes the
Kirkman--Kuzmanovich examples \cite[Section~4.3]{Orlov}.
The construction here separates the length of the parameter sequence
from the homological shift contributed by the chain algebra.
Sections~\ref{sec:kronecker} and \ref{sec:construction} give all
module actions and algebra multiplications. Section~\ref{sec:dimension}
computes the global dimension, and Section~\ref{sec:example} records
the \(96\)-dimensional example explicitly.

\section{Square-zero extensions and projective dimension}\label{sec:bar}

All algebras are associative and unital. Tensor products without a
subscript are over \(k\). Modules are left modules unless a right
action is specified. Products of paths are composed from right to
left. We use cohomological complexes, with
\[
 V[t]^q=V^{q+t},\qquad d_{V[t]}^q=(-1)^t d_V^{q+t}.
\]
Thus a module shifted by \([t]\) is in degree \(-t\).
The tensor differential is
\(d(x\otimes y)=dx\otimes y+(-1)^p x\otimes dy\)
when \(x\) has degree \(p\).
The symbol \(\otimes_R^{\mathbf L}\) denotes the derived tensor
product over \(R\), computed by projective resolutions.
We write \(H^q(V)\) for its degree-\(q\) cohomology.

For a bounded complex \(V\) represented by a bounded complex of
finitely generated projective \(R\)-modules, define \(\pd_R V\) as the
least integer \(d\) for which such a representative is zero in every
degree \(q<-d\). We set \(\pd_R0=-\infty\) and
\(-\infty+t=-\infty\) for \(t\in\Z\).
This agrees with ordinary projective dimension for modules of finite
projective dimension. In particular,
\begin{equation}\label{eq:pd-shift}
 \pd_R(V[t])=\pd_RV+t,\qquad
 \pd_R(V\oplus V')=\max\{\pd_RV,\pd_RV'\}.
\end{equation}

\begin{lemma}\label{lem:tor}
Let \(R\) be a finite-dimensional algebra and let
\(\Sigma_R=R/\rad R\).
For a finite-dimensional \(R\)-module \(M\),
\begin{equation}\label{eq:tor-module}
 \pd_RM=\sup\{n\geq0:
 H^{-n}(\Sigma_R\otimes_R^{\mathbf L}M)\ne0\},
\end{equation}
where \(\sup\varnothing=-\infty\) and the value \(+\infty\) is allowed.
For a bounded complex \(V\) of finitely generated projectives up to
quasi-isomorphism,
\begin{equation}\label{eq:tor-complex}
 \pd_RV=\sup\{n\in\Z:
 H^{-n}(\Sigma_R\otimes_R^{\mathbf L}V)\ne0\}.
\end{equation}
\end{lemma}

\begin{proof}
Take successive projective covers to obtain a minimal projective
resolution of \(M\). Every term is finitely generated, and every
differential has image in the radical of its target. Tensoring with
\(\Sigma_R\) makes all differentials zero. A nonzero finitely generated
projective \(P\) has \(P/(\rad R)P\ne0\): otherwise iteration of
\(P=(\rad R)P\) and nilpotence of \(\rad R\) would give \(P=0\).
Thus the nonzero terms of the minimal resolution are detected
exactly by this tensor product, proving \eqref{eq:tor-module}.

For a bounded projective complex, split off contractible summands
until its differentials have radical image. More explicitly, a
differential that is nonzero on the semisimple tops has an invertible
component between two isomorphic indecomposable projective summands.
Row and column operations isolate the invertible component;
the equation \(d^2=0\) makes the adjacent maps zero on these two
summands. They therefore form a contractible direct summand.
Each cancellation decreases the total
number of indecomposable summands, so the process terminates.
The remaining complex is minimal. Tensoring it with \(\Sigma_R\)
detects its leftmost nonzero term. This gives \eqref{eq:tor-complex}
and also \eqref{eq:pd-shift}.
\end{proof}

\begin{lemma}\label{lem:simples}
If the projective dimensions of the simple modules of a
finite-dimensional algebra \(R\) have finite maximum \(d\), then
\(\gldim R=d\).
\end{lemma}

\begin{proof}
Choose \(\ell\) with \((\rad R)^\ell=0\). An arbitrary left \(R\)-module
\(M\) has the finite filtration
\[
 0=(\rad R)^\ell M\subseteq\cdots\subseteq(\rad R)M\subseteq M.
\]
Each factor is a direct sum of simple modules. Taking direct sums of
their projective resolutions gives a resolution of length at most
\(d\), since a direct sum of projective modules is projective.
The horseshoe construction shows that an extension of two modules
of projective dimension at most \(d\) has the same bound. Applying it
along the filtration proves \(\pd_RM\leq d\). A simple module of
projective dimension \(d\) gives equality.
\end{proof}

\begin{proposition}\label{prop:bar}
Let \(D\) be a finite-dimensional \(k\)-algebra, let \(X\) be a
finite-dimensional \(D\)-bimodule, and form the square-zero extension
\[
 A=D\ltimes X,\qquad
 (d,x)(d',x')=(dd',dx'+xd').
\]
For a finite-dimensional left \(D\)-module \(Z\), regarded as an
\(A\)-module through \(A\to D\), put
\(F(V)=X\otimes_D^{\mathbf L}V\), with \(F^0=\mathrm{Id}\). Then
\begin{equation}\label{eq:bar}
 D\otimes_A^{\mathbf L}Z
 \simeq\bigoplus_{r\geq0}F^r(Z)[r].
\end{equation}
If \(\gldim D<\infty\) and
\(X^{\otimes_D^{\mathbf L}m}=0\) for some \(m\geq1\), then
\begin{equation}\label{eq:pd-bar}
 \pd_AZ=\max_{0\leq r<m}
 \{\pd_D F^r(Z)+r\}<\infty.
\end{equation}
\end{proposition}

\begin{proof}
Write \(\pi\colon A\to D\) for the projection.
The unnormalised bar resolution of \(Z\) has degree \(-n\) term
\(A\otimes A^{\otimes n}\otimes Z\) for \(n\geq0\).
These are free left \(A\)-modules. The alternating multiplication
differential and augmentation to \(Z\) give a resolution: on the
augmented underlying \(k\)-complex, insertion of \(1_A\) at the
left is a contracting homotopy.

Tensoring with the right \(A\)-module \(D\) gives a complex
\(\mathcal B\) with
\(\mathcal B^{-n}=D\otimes A^{\otimes n}\otimes Z\).
For \(n\geq1\), its differential is
\begin{align*}
 \partial(d\otimes a_1\otimes\cdots\otimes a_n\otimes z)
 ={}&
 d\pi(a_1)\otimes a_2\otimes\cdots\otimes a_n\otimes z\\
 &+\sum_{p=1}^{n-1}(-1)^p
 d\otimes a_1\otimes\cdots\otimes a_pa_{p+1}
       \otimes\cdots\otimes a_n\otimes z\\
 &+(-1)^n d\otimes a_1\otimes\cdots\otimes a_{n-1}
                 \otimes\pi(a_n)z .
\end{align*}
Expand each internal \(A\) as \(D\oplus X\). Every nonzero face
preserves the number of \(X\)-factors: the products \(DX\) and \(XD\)
lie in \(X\), while \(XX\) and both endpoint actions by \(X\) are zero.
Consequently
\(\mathcal B=\bigoplus_{r\geq0}\mathcal B_r\) as complexes, where
\(\mathcal B_r\) contains the words with exactly \(r\) copies of \(X\).

For fixed \(r\), index a word by the lengths \(i_0,\ldots,i_r\) of
its intervening \(D\)-blocks. Its tensor space is
\begin{equation}\label{eq:bar-word}
 D\otimes D^{\otimes i_0}\otimes X\otimes
 D^{\otimes i_1}\otimes\cdots\otimes X\otimes
 D^{\otimes i_r}\otimes Z
\end{equation}
in degree \(-r-\sum_j i_j\).

We identify this complex with a model for \(F^r(Z)[r]\).
For a bounded-above left \(D\)-complex \(V\), let
\(\mathcal P_D(V)\) be its total free bar resolution. Its summands
are \(D\otimes D^{\otimes i}\otimes V^q\), placed in degree \(q-i\).
The total differential is the bar differential plus
\((-1)^i\) times the differential of \(V\).
Insertion of the unit contracts the augmented bar direction.
Since \(V\) is bounded above, each total degree contains finitely
many summands, so the augmentation is a quasi-isomorphism.
The total complex is bounded above and termwise free. Put
\[
 V_0=\mathcal P_D(Z),\qquad
 V_{r+1}=\mathcal P_D(X\otimes_D V_r).
\]
Because \(V_r\) is a projective complex, \(X\otimes_D V_r\)
computes the derived tensor with \(X\).
Inductively \(V_r\simeq F^r(Z)\). Expanding this recursive construction
gives precisely \eqref{eq:bar-word}, before the shift by \(r\).

The signs can be compared on each face.
In block \(j\), a local face numbered \(p\) has absolute-bar sign
\((-1)^{j+i_0+\cdots+i_{j-1}+p}\).
The sign in the multibar total complex shifted by \(r\) is
\((-1)^{r+i_0+\cdots+i_{j-1}+p}\).
Multiplying \eqref{eq:bar-word} by
\[
 \varepsilon(i_0,\ldots,i_r)
   =(-1)^{\sum_{j=0}^r(r-j)i_j}
\]
identifies these differentials: decreasing \(i_j\) by one changes
\(\varepsilon\) by \((-1)^{r-j}\).
Thus \(\mathcal B_r\cong V_r[r]\).
In each total degree only finitely many block lengths occur, and
in degree \(-n\) only \(0\leq r\leq n\) occur. The direct-sum
totalisations and their quasi-isomorphisms therefore give
\eqref{eq:bar}.

Let \(J_D=\rad D\). The ideal \(J_D\oplus X\) is nilpotent:
if \(J_D^s=0\), any product of \(2s\) elements of this ideal is zero.
A word containing two \(X\)'s is zero, and a word containing at most
one \(X\) has at least \(s\) consecutive \(J_D\)-factors on one side.
Its quotient is the semisimple algebra \(D/J_D\). Hence
\[
 \rad A=J_D\oplus X,\qquad
 \Sigma:=A/\rad A=D/J_D.
\]
Derived associativity applied to \eqref{eq:bar} yields
\begin{equation}\label{eq:bar-top}
 \Sigma\otimes_A^{\mathbf L}Z
 \simeq\bigoplus_{r\geq0}
       (\Sigma\otimes_D^{\mathbf L}F^r(Z))[r].
\end{equation}
The nilpotence assumption makes every summand with \(r\geq m\) zero.
Finite global dimension of \(D\) ensures that each fixed iterate
has a bounded finite projective representative: replace the incoming
bounded complex by such a representative, tensor with the finite
bimodule, and repeat. Lemma~\ref{lem:tor} now applies to each
summand on the right and to the possibly infinite minimal
\(A\)-resolution on the left. A shift by \(r\) adds \(r\) to the
largest detected degree. Taking the maximum proves
\eqref{eq:pd-bar}, including its finiteness.
\end{proof}

\section{A bimodule over the Kronecker algebra}\label{sec:kronecker}

Fix \(N\geq2\) and pairwise distinct elements
\(\lambda_1,\ldots,\lambda_N\) of \(k\).
Let \(B\) be the path algebra with two vertices \(0,1\) and two
arrows \(s,a\colon0\to1\).
Its basis is \(e_0,e_1,s,a\), with
\[
 e_ve_w=\delta_{vw}e_v,\qquad
 s=e_1se_0,\qquad a=e_1ae_0,
\]
and every product of two arrows is zero.
In particular,
\[
 Be_0=\langle e_0,s,a\rangle_k,\quad Be_1=ke_1,\qquad
 e_0B=ke_0,\quad e_1B=\langle e_1,s,a\rangle_k .
\]
Write \(S_0,S_1\) for its left simple modules.
The minimal resolutions
\[
 0\longrightarrow (Be_1)^2
   \xrightarrow{(x,y)\mapsto xs+ya}Be_0
   \longrightarrow S_0\longrightarrow0,\qquad S_1=Be_1
\]
show that
\begin{equation}\label{eq:B-simples}
          \pd_B S_v=1-v\quad(v=0,1),\qquad \gldim B=1 .
\end{equation}

For \(1\leq i\leq N\), let \(M_i\) have basis \(m_0,m_1\), with
\(e_vm_w=\delta_{vw}m_w\), and with arrow actions
\begin{equation}\label{eq:M-actions}
                  sm_0=m_1,\qquad am_0=\lambda_i m_1.
\end{equation}
For \(1\leq i<N\), let \(R_i\) be a right module with basis
\(r_0,r_1\), where \(r_we_v=\delta_{vw}r_w\), and
\begin{equation}\label{eq:R-actions}
                  r_1s=r_0,\qquad r_1a=\lambda_i r_0.
\end{equation}
All other arrow actions are zero.
The quotient maps taking \(e_0\) to \(m_0\) and \(e_1\) to \(r_1\)
give respectively the exact sequences
\begin{align}
 0\longrightarrow Be_1
 &\xrightarrow{x\mapsto x(a-\lambda_i s)}Be_0
 \longrightarrow M_i\longrightarrow0,\label{eq:M-resolution}\\
 0\longrightarrow e_0B
 &\xrightarrow{x\mapsto(a-\lambda_i s)x}e_1B
 \longrightarrow R_i\longrightarrow0.\label{eq:R-resolution}
\end{align}
In each case the kernel is the one-dimensional space
\(k(a-\lambda_i s)\). The displayed left maps are injective
and have radical image.
Thus \(\pd_B M_i=1\).

Let \(\mathcal R_i\) be the two projective terms in
\eqref{eq:R-resolution}, in degrees \(-1,0\).
The identification \(e_vB\otimes_B V=e_vV\) gives
\begin{equation}\label{eq:pairing}
 \mathcal R_i\otimes_B M_j
   =\bigl[k\xrightarrow{\lambda_j-\lambda_i}k\bigr],
 \qquad
 \mathcal R_i\otimes_B S_v=k[1-v].
\end{equation}
The first complex is contractible for \(j\ne i\), with contraction
given by multiplication by \((\lambda_j-\lambda_i)^{-1}\).
For \(j=i\) it is
\[
                         K:=k\oplus k[1].
\]
We use \(K^{\otimes0}=k\).

Define the ordinary \(B\)-bimodule
\begin{equation}\label{eq:Q}
 Q=\bigoplus_{i=1}^{N-1}M_{i+1}\otimes R_i,\qquad
 \dim_k Q=4(N-1).
\end{equation}
The left action is on \(M_{i+1}\), and the right action is on \(R_i\).
For \(r\geq1\), write \(Q^{(r)}=Q^{\otimes_B^{\mathbf L}r}\),
and set \(Q^{(0)}=B\).

\begin{proposition}\label{prop:Q-powers}
In the derived category of \(B\)-bimodules,
\begin{equation}\label{eq:Q-powers}
 Q^{(r)}\simeq
 \bigoplus_{q=1}^{N-r}
 M_{q+r}\otimes K^{\otimes(r-1)}\otimes R_q
 \quad(1\leq r<N).
\end{equation}
Moreover \(Q^{(N)}=0\) and \(Q^{(N-1)}\ne0\).
For \(v=0,1\),
\begin{equation}\label{eq:Q-simple}
 \pd_B(Q^{(r)}\otimes_B^{\mathbf L}S_v)=r+1-v
 \quad(0\leq r<N),
\end{equation}
and these tensors vanish for \(r\geq N\).
\end{proposition}

\begin{proof}
The augmentation
\[
 P:=\bigoplus_{i=1}^{N-1}M_{i+1}\otimes\mathcal R_i
       \longrightarrow Q
\]
is a bimodule quasi-isomorphism. Each term of \(P\) is a finitely
generated projective right \(B\)-module. Its bounded tensor powers
remain termwise right projective: if \(V\) is a finitely generated
projective right module and \(Y\) a bimodule that is right projective,
then \(V\otimes_B Y\) is a direct summand of a finite direct sum of
copies of \(Y\). Consequently \(P^{\otimes_B r}\) computes \(Q^{(r)}\).

Its summand with indices \(i_1,\ldots,i_r\), from left to right, is
\[
 M_{i_1+1}\otimes
 (\mathcal R_{i_1}\otimes_B M_{i_2+1})\otimes\cdots\otimes
 (\mathcal R_{i_{r-1}}\otimes_B M_{i_r+1})\otimes\mathcal R_{i_r}.
\]
By \eqref{eq:pairing}, an intermediate factor is contractible unless
\(i_j=i_{j+1}+1\). Its contraction, inserted with the tensor-complex
sign determined by the factors on its left, commutes with both
exterior \(B\)-actions. Thus these summands are contractible as
bimodule complexes.
The surviving index sequences are exactly
\[
       (q+r-1,q+r-2,\ldots,q),\qquad 1\leq q\leq N-r .
\]
Their intermediate factors are \(K\). Replacing the last
\(\mathcal R_q\) by \(R_q\) proves \eqref{eq:Q-powers}.
There is no surviving sequence for \(r=N\). At \(r=N-1\), the
nonzero complex \(M_N\otimes K^{\otimes(N-2)}\otimes R_1\) remains.

Tensor the same projective model with \(S_v\). Formula
\eqref{eq:pairing} gives
\begin{equation}\label{eq:Q-simple-decomposition}
 Q^{(r)}\otimes_B^{\mathbf L}S_v
 \simeq\bigoplus_{q=1}^{N-r}
       M_{q+r}\otimes K^{\otimes(r-1)}[1-v]
 \quad(1\leq r<N).
\end{equation}
Since
\[
 K^{\otimes(r-1)}
   \cong\bigoplus_{t=0}^{r-1}k[t]^{\oplus\binom{r-1}{t}},
\]
its largest shift is \(r-1\), with multiplicity one.
Equation \eqref{eq:M-resolution} and \eqref{eq:pd-shift} give
\(1+(r-1)+(1-v)=r+1-v\).
The case \(r=0\) is \eqref{eq:B-simples}; the remaining vanishings
follow from \(Q^{(N)}=0\).
\end{proof}

\section{The ordinary algebra}\label{sec:construction}

Fix \(h\geq0\). Let \(C\) be the path algebra of
\(0\xrightarrow{c_1}1\to\cdots\xrightarrow{c_h}h\), modulo
all paths of length two. Write \(f_0,\ldots,f_h\) for its vertex
idempotents. Its basis consists of the \(f_j\)'s and \(c_j\)'s;
thus \(\dim_k C=2h+1\). For \(h=0\), this means \(C=k\).
Let \(L_b\) be the left simple at \(b\), put \(U=L_0\), and let
\(W\) be the right simple at \(h\).

Set
\begin{equation}\label{eq:D}
             E=B\otimes C,\qquad D=B\times E,
\end{equation}
and define the two ordinary bimodules
\begin{equation}\label{eq:OT}
             {}_E O_B=Q\otimes U,\qquad {}_B T_E=B\otimes W.
\end{equation}
Their actions are
\begin{align}
 (b\otimes c)(q\otimes u)b'
     &=(bqb')\otimes cu,\label{eq:O-action}\\
 b'(b\otimes w)&=b'b\otimes w,\qquad
 (b\otimes w)(b'\otimes c)=bb'\otimes wc.\label{eq:T-action}
\end{align}
Let \(X=O\oplus T\) be the off-diagonal \(D\)-bimodule with these
block supports. Define
\begin{equation}\label{eq:A}
 A=A_{N,h}=D\ltimes X
       =\begin{pmatrix}B&T\\ O&E\end{pmatrix},
\end{equation}
where the multiplication of two off-diagonal elements is zero.
Explicitly, it is the multiplication in Proposition~\ref{prop:bar}.
The commuting module actions in
\eqref{eq:O-action}--\eqref{eq:T-action} prove associativity.
Its identity is the sum of the identities of \(B\) and \(E\).
These formulas, together with
\eqref{eq:M-actions}--\eqref{eq:R-actions}, specify every product
in an ordinary vector-space basis.

The dimensions are
\begin{equation}\label{eq:dimension-count}
 \dim_k A_{N,h}
 =\underbrace{4}_{B}+\underbrace{4(2h+1)}_{E}
  +\underbrace{4(N-1)}_{O}+\underbrace{4}_{T}
 =8h+4N+8 .
\end{equation}

\begin{proposition}\label{prop:radical}
The algebra \(A_{N,h}\) is split basic, with \(2h+4\) primitive
vertex idempotents. Every such idempotent \(e\) has \(eA_{N,h}e=ke\).
Its radical has the layers in \eqref{eq:layers-main}, and \(J^4=0\).
It is isomorphic to a quotient of the path algebra of a loopless
quiver by an admissible ideal.
\end{proposition}

\begin{proof}
Put \(I_B=\rad B\) and \(I_C=\rad C\).
Both have square zero, and their dimensions are \(2\) and \(h\).
In \(E\) we have
\[
 J_E=I_B\otimes C+B\otimes I_C,\qquad
 J_E^2=I_B\otimes I_C,\qquad J_E^3=0.
\]
The first ideal is nilpotent and its quotient is
\((B/I_B)\otimes(C/I_C)\cong k^{2(h+1)}\), proving the radical
assertion. Put \(J_D=\rad D\). Hence
\[
 \dim_k J_E=6h+2,\quad \dim_k J_E^2=2h,\qquad
 \dim_k J_D=6h+4,\quad \dim_k J_D^2=2h.
\]
As in Proposition~\ref{prop:bar}, \(J=\rad A_{N,h}=J_D\oplus X\).
Its semisimple quotient is \(k^{2h+4}\).
The vertex idempotents are the two in \(B\) and the \(2(h+1)\)
elements \(e_v\otimes f_b\) in \(E\). Their diagonal corners are
one-dimensional; \(X\) has only off-diagonal block supports.
They are therefore primitive and have the stated corners.

For one summand of \(O\), the images of left and right multiplication
by \(J_D\) are respectively
\[
 km_1\otimes R_i\otimes U,\qquad
 M_{i+1}\otimes kr_0\otimes U .
\]
Each has dimension two, their intersection has dimension one,
and their sum has dimension three. The image of multiplication by
a radical element on both sides is
\(km_1\otimes kr_0\otimes U\).
A second radical on either one side annihilates the summand:
\(I_B^2=0\), while \(I_CU=0\).
For \(T\), both \(J_DT\) and \(TJ_D\) equal \(I_B\otimes W\),
of dimension two. A further radical multiplication on either side
is zero, using \(I_B^2=0\) and \(WI_C=0\).

Every product containing two elements of \(X\) is zero, including
products with elements of \(D\) between them. It follows that
\begin{align*}
 \dim_k J&=6h+4N+4,\\
 \dim_k J^2&=2h+3(N-1)+2=2h+3N-1,\\
 \dim_k J^3&=N-1,\qquad J^4=0 .
\end{align*}
Subtracting successive dimensions proves \eqref{eq:layers-main}.

For each pair of vertex idempotents \(e,f\) listed above, choose
lifts in \(fJe\) of a basis of \(fJe/fJ^2e\).
Make these basis elements the arrows \(e\to f\) of a quiver
\(\Gamma\). Send its vertices to the
idempotents and its arrows to the chosen lifts. The resulting
homomorphism \(k\Gamma\to A_{N,h}\) is onto: the lifts generate
\(J/J^2\), and successive multiplication generates each
\(J^r/J^{r+1}\), until \(J^4=0\).
If \(\mathfrak a\) is the arrow ideal and \(I\) the kernel, then
\[
                         \mathfrak a^4\subseteq I\subseteq\mathfrak a^2 .
\]
The second containment follows from independence of the vertices
modulo \(J\) and of the chosen arrows modulo \(J^2\).
Thus \(I\) is admissible. Since \(eJe=0\) for every vertex, the quiver has no
loops.
\end{proof}

\section{The global dimension}\label{sec:dimension}

\subsection{The chain resolutions}

The left projective \(Cf_b\) has basis \(f_b,c_{b+1}\) when \(b<h\)
and basis \(f_h\) when \(b=h\).
For \(b<h\), the kernel of \(Cf_b\to L_b\) is \(L_{b+1}\);
the map \(Cf_h\to L_h\) is an isomorphism.
It follows that
\begin{equation}\label{eq:left-chain}
 0\longrightarrow Cf_h\longrightarrow Cf_{h-1}
 \longrightarrow\cdots\longrightarrow Cf_b
 \longrightarrow L_b\longrightarrow0
\end{equation}
is a minimal resolution; for \(b=h\), it is the identity
\(Cf_h\to L_h\). The map \(Cf_j\to Cf_{j-1}\) is
right multiplication by \(c_j\).
Indeed its image is \(kc_j\), which is the kernel of the next map.
All differentials have radical image. Hence
\[
                    \pd_C L_b=h-b,\qquad \gldim C=h.
\]

For right modules, \(f_jC\) has basis \(f_j,c_j\) when \(j>0\)
and basis \(f_0\) when \(j=0\). Thus \(W\) has the minimal resolution
\begin{equation}\label{eq:right-chain}
 0\longrightarrow f_0C\xrightarrow{c_1\cdot}f_1C
 \longrightarrow\cdots\xrightarrow{c_h\cdot}f_hC
 \longrightarrow W\longrightarrow0 .
\end{equation}
The term \(f_jC\) is placed in degree \(j-h\). For \(h=0\),
this is the identity \(f_0C\to W\).

Tensoring a minimal \(B\)-projective resolution with
\eqref{eq:left-chain} gives a projective resolution over \(E\).
It is exact by the K\"unneth formula over the field \(k\).
Its differentials have image in
\(J_E=I_B\otimes C+B\otimes I_C\), so it is minimal.
Its last term is the tensor product of two nonzero projectives
and is nonzero. Therefore, for a nonzero finite-dimensional
\(B\)-module \(V\),
\begin{equation}\label{eq:tensor-pd}
 \pd_E(V\otimes L_b)=\pd_B V+h-b.
\end{equation}
By taking direct sums and shifts, the same calculation applies
to the complexes in \eqref{eq:Q-simple-decomposition}.
In particular the \(E\)-simples are \(S_v\otimes L_b\), and
Lemmas~\ref{lem:tor} and \ref{lem:simples} give
\begin{equation}\label{eq:base-gldim}
                   \gldim E=h+1,\qquad \gldim D=h+1 .
\end{equation}

\subsection{The two tensor steps}

Tensor \eqref{eq:right-chain} with the regular \(B\)-bimodule.
This is a resolution of \(T\) by right \(E\)-projectives
\(B\otimes f_jC\), preserving the left \(B\)-action. The identifications
\[
 (B\otimes f_jC)\otimes_E(Q\otimes U)
                  \cong Q\otimes f_jU
\]
leave just the term \(j=0\), in degree \(-h\). Consequently
\begin{equation}\label{eq:delay}
                       T\otimes_E^{\mathbf L}O\simeq Q[h]
\end{equation}
as \(B\)-bimodule complexes.
For a bounded left \(B\)-complex \(V\), the same resolution gives
\begin{equation}\label{eq:T-general}
 T\otimes_E^{\mathbf L}(V\otimes L_b)\simeq V[h-b].
\end{equation}
Using the right-projective complex \(P\) from
Proposition~\ref{prop:Q-powers} gives
\begin{equation}\label{eq:O-general}
 O\otimes_B^{\mathbf L}V
       \simeq(Q\otimes_B^{\mathbf L}V)\otimes U.
\end{equation}

These computations also identify the entire derived tensor powers
of \(X\). In the block order \(B,E\), for \(j\geq0\) they give
\begin{equation}\label{eq:X-odd}
 X^{\otimes_D^{\mathbf L}(2j+1)}
 \simeq
 \begin{pmatrix}
 0&(Q^{(j)}\otimes W)[jh]\\
 (Q^{(j+1)}\otimes U)[jh]&0
 \end{pmatrix},
\end{equation}
and for \(j\geq1\),
\begin{equation}\label{eq:X-even}
 X^{\otimes_D^{\mathbf L}2j}
 \simeq
 \begin{pmatrix}
 Q^{(j)}[jh]&0\\
 0&(Q^{(j)}\otimes U\otimes W)[(j-1)h]
 \end{pmatrix}.
\end{equation}
The upper-left block of \eqref{eq:X-even} is
\[
 (T\otimes_E^{\mathbf L}O)^{\otimes_B^{\mathbf L}j}
 \simeq Q^{(j)}[jh].
\]
The upper-right and lower-left blocks of \eqref{eq:X-odd} are,
respectively,
\begin{align*}
 (T\otimes_E^{\mathbf L}O)^{\otimes_B^{\mathbf L}j}
       \otimes_B^{\mathbf L}T
   &\simeq (Q^{(j)}\otimes W)[jh],\\
 O\otimes_B^{\mathbf L}
       (T\otimes_E^{\mathbf L}O)^{\otimes_B^{\mathbf L}j}
   &\simeq (Q^{(j+1)}\otimes U)[jh].
\end{align*}
Here the zeroth tensor power is \(B\); the regular \(B\)-factor
of \(T=B\otimes W\) introduces no further derived tensor terms.
The lower-right block of \eqref{eq:X-even} is
\[
 O\otimes_B^{\mathbf L}
 (T\otimes_E^{\mathbf L}O)^{\otimes_B^{\mathbf L}(j-1)}
 \otimes_B^{\mathbf L}T .
\]
Substitution of \eqref{eq:OT} and \eqref{eq:delay} yields the
displayed expression. Its left \(C\)-action is on \(U\), and its
right \(C\)-action is on \(W\). All remaining blocks vanish
because the adjacent block supports differ.
Proposition~\ref{prop:Q-powers} implies
\begin{equation}\label{eq:X-nilpotent}
 X^{\otimes_D^{\mathbf L}2N}=0,\qquad
 X^{\otimes_D^{\mathbf L}(2N-1)}\ne0 .
\end{equation}
For the second assertion, the upper-right block in
\eqref{eq:X-odd} is \(Q^{(N-1)}\otimes W[(N-1)h]\), which is
nonzero. Thus Proposition~\ref{prop:bar} applies.

\subsection{All simple modules}

The simple \(A_{N,h}\)-modules are the \(B\)-block modules \(S_v\)
and the \(E\)-block modules
\[
                  Y_{v,b}=S_v\otimes L_b
       \quad(v=0,1,\ 0\leq b\leq h),
\]
inflated through \(A_{N,h}\to D\).
This list is complete because \(X\subseteq J\) and
\(D/J_D\cong k^{2h+4}\).
Write \(F=X\otimes_D^{\mathbf L}-\).

For a \(B\)-block simple, equations
\eqref{eq:T-general}--\eqref{eq:O-general} give the nonzero iterates
\begin{align*}
 F^{2j}S_v
   &\simeq(Q^{(j)}\otimes_B^{\mathbf L}S_v)[jh],
                                      &&0\leq j<N,\\
 F^{2j+1}S_v
   &\simeq(Q^{(j+1)}\otimes_B^{\mathbf L}S_v\otimes U)[jh],
                                      &&0\leq j<N-1.
\end{align*}
By \eqref{eq:Q-simple} and \eqref{eq:tensor-pd}, their contributions
to \eqref{eq:pd-bar} are
\begin{align}
 \pd_D(F^{2j}S_v)+2j
   &=(j+1-v)+jh+2j
     =j(h+3)+1-v,\label{eq:B-even}\\
 \pd_D(F^{2j+1}S_v)+(2j+1)
   &=(j+2-v)+h+jh+2j+1
     =j(h+3)+h+3-v.\label{eq:B-odd}
\end{align}
The maximum in \eqref{eq:B-even} is
\((N-1)(h+3)+1-v\). The maximum in \eqref{eq:B-odd} is
\[
          (N-2)(h+3)+h+3-v=(N-1)(h+3)-v,
 \]
one less. Therefore
\begin{equation}\label{eq:B-pd}
                   \pd_A S_v=(N-1)(h+3)+1-v .
\end{equation}

For \(Y_{v,b}\), equation \eqref{eq:T-general} first gives
\(F Y_{v,b}\simeq S_v[h-b]\).
The subsequent nonzero iterates are
\begin{align*}
 F^{2j+1}Y_{v,b}
   &\simeq(Q^{(j)}\otimes_B^{\mathbf L}S_v)[jh+h-b],
                                      &&0\leq j<N,\\
 F^{2j+2}Y_{v,b}
   &\simeq(Q^{(j+1)}\otimes_B^{\mathbf L}S_v\otimes U)[(j+1)h-b],
                                      &&0\leq j<N-1.
\end{align*}
Their contributions are respectively
\begin{align}
 \pd_D(F^{2j+1}Y_{v,b})+(2j+1)
   &=(j+1-v)+jh+h-b+2j+1 \notag\\
   &=j(h+3)+h-b+2-v,\label{eq:E-odd}\\
 \pd_D(F^{2j+2}Y_{v,b})+(2j+2)
   &=(j+2-v)+h+(j+1)h-b+2j+2 \notag\\
   &=j(h+3)+2h-b+4-v.\label{eq:E-even}
\end{align}
The largest value in \eqref{eq:E-odd}, at \(j=N-1\), is
\[
       (N-1)(h+3)+h-b+2-v=N(h+3)-1-v-b.
\]
The largest value in \eqref{eq:E-even}, at \(j=N-2\), is
\[
       (N-2)(h+3)+2h-b+4-v=N(h+3)-2-v-b.
\]
The \(r=0\) term is \(\pd_DY_{v,b}=h-b+1-v\), smaller than the
odd maximum by \((N-1)(h+3)+1\). Thus
\begin{equation}\label{eq:E-pd}
                    \pd_A Y_{v,b}=N(h+3)-1-v-b .
\end{equation}
All the dimensions in \eqref{eq:B-pd} and \eqref{eq:E-pd}
are finite, and their maximum is \(N(h+3)-1\), attained by
\(Y_{0,0}\). Lemma~\ref{lem:simples} proves the global-dimension
formula. Together with
\eqref{eq:dimension-count} and Proposition~\ref{prop:radical},
this completes the proof of Theorem~\ref{thm:main}.

\section{The counterexample and the growth formula}\label{sec:example}

Take \(k=\C\), \(N=14\), \(h=4\), and \(\lambda_i=i-1\).
The algebra \(C\) has the five vertices \(0,\ldots,4\), four
arrows, and all length-two paths zero.
The algebra in \eqref{eq:A} has the following basis blocks:
\begin{center}
\begin{tabular}{lc}
\toprule
Block & Dimension\\
\midrule
\(B\), with basis \(e_0,e_1,s,a\)&\(4\)\\
\(E=B\otimes C\)&\(36\)\\
\(O=\bigoplus_{i=1}^{13}M_{i+1}\otimes R_i\otimes L_0\)&\(52\)\\
\(T=B\otimes W\)&\(4\)\\
\midrule
\(A_{14,4}\)&\(96\)\\
\bottomrule
\end{tabular}
\end{center}
Equations \eqref{eq:M-actions}, \eqref{eq:R-actions},
\eqref{eq:O-action}, and \eqref{eq:T-action} determine its
multiplication, with both off-diagonal products zero.
Its radical layers are \((12,35,36,13)\).

The two \(B\)-block simple modules have projective dimensions
\(92\) and \(91\). The ten \(E\)-block simple modules have
the following projective dimensions:
\begin{center}
\begin{tabular}{c cc}
\toprule
\(b\)&\(Y_{0,b}\)&\(Y_{1,b}\)\\
\midrule
\(0\)&\(97\)&\(96\)\\
\(1\)&\(96\)&\(95\)\\
\(2\)&\(95\)&\(94\)\\
\(3\)&\(94\)&\(93\)\\
\(4\)&\(93\)&\(92\)\\
\bottomrule
\end{tabular}
\end{center}

The last nonzero term can also be identified directly.
For \(Y=Y_{0,0}\), the term with \(r=27\) in
\eqref{eq:bar} is
\begin{equation}\label{eq:last97}
 F^{27}Y[27]\simeq M_{14}\otimes K^{\otimes12}[84].
\end{equation}
The highest shift in \(K^{\otimes12}\) is \(12\), of multiplicity
one. Put \(\Sigma=A/J\). Tensoring \eqref{eq:M-resolution}
with \(\Sigma\) makes its differential zero, so
\[
 \Sigma\otimes_D^{\mathbf L}M_{14}
       \simeq S_0\oplus S_1[1].
\]
Both simples are on the \(B\)-block. Thus the \(r=27\) summand
of \(\Sigma\otimes_A^{\mathbf L}Y\) is
\[
       (S_0\oplus S_1[1])\otimes K^{\otimes12}[84].
\]
Its unique component in degree \(-97\) has shift
\(84+12+1=97\). Consequently
\[
 H^{-97}(\Sigma\otimes_A^{\mathbf L}Y)\cong S_1
\]
as a left \(\Sigma\)-module, where \(S_1\) is on the \(B\)-block.
All other components of this summand have degree at least \(-96\).
Every summand with \(r\ne27\) has the same bound by
\eqref{eq:E-odd}--\eqref{eq:E-even}. Thus the minimal projective
resolution of \(Y\) has a single copy of \(Ae_1\) in degree
\(-97\). This also exhibits the strict inequality
\(\gldim A_{14,4}>\dim_\C A_{14,4}\).

For the growth statement, set \(N=2h+6\) in
\eqref{eq:main}. Then
\[
 \dim_k A_{2h+6,h}=16(h+2),\qquad
 \gldim A_{2h+6,h}=2(h+3)^2-1.
\]
Since \(h+3=d/16+1\),
\[
 2(h+3)^2-1
   =2\left(\frac d{16}+1\right)^2-1
   =\frac{d^2}{128}+\frac d4+1,
\]
which proves \eqref{eq:quadratic-intro}. Dividing by \(d=16(h+2)\)
gives
\[
 \frac{\gldim A_{2h+6,h}}{\dim_k A_{2h+6,h}}
   =\frac{2(h+2)(h+4)+1}{16(h+2)}
   =\frac{h+4}{8}+\frac{1}{16(h+2)}
   \longrightarrow\infty.
\]

\appendix
\section{The Cartan determinant}

Use Cartan entries \(C_A(i,j)=\dim_k e_iAe_j\).
Here \(e_i,e_j\) run through all vertex idempotents.
Order the \(E\)-vertices by their \(C\)-level and then by their
\(B\)-vertex. Put
\[
 C_B=\begin{pmatrix}1&0\\2&1\end{pmatrix},\qquad
 H_N=(N-1)\begin{pmatrix}1&1\\1&1\end{pmatrix}.
\]
Let \(L\) be the \((h+1)\)-by-\((h+1)\) lower bidiagonal matrix
with all diagonal and subdiagonal entries equal to \(1\).
Let \(u,w\) be the coordinate column vectors at levels \(0,h\).
The corner dimensions of \(E\), \(O\), and \(T\) give
\[
 C_A=
 \begin{pmatrix}
 C_B&w^{\mathsf t}\otimes C_B\\
 u\otimes H_N&L\otimes C_B
 \end{pmatrix}.
\]
Writing \(L=I+S\), with \(S\) the subdiagonal shift, gives
\(L^{-1}=\sum_{j=0}^h(-S)^j\), and hence
\(w^{\mathsf t}L^{-1}u=(-1)^h\).
The Schur complement therefore yields
\[
 \det C_A=\det(L\otimes C_B)\,
          \det\bigl(C_B-(-1)^hH_N\bigr)=1.
\]
Indeed the first factor is \(1\), and, for every scalar \(z\),
\[
 \det\begin{pmatrix}1-z&-z\\2-z&1-z\end{pmatrix}
   =(1-z)^2+z(2-z)=1 .
\]

% END ORIGINAL BODY GD3_counterexample
\endgroup

\medskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup
\end{document}